\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[margin=1.1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\title[Holomorphy of twisted adjoint $L$-functions and Ramanujan bounds]{Holomorphy of twisted adjoint $L$-functions and the generalized Ramanujan conjecture for $\mathrm{GL}_n$}
\author[Axiom Math]{Axiom Math\\Lead Investigator: Jesse Thorner}
\hypersetup{
  pdftitle={Holomorphy of twisted adjoint $L$-functions and the generalized Ramanujan conjecture for $\mathrm{GL}_n$},
  pdfauthor={Axiom Math},
  pdfkeywords={Automorphic L-functions, adjoint representation, Ramanujan conjecture, Hecke eigenvalues, analytic conductor}
}

\makeatletter
\DeclareRobustCommand{\ScriptS}{%
  \@ifnextchar_{\ScriptSWithWidth{.867665}}{\ScriptSWithWidth{1.059559}}}
\newcommand{\ScriptSWithWidth}[1]{\mathord{\mathpalette\ScriptSBox{#1}}}
\newcommand{\ScriptSBox}[2]{%
  \begingroup
  \ifx#1\scriptstyle
    \dimen@=\fontdimen6\scriptfont2
  \else\ifx#1\scriptscriptstyle
    \dimen@=\fontdimen6\scriptscriptfont2
  \else
    \dimen@=\fontdimen6\textfont2
  \fi\fi
  \edef\ScriptSScale{\strip@pt\dimexpr.996264\dimen@\relax}%
  \hbox to #2\dimen@{%
    \vrule width 0pt height .7\dimen@ depth 0pt
    \pdfliteral{q \ScriptSScale\space 0 0 \ScriptSScale\space 0 0 cm
      .001 0 0 .001 0 0 cm
      675 665 m
      615 665 546 654 473 625 c
      420 605 360 574 329 530 c
      309 502 302 478 302 456 c
      302 423 320 397 343 377 c
      393 333 471 316 558 315 c
      532 282 507 248 483 215 c
      404 103 268 0 169 0 c
      101 0 54 21 54 61 c
      54 71 57 82 63 95 c
      69 85 80 80 92 80 c
      118 80 149 100 149 119 c
      149 144 134 153 116 153 c
      95 153 70 141 58 124 c
      40 98 32 76 32 57 c
      32 5 92 -22 165 -22 c
      297 -22 478 77 569 205 c
      598 246 629 287 661 327 c
      701 337 743 354 785 376 c
      854 412 920 463 960 520 c
      991 564 1013 608 1017 647 c
      1018 652 1018 656 1018 661 c
      1018 685 1008 708 975 708 c
      873 708 758 585 680 474 c
      648 428 612 383 574 337 c
      488 337 415 353 371 392 c
      354 408 342 428 342 453 c
      342 472 349 495 367 520 c
      394 557 444 587 492 606 c
      557 633 618 643 671 643 c
      674 643 677 644 678 646 c
      682 652 l
      683 653 684 655 684 657 c
      684 661 680 665 675 665 c h
      971 686 m
      987 686 993 676 993 660 c
      993 656 993 651 992 646 c
      986 612 965 571 935 530 c
      898 477 838 428 773 394 c
      743 378 713 365 684 356 c
      712 392 740 428 766 464 c
      866 607 884 686 971 686 c h f Q
      3 Tr}%
    \smash{\rlap{$\m@th#1\mathrm{S}$}}%
    \pdfliteral{0 Tr}\hss}%
  \endgroup}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{adjointcorollary}{Corollary}[theorem]
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\GL}{\mathrm{GL}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\Nm}{\mathrm{N}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\tpi}{\widetilde{\pi}}
\newcommand{\one}{\mathbf 1}
\newcommand{\oo}{\mathcal O}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fl}{\mathfrak l}
\newcommand{\fm}{\mathfrak m}
\newcommand{\cc}{\mathfrak C}
\newcommand{\GR}{\Gamma_{\R}}
\newcommand{\Zc}{\mathcal Z}

\begin{document}
\begin{abstract}
Let $F$ be a number field and $\pi$ a cuspidal automorphic representation of $\GL_n(\mathbb{A}_F)$ with unitary central character.  We prove that if $\chi$ is a Hecke character of finite order over $F$, then the twisted adjoint $L$-function $L(s,\pi,\mathrm{Ad}\otimes\chi) = L(s,(\pi\otimes\chi)\times\widetilde{\pi})/L(s,\chi)$ is entire of order at most $1$ except when $\chi$ is nontrivial and $\pi\otimes\chi\cong\pi$, in which case there is a simple pole at $s=1$. As an application, when $n\geq 5$, we improve the Luo--Rudnick--Sarnak bound on the local inducing exponents at every place: their absolute values are less than $1/2-1/n^2+0.652/n^4$. If $n\geq 5$ and $F=\Q$ or an imaginary quadratic field, they are at most $1/2-1/n^2$.  We also apply twisted adjoint holomorphy to the study of small Hecke eigenvalues at prime ideas.  The proof is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Let $F$ be a number field with ring of integers $\oo_F$ and adele ring
$\A_F$, and let $\pi$ be a cuspidal automorphic
representation of $\GL_n(\A_F)$, $n\ge2$, with unitary central character
and contragredient $\tpi$. The Rankin--Selberg $L$-function
$L(s,\pi\times\tpi)$ of Jacquet, Piatetski-Shapiro and Shalika
\cite{JPSS,JS} has a simple pole at $s=1$, and its local factors factor
as the Dedekind zeta factor times the factor of the adjoint
representation of the Langlands parameter. The adjoint $L$-function
$L(s,\pi\times\tpi)/\zeta_F(s)$ is expected to be entire. For $n=2$ this
was proved by Shimura \cite{Shimura} for holomorphic modular forms and by
Gelbart and Jacquet \cite{GJ} in general, the latter as a consequence of
the symmetric square lift from $\GL_2$ to $\GL_3$. Jacquet and Zagier
\cite{JZ} gave a second proof for $\GL_2$ by integrating the kernel of
the trace formula against an Eisenstein series. On the geometric side the
regular elliptic terms produce Dedekind zeta functions of quadratic
extensions, so the divisibility of these by $\zeta_F$ gives the
holomorphy of the adjoint $L$-function. Flicker \cite{Fli} proposed an
extension of this approach to $\GL_n$, using a simple trace formula for
representations with a supercuspidal component, to deduce holomorphy of
adjoint $L$-functions from divisibility of Dedekind zeta functions of
degree-$n$ extensions. Yang \cite[\S1B2]{Yang} reports that Flicker's
Lemma~4 \cite{Fli} is incorrect, referring to Flicker's correction
\cite[p.~202]{Fli93}.

Yang proved the reverse implication using a coarse Jacquet--Zagier trace
formula for $\GL_n$ \cite[Theorem~B, (1-6), and \S2A3]{Yang}. To state it, write
$\Lambda^{\mathrm Y}_K$ for Yang's completion over a field $K$, with the
archimedean factors included and without any pole removal, and fix a
unitary Hecke character $\tau$ of $F$ trivial on the diagonally embedded
positive reals. Suppose the quotient
\[
 \frac{\Lambda^{\mathrm Y}_F(s,(\pi\otimes\tau)\times\tpi)}
      {\Lambda^{\mathrm Y}_F(s,\tau)}
\]
is holomorphic away from $1$ for every cuspidal $\pi$ on $\GL_n(\A_F)$
with trivial central character and a supercuspidal component. Then
Yang's theorem gives holomorphy away from $1$ of
\[
 \frac{\Lambda^{\mathrm Y}_E(s,\tau\circ\Nm_{E/F})}
      {\Lambda^{\mathrm Y}_F(s,\tau)}
\]
for every degree-$n$ field extension $E/F$. Here $\A_E$ is the adele ring
of $E$ and $\Nm_{E/F}\colon\A_E^\times\to\A_F^\times$ is the id\`elic norm.
It sends $E^\times$ into $F^\times$ and thus induces the norm on
id\`ele class groups, also denoted $\Nm_{E/F}$.

In ranks $2\le n\le4$ Yang \cite[Theorem~A and Corollary~3]{Yang4} proved
twisted adjoint holomorphy apart from the expected self-twist poles.
Integral representations of adjoint $L$-functions are also known in low
rank, for instance for $\GL_4$ by Bump and Ginzburg \cite{BG}.

The arithmetic input of the Jacquet--Zagier method is the Dedekind
conjecture that $\zeta_E/\zeta_F$ is entire for every finite extension
$E/F$. This is known when $E/F$ is Galois, by Aramata \cite{Aramata} and
Brauer \cite{Brauer}, and when the normal closure of $E/F$ is solvable,
by Uchida \cite{Uchida} and van der Waall \cite{vdW}. The twisted version
needed below uses the entireness of the finite Artin $L$-functions
attached to nontrivial irreducible complex representations with finite
image. A trivial constituent instead contributes $\zeta_F(s)$, which
has a pole at $s=1$ but is holomorphic on $0<\Re(s)<1$. We use the
formally verified proof release of Alp\"oge, Anonymous and Claude,
with Sutherland's verification report and readable edition \cite{Artin}.
The release gives the Artin entireness result, the Dedekind quotient
theorem, and the extended Riemann hypothesis for Dedekind zeta functions
as separate results. The proof has not appeared in a refereed journal.
After each theorem we specify which of these results its proof uses.

\subsection{Adjoint divisibility}
Write $L$ for an Euler product over the finite places and $\Lambda$ for
the product including the archimedean factors without a conductor
power, with pole removal in the numerator and denominator separately
as in \eqref{completed}. All factors are primitive. For a finite-order
Hecke character $\chi$ of $F$, the finite twisted adjoint $L$-function is
\[
 L(s,\pi,\Ad\otimes\chi)=\frac{L(s,(\pi\otimes\chi)\times\tpi)}{L(s,\chi)},
\]
where $(\pi\otimes\chi)(g)=\chi(\det g)\pi(g)$. Its completion
$\Lambda(s,\pi,\Ad\otimes\chi)$ is defined in \eqref{completed}. In
this paper, we prove the following result.

\begin{theorem}\label{div}
Let $\chi$ be a Hecke character of finite order over a number field $F$, including characters nontrivial on real signs. The completed twisted adjoint $L$-function $\Lambda(s,\pi,\Ad\otimes\chi)$ is entire of order at most one.
\end{theorem}

The proof of Theorem~\ref{div} uses the entireness of the finite Artin
$L$-functions of nontrivial irreducible complex representations with
finite image proved in \cite[Artin holomorphy]{Artin}. When $\chi$ is the
trivial character $\one$, it uses only the divisibility of $\zeta_E$ by
$\zeta_F$ in $0<\Re(s)<1$ (Lemma~\ref{artin-local}).

Theorem~\ref{div} concerns the pole-removed completion, not the quotient
in the hypothesis of Yang's
Theorem~B. For example, when $\chi\ne\one$ and $\pi\otimes\chi\simeq\pi$,
the factor $s(1-s)$ in \eqref{completed} can remove a pole at $s=0$.
Corollary~\ref{finitead} gives the corresponding statement for the
finite function.

\begin{adjointcorollary}\label{intro:finite}
The finite function $L(s,\pi,\Ad\otimes\chi)$ is entire unless
$\chi\ne\one$ and $\pi\otimes\chi\simeq\pi$. In that case its only pole is
a simple pole at $s=1$. In all cases $s(1-s)L(s,\pi,\Ad\otimes\chi)$ is
entire of order at most one.
\end{adjointcorollary}

\subsection{Bounds toward the generalized Ramanujan conjecture}
At a place $v$ with local component $\pi_v$, write its Langlands data in normalized
induction as $\tau_j|\det|_v^{t_j}$, with $\tau_j$ tempered
representations of general linear groups and $t_j$ real, and let
$m_v=\max_j|t_j|$. At a finite place $v$ with prime ideal $\fp$, write
$q_v=\Nm\fp=|\oo_F/\fp|$. When $\pi_v$ is unramified, the Satake
parameters $\alpha_{1,\pi}(\fp),\dots,\alpha_{n,\pi}(\fp)$ satisfy
$|\alpha_{j,\pi}(\fp)|\le q_v^{m_v}$. The generalized Ramanujan
conjecture asserts $m_v=0$. Jacquet and Shalika \cite{JS} proved
$m_v<\frac12$. Luo, Rudnick and Sarnak \cite[Theorem~2]{LRS} proved at
unramified places that
\begin{equation}\label{LRSbound}
 m_v\le\frac12-\frac1{n^2+1}.
\end{equation}
M\"uller and Speh \cite[Proposition~3.3]{MS} extended this to all places.
Kim and Sarnak \cite[Appendix~2]{Kim} proved $m_v\le\frac7{64}$ for $\GL_2$ over $\Q$,
and Blomer and Brumley \cite[Theorem~1]{BB} extended this bound to every
number field.

In this paper, we prove the following result.

\begin{theorem}\label{newbound}
Assume $n\ge5$. For every place $v$ of every number field $F$,
\begin{equation}\label{allbound}
 \begin{aligned}
 m_v &\le\frac12-\frac1{n^2+1}
  -\frac{2\sqrt{\mathrm e}-1}{(n^2+1)\big(4\sqrt{\mathrm e}\,(n^2-1)-2\big)}\\
 &<\frac12-\frac1{n^2}+\frac{0.652}{n^4}.
 \end{aligned}
\end{equation}
If $F=\Q$ or $F$ is imaginary quadratic, then at every place $v$,
\begin{equation}\label{rational}
 m_v\le\frac12-\frac1{n^2}.
\end{equation}
Both assertions include ramified finite and archimedean places.
\end{theorem}

Both parts of Theorem~\ref{newbound} use Theorem~\ref{div} for ray class
characters and thus use the entireness of the finite Artin $L$-functions
of nontrivial irreducible complex representations with finite image
from \cite[Artin holomorphy]{Artin}. The proof of \eqref{allbound} uses in
addition the extended Riemann hypothesis for Dedekind zeta functions
\cite[component~B, extended Riemann hypothesis]{Artin}. It enters only
through Lemma~\ref{split}, a count of primes $p$
splitting completely in the normal closure of $F$ with $p-1$
smooth. The proof of \eqref{rational} does not use it. At an unramified prime of
$\Q$ or an imaginary quadratic field, \eqref{rational} bounds every
Satake parameter in modulus by $(\Nm\fp)^{1/2-1/n^2}$.

\subsection{Small Hecke eigenvalues}
For $\fp$ unramified for $\pi$ put
$\lambda_\pi(\fp)=\sum_{j=1}^n\alpha_{j,\pi}(\fp)$. The absolute residue degree $\deg \fp$ of $\fp$ over the
rational prime $p$ is $[\oo_F/\fp:\F_p]$. Let $\cc_\pi$ be the analytic conductor of
\S\ref{conductors}. For
holomorphic newforms over $\Q$, Murty \cite{Murty} studied the
oscillation of the Hecke eigenvalues. For such a form of weight at least two
without complex multiplication, $|\lambda_\pi(p)|<1$ for a set of primes
of positive density by the Sato--Tate theorem of Barnet-Lamb, Geraghty,
Harris and Taylor \cite[Theorem~B(3)]{BLGHT}, extended to non-CM regular algebraic Hilbert modular forms by
Barnet-Lamb, Gee and Geraghty \cite[Theorem~7.1.6 and Corollary~7.1.7]{BLGG}. For a form with complex
multiplication, and more generally for a dihedral $\pi$ on $\GL_2$,
$\lambda_\pi(\fp)=0$ at the unramified primes inert in the associated quadratic
extension. Ramakrishnan \cite{Ram} and Walji \cite{Walji} refined strong
multiplicity one for $\GL_2$, and Walji \cite{Walji2} studied how often a
Hecke eigenvalue takes a given value. Chiriac and Jorza \cite{CJ} showed
for $\GL_2$ that $|\lambda_\pi(\fp)|>1$ on a set of positive upper Dirichlet density
when $\pi$ has trivial central character and is not solvable polyhedral.
Their argument, applied to the negative coefficients of the symmetric
square, gives $|\lambda_\pi(\fp)|<1$ on such a set as well (see the proof
of \cite[Corollary~3.5, using Theorem~3.4]{CJ}). In these cases the infinitude below is therefore
not new. The following result proves that $|\lambda_\pi(\fp)|<1$
infinitely often for every $n\ge2$. It also gives a lower bound for the number of
such prime ideals and an effective conductor bound for the first occurrence.

\begin{theorem}\label{infinite}
Let $n\ge2$ and $0<\epsilon<1$. There is an
effectively computable constant $C=C_{n,[F:\Q],\epsilon}\ge1$ such that if
\begin{equation}\label{generalprime}
 X\ge C\cc_\pi^{(n-1)((n^2-1)[F:\Q]+2)+\epsilon},
\end{equation}
then
\[
 \begin{gathered}
 \sum_{\substack{\Nm\fp\le X \\ \textup{$\fp$ unramified} \\ \deg\fp=1}}
    \frac{\max(1-|\lambda_\pi(\fp)|^2,0)}{\Nm\fp^{1/2}}\ge C^{-1}\log X,\\[3pt]
 \sum_{\substack{\Nm\fp\le X\\|\lambda_\pi(\fp)|<1\\ \textup{$\fp$ unramified} \\ \deg\fp=1}}1
    \ge C^{-1}(\log X)^2\log\log X.
 \end{gathered}
\]
In particular, the least norm of an unramified
prime ideal $\fp$ such that $\deg\fp=1$ and $|\lambda_\pi(\fp)|<1$ is
at most $C\cc_\pi^{(n-1)((n^2-1)[F:\Q]+2)+\epsilon}$.
\end{theorem}

The weighted sum also admits a lower bound without the threshold
\eqref{generalprime}. Put $b_\fp\coloneqq\max(1-|\lambda_\pi(\fp)|^2,0)$
at unramified primes, let $\sum^*$ restrict to unramified prime ideals of
absolute residue degree one, and write $\cc_{\Ad\pi}$ for the adjoint
analytic conductor defined in Section~\ref{conductors}.

\begin{proposition}\label{intro:weighted}
For every $X\ge2$ and every $\epsilon>0$,
\[
 \sideset{}{^*}\sum_{\Nm\fp\le X}\frac{b_\fp}{\Nm\fp^{1/2}}
 \ge \frac{\log X}{4(n^2-1)[F:\Q]}
   -\frac{(n^2-1)[F:\Q]+2}{8(n^2-1)[F:\Q]}\log\cc_{\Ad\pi}
   -\epsilon\log(\cc_\pi X)-O_{n,[F:\Q],\epsilon}(1),
\]
where the implied constant is effectively computable.
\end{proposition}

This is Proposition~\ref{prop:weighted}. The estimate
$\cc_{\Ad\pi}\ll\cc_\pi^{2n-2}$ in \eqref{cond} gives the power of
$\cc_\pi$ in Theorem~\ref{infinite}. Over $\Q$ in rank two, the least-norm
bound takes a particularly simple form.

\begin{corollary}\label{intro:ranktwo}
For each $0<\epsilon<1$, there is an effectively computable constant
$C_{2,1,\epsilon}$ such that every cuspidal $\pi$ on $\GL_2(\A_\Q)$ with
unitary central character has an unramified prime $p$ with
$|\lambda_\pi(p)|<1$ and $p\le C_{2,1,\epsilon}\cc_\pi^{5+\epsilon}$.
\end{corollary}

Indeed, over $\Q$ every prime has absolute residue degree one, and setting
$n=2$, $[F:\Q]=1$ in the least-norm bound of Theorem~\ref{infinite} gives
$5+\epsilon$ for the exponent.

Besides Rankin--Selberg theory and \eqref{LRSbound}, Theorem~\ref{infinite}
uses entireness and finite order of the primitive finite $L(s,\pi,\Ad)$.
Corollary~\ref{finitead} with $\chi=\one$ supplies these using the Dedekind
zeta quotient theorem in \cite[component~C, quotient theorem]{Artin}.
For $2\le n\le4$, Yang
\cite[Corollary~3]{Yang4} gives entireness independently, and the usual
completion gives the order bound as shown in Section~\ref{conductors}.
Neither the extended Riemann hypothesis, nontrivial twists in
Theorem~\ref{div}, nor Theorem~\ref{newbound} enters.

\subsection{Method of proof}

We follow Jacquet and Zagier by integrating the diagonal of an
automorphic kernel against the mirabolic Eisenstein series built from a
Schwartz--Bruhat function and $\chi$ \cite{JZ,Yang}. On the spectral side,
we use a multiplier of Beuzart-Plessis, Liu, Zhang and Zhu \cite{BPLZZ}
to isolate the full level-fixed cuspidal subspace of $\pi$ with its given
central character, while preserving the designated local tests. This
identifies the integral with the completed Rankin--Selberg numerator
times a factor that the tests can make nonzero at any given point of the
open critical strip (Lemma~\ref{spec}).

On the geometric side, a test at one finite place restricts the pairs to a
regular semisimple matrix and a cyclic row, meaning a row whose iterates
under the matrix span the row space. The test has a nonzero normalized
Rankin--Selberg functional by a comparison of flag permutation characters
of the finite general linear group with Young permutation characters of
the symmetric group (Lemma~\ref{localtest}). A cyclic row identifies the
row space with the algebra generated by the matrix. That algebra is a
product of fields, and multiplication in it has determinant equal to
the algebra norm. The orbital integrals therefore contain the Hecke
$L$-factors of $\chi$ pulled back by the norms from those fields. The
resulting expansion \eqref{geom} involves neither singular orbits nor
continuous spectrum, in contrast with \cite{Yang4}.

Each orbital term vanishes to at least the multiplicity of every zero
of the finite Hecke denominator in the open strip (Lemma~\ref{artin-local}).
Normal convergence of the regularized expansion
(Proposition~\ref{normal}) permits termwise differentiation at those
zeros. The sum therefore vanishes to at least the required order, and the
nonzero spectral factor transfers this vanishing to the Rankin--Selberg
numerator (Lemma~\ref{mult}).

The proof of Theorem~\ref{newbound} concerns a single local adjoint
factor. We use ray class characters to select the class of a target
ideal modulo a squarefree modulus. We estimate the character average
using the functional equations of the twists and the holomorphy in
Theorem~\ref{div}, with Deligne's bound for hyper-Kloosterman sums
\cite{Deligne} controlling the averaged Gauss sums. The signed estimate for the class does
not by itself estimate the target term, because membership in the class
is a congruence up to a global unit. Primes $p$ that split completely and
have smooth $p-1$ keep the image of the unit group small. Averaging over
products of these split primes controls the other ideals that rarely
satisfy the congruence, while adjoining one further prime excludes the
competing ideals with nonzero coefficients that satisfy it often. Over
$\Q$ and imaginary quadratic fields the unit group is finite, and a
single prime modulus suffices.

The estimate for the target term gives a half-plane of convergence for
the local Dirichlet series at a finite place and for a Mellin integral at
an archimedean place. In either case it continues the local adjoint
factor holomorphically. If $m_v>0$, the factor has a pole at $2m_v$, which
must lie outside this half-plane. If $m_v=0$, the desired bound already
holds.

For Theorem~\ref{infinite}, the adjoint coefficient at an unramified prime
$\fp$ is $|\lambda_\pi(\fp)|^2-1$, whose negative part is $b_\fp$.
The first term of the dual series has modulus one, so the functional
equation gives a lower bound for the absolute coefficients
(Lemma~\ref{lowerlem}). This bound alone does not distinguish signs.
We correct the Euler product in its local logarithms. Domination of
the absolute coefficients in the logarithms survives exponentiation,
so the corrected coefficients at indices up to $X$ are nonnegative
and dominate the original coefficients in absolute value.

In the smoothed upper bound from convexity, the unramified correction
is controlled by the weighted sum of $b_\fp$, and the ramified correction
contributes only a small power of the conductor. Once $X$ is large
relative to the conductor, the lower bound can be met only if that
weighted sum grows. Primes of higher residue degree contribute too
little weight to account for this growth. Proposition~\ref{prop:weighted}
quantifies what remains at degree one.

\subsection{Relation to previous work}

Regular elliptic terms suffice for adjoint divisibility in the rank-two
argument of Jacquet and Zagier \cite{JZ}. Our test allows nonelliptic
regular semisimple terms as well. Instead of imposing a supercuspidal
component on $\pi$, as in Flicker's approach \cite{Fli}, we impose a
support condition on pairs and use spectral isolation separately. The
arithmetic divisibility needed for that support condition is accordingly
a statement for products of fields.

To obtain \eqref{LRSbound}, Luo, Rudnick and Sarnak \cite{LRS95,LRS}
used character averages to detect a nonvanishing Rankin--Selberg twist
at a candidate local pole. Blomer and Brumley \cite{BB,BB2} developed
this use of families of twists. Theorem~\ref{newbound} uses the adjoint
quotient in place of the Rankin--Selberg convolution and bounds the
local exponent for each representation.

Density estimates for representations count exceptions to a proposed
local bound at a fixed prime. At a finite place $v$ of $\Q$, Lichtman
and Pascadi \cite[Theorem~1.2 and (3.10)]{LP} bound the number of
members of a family of bounded total conductor for which $m_v\ge\theta$,
with $0<\theta<1/2$. The family consists of cuspidal representations
unramified at $v$ with unitary central characters trivial on the
diagonally embedded positive reals. At a fixed prime ideal $\fp$ of $F$,
Pascadi and Thorner \cite[\S1.5, Theorem~1.8]{PT} count the members of
a finite nonempty $\mathcal S\subseteq\mathfrak F_n$ for which
$\max_j|\alpha_{j,\pi}(\fp)|\ge(\Nm\fp)^\theta$. Here $\mathfrak F_n$
consists of cuspidal representations of $\GL_n(\A_F)$ with the same
central-character condition, and $\alpha_{j,\pi}(\fp)$ are the inverse
roots of the standard local Euler factor, padded with zeros to length
$n$. For each $\epsilon>0$ their estimate holds for $\theta\ge0$ when
$\max_{\pi\in\mathcal S}C_\pi\ge D_F^{c_3(n,\epsilon)}$, with $C_\pi$
their height-zero analytic conductor \cite[\S3.1, (3.4)]{PT} and $D_F$
the absolute discriminant of $F$. At a ramified $\fp$ the condition
measures the standard local factor rather than the full inducing
exponent $m_v$.

In Theorem~\ref{infinite} the representation is fixed and the prime
varies. The Sato--Tate and the low-rank density results give information
about the distribution of primes in the limit in their respective
settings. Positive density alone gives no effective threshold uniform
in the conductor, since the first occurrence need not be controlled by
an asymptotic for each individual representation. Theorem~\ref{infinite}
gives an effective range for degree-one primes and controls the total
size of their negative adjoint coefficients with norm weights. The
least-norm estimate is analogous to Brumley's effective multiplicity
one \cite{Brumley}, but it detects an inequality for the Hecke trace of
one representation rather than a discrepancy between two representations.

\subsection{Organization}

We use absolute ideal norms, natural logarithms, and primitive finite
Euler products throughout. Section~\ref{conventions} fixes the remaining
normalizations. Section~\ref{sec:divisibility} proves Theorem~\ref{div}
and Corollary~\ref{finitead}. Sections~\ref{ray}--\ref{sec:extraction}
prove \eqref{allbound}, and the finite-unit estimate of
Lemma~\ref{finiteunits} gives \eqref{rational}. Sections~\ref{conductors}--\ref{primefinish}
prove Theorem~\ref{infinite}.

\section{Conventions}\label{conventions}

We fix the normalization of absolute values and local $L$-factors.
For the number field $F$, let $\oo_F$ be its ring of integers,
$|\Delta_F|$ its absolute discriminant, and $\A\coloneqq\A_F$ its adele
ring. We write $F_v$ for the completion at $v$. At a finite place we
identify $v$ with its prime ideal $\fp$, write $\oo_v$ for the ring of
integers of $F_v$, and choose a uniformizer $\varpi_v$. The residue field
has cardinality $q_v\coloneqq\Nm\fp=|\oo_F/\fp|$.

We sum over nonzero integral ideals unless stated otherwise. For such an
ideal $\fa$, its absolute norm is $\Nm\fa\coloneqq|\oo_F/\fa|$; we
extend this norm multiplicatively to fractional ideals. For a finite
extension or finite \'etale algebra $E$ over $F$, we write $\Nm_{E/F}$
for the norm on elements and for the induced norm on ideles.

At a finite place we normalize the absolute value by
$|\varpi_v|_v=q_v^{-1}$. At a real place we take the ordinary absolute
value, and at a complex place its square. The product of the local
absolute values is the idele norm $|\cdot|_\A$, also written
$|\cdot|$. An unqualified absolute value of a complex number denotes its
modulus. All logarithms are natural, and we write $s=\sigma+it$.

The central character $\omega$ of $\pi$ is unitary. A Hecke character is
a continuous character of $F^\times\backslash\A^\times$. We write $\one$
for the trivial character and $\one_E$ for the indicator of a condition
or set $E$.

A finite place $v$ is unramified for $\pi$ if $\pi_v$ has a nonzero
$\GL_n(\oo_v)$-fixed vector. At such a place the Satake parameters
$\alpha_{j,\pi}(\fp)$ give the local factor
\[
 L(s,\pi_v)=\prod_{j=1}^n(1-\alpha_{j,\pi}(\fp)q_v^{-s})^{-1}.
\]
The bound \eqref{LRSbound} holds at every place by \cite{LRS,BB,BB2}
and \cite[Proposition~3.3]{MS}.

\begin{definition}\label{ad-data}
Let $V_v$ be the local Langlands parameter of $\pi_v$. The adjoint
parameter is $\Ad(V_v)\coloneqq\operatorname{End}^0 V_v$, the space of
trace-zero endomorphisms. Write $L_v(s)\coloneqq L(s,\pi_v,\Ad)$ for
its local $L$-factor and $L(s,\pi_v,\Ad\otimes\chi_v)$ for the local
$L$-factor of $\Ad(V_v)\otimes\chi_v$.
\end{definition}

The scalar summand of $\operatorname{End} V_v$ splits off by the
projection $T\mapsto(\tr T/n)\operatorname{Id}$, whose kernel is
$\Ad(V_v)$. The projection commutes with the Weil action because trace
is invariant under conjugation. At a finite place the monodromy acts on
endomorphisms by commutator. It vanishes on scalars and has trace-zero
image, so the projection also commutes with monodromy. The decomposition
therefore restricts to the inertia invariants in the kernel of monodromy.

In the Rankin--Selberg pair the second entry is the contragredient
$\tpi_v$, so its parameter is the dual of $V_v$. The tensor product
for the twisted pair is thus $\operatorname{End} V_v\otimes\chi_v$,
in which the scalar summand contributes $L(s,\chi_v)$. By finite-place
compatibility \cite[\S1.5(iii) and \S2.9]{LLCpairs} and archimedean
pair compatibility \cite[Theorem~2.1]{Jacquet} for the Weil gamma
factors \cite[\S\S3.1, 3.3.1, 4.1]{Tate}, we obtain at every place
\[
 L(s,(\pi_v\otimes\chi_v)\times\tpi_v)
   =L(s,\chi_v)L(s,\pi_v,\Ad\otimes\chi_v).
\]

Put $R(s)\coloneqq L(s,(\pi\otimes\chi)\times\tpi)$ and
$D_\chi(s)\coloneqq L(s,\chi)$. The local identity gives
$R(s)/D_\chi(s)=L(s,\pi,\Ad\otimes\chi)$ with every finite factor,
including the ramified factors. In particular,
$L_v(s)=L(s,\pi_v\times\tpi_v)/\zeta_{F_v}(s)$. These identities use
the local parameters, not the automorphy of an adjoint lift.

A superscript star includes the archimedean factors, but neither a
conductor power nor a factor removing poles. For the trivial twist,
both $R^*$ and $D_\chi^*$ have poles at $0$ and $1$. For a nontrivial
self-twist, only $R^*$ has poles there. With $p(s)\coloneqq s(1-s)$,
we define the completed quotient by
\begin{equation}\label{completed}
 Q_\chi(s)\coloneqq\Lambda(s,\pi,\Ad\otimes\chi)
   =\frac{p(s)^{\one_{\pi\otimes\chi\simeq\pi}}R^*(s)}
          {p(s)^{\one_{\chi=\one}}D_\chi^*(s)}.
\end{equation}

We use $f\ll g$ and $f=O(g)$ to mean that $|f|\le Cg$ for some $C>0$
independent of the varying parameters. Subscripts indicate the allowed
dependencies. For positive $f$ and $g$, we write $f\asymp g$ if both
$f\ll g$ and $g\ll f$. The notation $X^{o(1)}$ denotes a positive
quantity whose logarithm divided by $\log X$ tends to zero as
$X\to\infty$.

In the proof of Theorem~\ref{newbound} we may fix $F$, $\pi$, $v$, and
all auxiliary test functions. In the proof of Theorem~\ref{infinite} we
keep the dependence on $\pi$ and on the discriminant of $F$ explicit.

\section{Primitive divisibility}\label{sec:divisibility}

We compare zeros of the Hecke denominator in \eqref{completed} with
those of the Rankin--Selberg numerator. A single integral has a spectral
expansion that isolates the numerator and a geometric expansion in
which the denominator divides every term. Normal convergence of the
latter expansion will allow us to pass this divisibility to the sum
without estimating the divided terms.

\begin{lemma}\label{artin-local}
For every nonzero finite \'etale $F$-algebra $E$, the quotient
\[
 \frac{L_E(s,\chi\circ\Nm_{E/F})}{D_\chi(s)}
\]
of primitive finite $L$-functions is holomorphic on $0<\Re s<1$.
\end{lemma}

\begin{proof}
Write $E=\prod_i E_i$ with each $E_i$ a field. When $\chi=1$, use the
Dedekind quotient theorem~\cite[component~C, quotient theorem]{Artin}
for one factor $E_i/F$. It gives
an entire function $g$ satisfying $g(s)\zeta_F(s)=\zeta_{E_i}(s)$ on
$\Re s>1$, without requiring $E_i/F$ to be normal. Multiplication by the
remaining finite zeta functions, all holomorphic in the open strip,
gives the assertion for $\chi=1$.

For arbitrary finite-order $\chi$, choose a finite Galois extension
$K/F$ containing all the $E_i$ and the class field of $\chi$. Set
$\Gamma=\operatorname{Gal}(K/F)$ and $\Gamma_i=\operatorname{Gal}(K/E_i)$,
and let $\xi$ be the character corresponding to $\chi$ under
arithmetic-Frobenius reciprocity. Compatibility with norms and
induction identifies the norm-pullback product with the Artin
$L$-function of $\xi\otimes\bigoplus_i\C[\Gamma/\Gamma_i]$.

This identification holds factor by factor, including at ramified
places. On restriction to a decomposition group at $v$, the induced
representation for $E_i$ splits into blocks indexed by $w\mid v$ in
$E_i$. A block has no inertia invariants if its inducing character is
nontrivial on the corresponding inertia subgroup. Otherwise arithmetic
Frobenius cycles $f(w/v)$ invariant lines, with product of the scalars
around the cycle equal to $(\chi\circ\Nm_{E_i/F})_w(\varpi_w)$. The
inverse Euler polynomials, at $T=q_v^{-s}$, are respectively
\[
 1\qquad\text{and}\qquad
 1-(\chi\circ\Nm_{E_i/F})_w(\varpi_w)T^{f(w/v)}.
\]
In particular, the second polynomial applies to a ramified extension
with unramified norm pullback.

Split off one constant line from the sum of permutation modules.
After twisting, this line contributes exactly $D_\chi(s)$. Each
trivial irreducible on the twisted complement contributes a finite
$\zeta_F$, holomorphic on the open strip, and each nontrivial
irreducible contributes an entire function by finite-image Artin
holomorphy~\cite[Artin holomorphy]{Artin}. This is the entireness theorem for the finite
$L$-function of a nontrivial irreducible complex representation of a
finite Galois group over a number field. The product for the complement
therefore gives the quotient, including at the full multiplicity of
every zero of the denominator in the strip.
\end{proof}

\subsection{Local data and supported tests}

We construct tests with nonzero normalized local integrals at an
arbitrary point $s_0$ of the open strip. At one finite place the tests
must also be supported on regular semisimple matrices and cyclic rows.
A row $w$ is cyclic for $B$ if $w,wB,\ldots,wB^{n-1}$ form a basis.

Write $G=\GL_n$ and let $Z$ be the scalar center and $N$ the upper
unitriangular subgroup. Use product Haar measures. At a finite place
put $K_v=\GL_n(\oo_v)$ and normalize by
\[
 \operatorname{vol}_{dg_v}(K_v)=1,\qquad
 \operatorname{vol}_{dn_v}(N(\oo_v))=1,\qquad
 \operatorname{vol}_{d^\times z_v}(\oo_v^\times)=1.
\]
At an archimedean place let $K_v$ be the standard maximal compact,
$\mathrm{O}(n)$ over $\R$ and $\mathrm{U}(n)$ over $\C$. Fix the
archimedean Haar measures compatibly with their quotients and normalize
$N(F)\backslash N(\A_F)$ to have mass one by scaling one archimedean
measure on $N$. Use disintegration throughout, with counting measure
on discrete rational groups. In particular, the measure on
$N(F_v)\backslash G(F_v)$ is the quotient of $dg_v$ by $dn_v$.

Identify $Z(\A_F)$ with $\A_F^\times$. Let $d^\times c$ on
$F^\times\backslash\A_F^\times$ be the quotient of $d^\times z$ by
counting measure on $F^\times$. The measure on
$[G]=Z(\A_F)G(F)\backslash G(\A_F)$ comes from disintegration of
$G(F)\backslash G(\A_F)$ along this central fiber, parametrized over a
lift $x$ by $c\mapsto cx$. The orbital integrals on $G(\A_F)$ use the
same product $dg$.

Let $\psi_{\Q}$ be the standard additive character of
$\Q\backslash\A_{\Q}$ with real component $x\mapsto e^{2\pi i x}$, and
set $\psi=\psi_{\Q}\circ\operatorname{Tr}_{F/\Q}$ using the ad\`elic
trace. The trace maps $F$ to $\Q$, so $\psi$ is trivial on $F$. Write
$\psi_v$ for the local component at $v$. On $N(F_v)$ use the character
$u\mapsto\psi_v(\sum_{i=1}^{n-1}u_{i,i+1})$ for $\pi_v\otimes\chi_v$
and its inverse for $\tpi_v$. The resulting characters on $N(\A_F)$
are trivial on $N(F)$. Put $R_v(s)=L(s,(\pi_v\otimes\chi_v)\times\tpi_v)$.
For Whittaker vectors in these models and a Schwartz--Bruhat row test
$\Phi_v$, set
\[
 Z_v(s;W^\chi,W',\Phi_v)=\int_{N(F_v)\backslash G(F_v)}
   W^\chi(g)W'(g)\Phi_v(e_ng)|\det g|_v^s\,dg,
 \qquad e_n=(0,\ldots,0,1).
\]

For a compact smooth group test $f_v$ acting with finite rank, define
$\Zc_{v,s}(f_v,\Phi_v)$ by contracting the tensor of $\pi_v(f_v)$
against this integral, twisting its first Whittaker vector by
$\chi_v(\det g)$ and dividing by the primitive factor $R_v(s)$.
Bilinearity in the vectors makes the contraction independent of the
rank-one decomposition. We will choose restricted tensors
$f=\otimes_v f_v$ and $\Phi=\otimes_v\Phi_v$ whose normalized
contractions are entire, equal to one almost everywhere, and nonzero
at $s_0$.

A finite place is unramified for the spherical calculation if $\pi_v$
is spherical for $K_v$, $\chi_v$ is trivial on $\oo_v^\times$, and
$\psi_v$ has conductor $\oo_v$. At such a place other than the
auxiliary place, take $f_v=\one_{K_v}$ and
$\Phi_v=\one_{\oo_v^{1\times n}}$. The group test acts as the
probability Haar projector, represented by the tensor of a spherical
pair. Normalize the local pairing and the two Whittaker values at the
identity to one. With these choices and the unit volume of $N(\oo_v)$,
the equal-rank spherical calculation of Cogdell~\cite[\S1.2]{Cogdell}
gives $Z_v(s;W^\chi,W',\Phi_v)=R_v(s)$. Thus the normalized contraction
is identically one. The other nonauxiliary finite places are
exceptional, including those where $\pi_v$ is spherical but $\chi_v$ or
$\psi_v$ is ramified. At these places and at infinity the tests are
chosen individually.

At each exceptional finite place the two local inputs are irreducible,
admissible and generic. Indeed, the local components of a cuspidal
representation of $\GL_n$ are generic, and contragredience and
determinant twisting preserve genericity. For such a pair with
opposite Whittaker characters and Schwartz--Bruhat row data, the
equal-rank integrals span the fractional ideal
$R_v(s)\C[q_v^{-s},q_v^s]$ by
Jacquet--Piatetski-Shapiro--Shalika~\cite{JPSS}, (2.4.1),
Theorem (2.7)(i)--(ii), pp.~390--391. After dividing by $R_v(s)$, a
finite Laurent-polynomial combination of normalized integrals equals
one. Evaluation at $s_0$ is defined because $q_v^{-s_0}\ne0$, so one
normalized integral for a pure pair and a row test is nonzero there,
even if $R_v(s)$ has a pole.

At infinity the trace characters are standard in the sense of
Jacquet~\cite{Jacquet}: $x\mapsto e^{\pm2\pi ix}$ over $\R$ and
$z\mapsto e^{\pm2\pi i(z+\bar z)}$ over $\C$. Both Langlands quotients
are generic by the same properties as at finite places. For the
ordering of the inducing data in Jacquet's Lemma~2.5, the lemma and the
paragraph following it show that the kernel of each quotient is zero.
Thus both standard modules are irreducible. Equation (2.6) of the same
reference is the equal-rank integral, and Theorem~2.1(ii) makes it a
holomorphic multiple of the primitive factor. Theorem~2.7(ii)
expresses that factor for the two irreducible standard modules as a
finite sum of integrals with $K_v\times K_v$-finite tensor data and
standard Schwartz functions. Section~15 gives the proof of the
compact-finite realization, with the equal-rank case indicated by
analogy. The appendix in Section~16 treats the local $L$- and epsilon
factors.

Expand each tensor datum as $b_i=\sum_j u^\chi_{ij}\otimes\ell_{ij}$
with $K_v$-finite entries. The finite sums of isotypic spaces
corresponding to the types of $b_i$ lie in the compact-finite parts of
the modules and are finite-dimensional by admissibility. The
expansion can therefore be taken in their algebraic tensor product.
Let $W^\chi_{ij}$ and $W'_{ij}$ be the corresponding Whittaker
functions and $\Phi_i$ the accompanying Schwartz function. Linearity
and normalization give
\[
 \sum_{i,j}\frac{Z_v(s;W^\chi_{ij},W'_{ij},\Phi_i)}{R_v(s)}=1.
\]
The identity holds first in the convergence half-plane and then
everywhere by Theorem~2.1(ii). Evaluating the holomorphic quotients at
$s_0$ gives a pure-vector triple of nonzero normalized value, including
when $R_v$ has a pole there.

At each of these places transfer the first Whittaker function back to
$\pi_v$ by $W_u(g)=\chi_v(\det g)^{-1}W^\chi(g)$. The twist is trivial
on $N(F_v)$, so the Whittaker character is unchanged. At infinity the
determinant character restricts to a character of $K_v$. Tensoring the
compact types by it preserves compact finiteness, including for real
sign twists. The nonvanishing so far uses unrestricted data. To
arrange support at the auxiliary place we use the following lemma.

\begin{lemma}\label{localtest}
At a finite place unramified for $\pi,\chi,\psi$ with residue size
$q>n$, there exist a compact smooth matrix test and a Schwartz--Bruhat
row test with nonzero normalized contraction at $s_0$. Every pair in
the product of their supports consists of a regular semisimple matrix
and a cyclic row for it.
\end{lemma}

\begin{proof}
Write $k=F_v$, let $\oo$ be its integer ring with uniformizer
$\varpi$, and put $q=|\oo/\varpi|>n\ge2$. In this proof write
$G=\GL_n(k)$, $K=\GL_n(\oo)$, $K_j=\ker(K\to\GL_n(\oo/\varpi^j))$,
$H=K/K_1=\GL_n(\F_q)$, and $R=k^{1\times n}$. Let $N$ be the upper
unitriangular subgroup. We abbreviate the local representation and
characters to $\pi,\chi,\psi$. Thus $\pi$ is irreducible, admissible,
generic and unramified, $\chi$ is unramified of finite order, and
$\psi$ has conductor $\oo$. Use the measures fixed above.

For $u\in\pi$ and $\ell\in\tpi$, let $Z_s^\circ(u,\ell,\Phi)$ be the
continuation of
\[
 \int_{N\backslash G} W_u(x)W'_{\ell}(x)\Phi(e_nx)
                   \chi(\det x)|\det x|^s\,dx
\]
divided by $L(s,(\pi\otimes\chi)\times\tpi)$. Here the Whittaker
characters are the opposite characters attached to $\psi$ and
$\psi^{-1}$. For a group test $f$, write
$\pi(f)=\sum_i u_i\otimes\ell_i$ with
$(u_i\otimes\ell_i)(a)=\ell_i(a)u_i$, and put
$D_s(f,\Phi)=\sum_i Z_s^\circ(u_i,\ell_i,\Phi)$. Such a decomposition
with smooth dual vectors exists because $f$ is bi-invariant under a
compact open subgroup: the operator factors through the averaging
projection and has image in the same invariant space, which is
finite-dimensional by admissibility. The bilinear integral gives the
same contraction for every decomposition. With
$\Phi_0=\one_{\oo^{1\times n}}$, the spherical calculation gives
$D_{s_0}(\one_K,\Phi_0)=1$.

We first establish a finite-group identity to detect a coset of $K_1$
with squarefree reduction. For each partition $\mu$ of $n$ let
$m_d(\mu)$ count its parts of size $d$. Let $b_\mu\in H$ have squarefree
characteristic polynomial whose irreducible factor degrees form $\mu$.
Such a matrix exists for every $\mu$. There are $q-1\ge n$ nonzero
roots for the degree-one factors. For $2\le d\le n$, every element of
$\F_{q^d}$ of degree smaller than $d$ lies in a subfield of degree at
most $\lfloor d/2\rfloor$ over $\F_q$. There are at most
$\sum_{i=1}^{\lfloor d/2\rfloor}q^i\le q^{d-1}$ such elements. The
inequality is an equality for $d=2$; for $d\ge3$ the sum is less than
$q^{\lfloor d/2\rfloor+1}/(q-1)\le q^{d-1}$. The remaining elements
number at least $q^{d-1}(q-1)\ge n$. Their Frobenius orbits supply at
least $n/d$ distinct monic irreducibles with nonzero constant term.
This suffices because $m_d(\mu)\le n/d$. Form the product of the
chosen distinct factors and take its companion matrix.

For every linear combination $C$ of the irreducible characters of
$H$ occurring in the full flag permutation representation, we claim
that
\begin{equation}
 \frac1{|H|}\sum_{b\in H} C(b)=\sum_{\mu\vdash n}\frac{C(b_\mu)}{z_\mu},
 \qquad z_\mu=\prod_{d\ge1}d^{m_d(\mu)}m_d(\mu)!.
 \label{flag-mean}
\end{equation}
To prove the identity, let $P_\lambda$ be the permutation character
on flags with ordered successive dimension increments
$\lambda_1,\lambda_2,\ldots$. Let $Q_\lambda$ be the $S_n$ permutation
character on ordered set decompositions with those block sizes. The
Gram matrices of the two families coincide. In each case the inner
product counts orbits on pairs of objects, since the product of the
characters counts fixed pairs. For two ordered set decompositions,
the orbits are classified by the matrix of intersection sizes, with
row and column sums given by the two lists of block sizes. For flags
$(U_i),(V_j)$ set $I_{ij}=U_i\cap V_j$. The corresponding matrix
entry is
\[
 \dim I_{ij}-\dim I_{i-1,j}-\dim I_{i,j-1}+\dim I_{i-1,j-1}.
\]
This is the dimension of a complement of $I_{i-1,j}+I_{i,j-1}$ in
$I_{ij}$. Choose these complements in increasing order of $i+j$.
The relation $I_{i-1,j}\cap I_{i,j-1}=I_{i-1,j-1}$ shows inductively
that $I_{ij}$ is the direct sum of the complements indexed by the
rectangle up to $(i,j)$. Bases for the complements give a common
adapted basis for the flags. The matrix therefore determines the
orbit, and a direct sum of spaces with the prescribed dimensions
realizes every matrix with the required row and column sums.

Let $A_{\lambda\mu}=Q_\lambda(\sigma_\mu)$ for a permutation
$\sigma_\mu$ of cycle type $\mu$. This counts assignments of the
individual cycles to the ordered blocks of sizes $\lambda$. Each
block needs at least one cycle, and with equally many cycles and
blocks the types must coincide. Ordering partitions by increasing
number of parts, in the same order in both indices, makes $A$ upper
triangular, with diagonal $a_\mu=\prod_d m_d(\mu)!$. The proportion
of permutations of type $\mu$ is $1/z_\mu$, by dividing the count of
cycle descriptions by the rotations of each cycle and by permutations
of equal-length cycles. Hence the common Gram matrix is
$\Gamma=A\operatorname{diag}(1/z_\mu)A^{\mathsf t}$.

The Gram determinant is one. To see this, let $p(N)$ count partitions
of $N$, with $p(0)=1$. Removing $j$ parts of size $d$ gives
$\#\{\mu\vdash n:m_d(\mu)\ge j\}=p(n-dj)$ when $dj\le n$. Therefore
\[
 \prod_{\mu\vdash n}\prod_d m_d(\mu)!
 =\prod_{dj\le n} j^{p(n-dj)}
 =\prod_{dj\le n} d^{p(n-dj)}
 =\prod_{\mu\vdash n}\prod_d d^{m_d(\mu)},
\]
where $d,j$ are positive integers and the middle equality interchanges
them. It follows that $\det\Gamma=\prod_\mu a_\mu^2/z_\mu=1$.

Let $M$ be the multiplicity matrix for the irreducible $H$-characters
in the $P_\lambda$, retaining only nonzero columns. Orthogonality gives
$\Gamma=MM^{\mathsf t}$. If there are $r$ partitions, Cauchy--Binet
expresses $\det\Gamma=1$ as a sum of squares of integral $r$-column
minors. There is exactly one nonzero minor, whose columns form a
basis. Any further nonzero column has a nonzero coefficient on some
basis column and can replace it to give a second nonzero minor.
Thus there are no further columns. In particular the $P_\lambda$
span all irreducible characters occurring in any of the flag modules,
including the full flag module ($\lambda=(1^n)$).

For $b_\mu$, the Chinese remainder idempotents decompose the
$\F_q[X]$-module with $X$ acting by $b_\mu$ into one simple summand per
irreducible factor. Every invariant subspace is the sum of a subset
of these summands, by applying the idempotents and using simplicity.
Consequently $P_\lambda(b_\mu)=Q_\lambda(\sigma_\mu)$: both sides count
assignments of the summands or cycles to the ordered blocks. The two
permutation characters have mean one by transitivity. This proves
\eqref{flag-mean} for $P_\lambda$ and hence on their span.

We apply the identity to the matrix test. Put $V=\pi^{K_1}$. The
restricted pairing identifies $(\tpi)^{K_1}$ with $V^*$ because an
invariant functional factors through the averaging projection
$P_{K_1}$, and composition with that projection extends any
functional on $V$ to an invariant smooth functional. The same
argument applies to $K$. Define $A_0\in\operatorname{End}(V)$ by
$\ell(A_0u)=Z_{s_0}^\circ(u,\ell,\Phi_0)$. Simultaneous translation
of $u$ and $\ell$ by $g\in K$ evaluates the Whittaker functions at
$xg$. The right-invariant quotient measure, $\Phi_0$ and the
unramified determinant weight are unchanged by that substitution.
The calculation is valid first in the convergence half-plane and then
after normalization and continuation, so $A_0$ commutes with $H$.

For $b\in K$ let $f_b$ be the probability density on $bK_1$. Then
$\pi(f_b)=\pi(b)P_{K_1}$. Taking a basis of $V$ and extending the dual
basis through the projection gives the class function
\[
 C(\bar b)\coloneqq D_{s_0}(f_b,\Phi_0)=\tr(A_0\pi(\bar b)|_V).
\]
On each isotypic summand $\rho\otimes E_\rho$ of $V$, Schur's lemma
writes $A_0$ as $1\otimes A_\rho$. Thus $C$ is the sum of the
characters $\operatorname{ch}_\rho$ with coefficients
$\tr(A_\rho)$, which need not be positive. The mean of $C$ is one:
the mean of the densities is $\one_K$, whose operator is the
spherical tensor $u_0\otimes\ell_0$.

The spherical principal-series realization~\cite[\S1.2]{Cogdell}
makes $V$ a subquotient of the full flag permutation module of $H$.
In fact $K$ is transitive on complete $k$-flags because their
intersections with $\oo^n$ are nested saturated submodules and the
successive quotients are free over the discrete valuation ring. An
adapted basis gives the Iwasawa decomposition
$G=B_{\mathrm{up}}(k)K$, where $B_{\mathrm{up}}$ is the upper Borel.
The normalized unramified inducing character is trivial on
$B_{\mathrm{up}}(k)\cap K$. Thus the induced model restricts to smooth
functions on $(B_{\mathrm{up}}(k)\cap K)\backslash K$, and its
$K_1$-invariants are functions on $B_{\mathrm{up}}(\F_q)\backslash H$:
the integral upper triangular subgroup surjects onto
$B_{\mathrm{up}}(\F_q)$. Taking $K_1$-invariants is exact, since
averaging lifts invariant vectors through a surjection. This proves
the subquotient assertion and allows us to use \eqref{flag-mean}.

We obtain $\sum_\mu C(b_\mu)/z_\mu=1$. Choose a type with
$C(b_\mu)\ne0$, and let $b$ be any lift of $b_\mu$ to $K$. Every matrix
in $bK_1$ has unit discriminant, because its characteristic polynomial
reduces to the same squarefree polynomial. Thus
$D_{s_0}(f_b,\Phi_0)\ne0$ on a coset of regular semisimple matrices.

We now use equivariance to pass from this coset to the cyclic pairs it
contains. All spaces in the local argument have a basis of compact
open sets. Indicators of such sets span the locally constant tests
of compact support. On products, the corresponding rectangles
suffice, by finite covers and inclusion--exclusion. Thus $D_s$ extends
from product tests to a distribution on $G\times R$. The extension
is well defined: refine the coordinate partitions of any finite sum
of product tests to disjoint compact opens and use bilinearity.
Restriction to an open set is defined by extension by zero.

For $g\in G$ put $r_g(B,w)=(g^{-1}Bg,wg)$ and
$\nu_s(g)=\chi(\det g)|\det g|^s$. For every test $\mathcal J$,
\begin{equation}
 D_s(\mathcal J\circ r_g^{-1})=\nu_s(g)D_s(\mathcal J).
 \label{equiv}
\end{equation}
For a product test the new operator is
$\pi(g^{-1})\pi(f)\pi(g)$, with tensor entries
$\pi(g^{-1})u_i$ and $\tpi(g^{-1})\ell_i$. Both Whittaker arguments
and the row argument are therefore transformed by $x\mapsto xg^{-1}$.
With the right-invariant quotient measure, $x=yg$ contributes exactly
$\nu_s(g)$. The calculation holds first for $\Re s$ large and then
by normalized continuation. Linearity gives \eqref{equiv}.

We claim that on any conjugation-invariant open set
$\Omega\subset G$ of regular semisimple matrices, a distribution $D$
on $\Omega\times R$ satisfying \eqref{equiv} with $\nu=\nu_{s_0}$
is zero if it vanishes on cyclic pairs. Fix $B_0\in\Omega$ and let
$E=k[B_0]=\prod_{j=1}^m E_j$ be its \'etale algebra. The distinct
eigenvalues of $B_0$ show that its minimal and characteristic
polynomials coincide. Each simple component of $E$ occurs once in
$R$, as can be seen after extending scalars to a splitting field.
Thus $R$ is free of rank one for the right action of $E$. Fix an
identification $R\simeq E$.

The characteristic-polynomial coefficient map $\operatorname{cp}$ on
$E$ is polynomial between $n$-dimensional $k$-spaces. Over a splitting
field its derivative at $B_0$ sends the eigenvalue increments $v_i$
to $-\sum_i v_i\prod_{j\ne i}(X-\lambda_j)$. Evaluating at the distinct
$\lambda_i$ proves that the derivative is invertible, also over $k$.
There is consequently an open neighborhood $U\subset E^\times\cap\Omega$
of $B_0$ on which $\operatorname{cp}$ is a homeomorphism onto an open
set of coefficients. Explicitly, translate $B_0$ and its image to the
origins and invert the linear term. The resulting map is
$x\mapsto x+\mathcal R_{\mathrm{loc}}(x)$, where $\mathcal R_{\mathrm{loc}}$
has degree at least two in
every term. On a sufficiently small closed and open ball for the
maximum norm, $\mathcal R_{\mathrm{loc}}$ has Lipschitz constant less than one and
vanishes at zero. For $y$ in that ball the iteration
$x\mapsto y-\mathcal R_{\mathrm{loc}}(x)$ remains in the ball and has a unique fixed
point. The same estimate gives
$\|(x+\mathcal R_{\mathrm{loc}}(x))-(x'+\mathcal R_{\mathrm{loc}}(x'))\|=\|x-x'\|$,
proving the
homeomorphism on the ball. Shrink it so that $U\subset E^\times\cap\Omega$.

Let $X_U$ be the set of pairs $(B,w)$ with
$\operatorname{cp}(B)\in\operatorname{cp}(U)$ and $w\in R$. We have a
surjection with continuous local sections
\begin{equation}
 p:U\times G\times E\longrightarrow X_U,\qquad
 (a,h,u)\longmapsto(h^{-1}ah,uh),
 \label{fiber}
\end{equation}
where $u$ in the row expression is identified with its row in $R$.
Indeed, the squarefree characteristic polynomial of $B$ makes its
row module free of rank one over $k[B]$, so $B$ has a cyclic row $c$.
In a neighborhood where $c$ remains cyclic, form $S_B$ with rows
$cB^i$, $0\le i<n$. Put
$a=(\operatorname{cp}|_U)^{-1}(\operatorname{cp}(B))$. The matrix
$S_a$ with rows $c_0a^i$, for a fixed generator $c_0$ of the right
$E$-module $R$, is invertible because the minimal polynomial of $a$
has degree $n$ and hence $k[a]=E$. Both row bases give the same
companion matrix: the first $n-1$ rows shift to the next row, and the
characteristic polynomial determines the last. Therefore
$h_B=S_a^{-1}S_B$ satisfies $h_B^{-1}ah_B=B$, and taking
$u=wh_B^{-1}$ gives the local section. In particular
$X_U\subset\Omega\times R$ by conjugation invariance.

The fibers in \eqref{fiber} are precisely
\[
 (a,h,u)\sim(a,th,ut^{-1})\qquad(t\in T\coloneqq E^\times).
\]
Indeed the coefficient map determines $a$, and its centralizer is
the group of $E$-linear automorphisms of the free rank-one module.
The continuous sections trivialize the fibers: relative to the
section with group coordinate $h_B$, the fiber coordinate of a lift
is $hh_B^{-1}\in T$.

For a test $L$ on the domain of \eqref{fiber}, define
\[
 (p_!L)(p(a,h,u))=\int_T L(a,th,ut^{-1})\,dt.
\]
Haar invariance makes this independent of the representative. Its
support is contained in the compact image of $\operatorname{supp} L$.
In each trivialization, restrict over a compact open neighborhood and
expand the resulting test in a finite sum of product tests to see
that $p_!L$ is locally constant. The map $p_!$ is surjective: split a
downstairs test into compact open pieces in section neighborhoods and
multiply each by a compactly supported locally constant fiber test of
integral one. This argument also applies over the open set of cyclic
pairs and its preimage, since cyclicity is preserved in \eqref{fiber}
and by the fiber action.

Lift the distribution by $\widetilde D(L)=D(p_!L)$. It inherits the
right equivariance \eqref{equiv} in the variable $h$, because
$p(a,hg,u)=r_g(p(a,h,u))$. It is invariant under pullback by the
fiber action by the definition of $p_!$. For a fixed test $J(a,u)$
put $\Psi_J(\phi)=\widetilde D(J\otimes\phi)$ for a test $\phi$ in $h$.
We have $\Psi_J(\phi(\cdot\,g^{-1}))=\nu(g)\Psi_J(\phi)$. Thus
$\phi\mapsto\Psi_J(\nu^{-1}\phi)$ is right invariant and so, by Haar
uniqueness, is a scalar multiple of integration. One can see this
uniqueness on indicators of compact open cosets by subdivision into
cosets of a common subgroup. Denote the scalar by $\Theta(J)$, which
is linear in $J$ by evaluation on a fixed test of Haar integral one.
It follows that
\[
 \widetilde D(J\otimes\phi)=\Theta(J)\int_G\nu(h)\phi(h)\,dh.
\]
The Haar measure is also left invariant, since multiplying additive
matrix measure by $|\det h|^{-n}$ cancels the Jacobian $|\det g|^n$
for multiplication on either side. Substituting $h'=th$ in the
weighted integral with $\phi(th)$ gives the factor $\nu(t)^{-1}$.
Fiber invariance of $\widetilde D$ now reads
\begin{equation}
 \Theta(J(a,ut^{-1}))=\nu(t)\Theta(J(a,u)).
 \label{fiber-equiv}
\end{equation}
In particular, no additive row measure enters \eqref{fiber-equiv}.

Write $u=(u_1,\ldots,u_m)$ in the field factors of $E$. Since $k[a]=E$,
the rows cyclic for $a$ have every component nonzero. The map
\eqref{fiber} preserves cyclicity, so the assumed vanishing of $D$
implies $\widetilde D(J\otimes\phi)=0$ for $J$ supported where all
components are nonzero. Choose $\phi$ with weighted integral one to
obtain the same vanishing for $\Theta$.

For $0\le r\le m$ let $Z_r$ be the closed subset of $U\times E$ where
at most $r$ components are nonzero, and let $Z_{-1}=\varnothing$. A
distribution vanishing off a closed set factors through restriction
to that set. A locally constant test that is zero there has support
disjoint from it, and every compact open subset of the closed set is
the trace of a finite union of ambient compact opens: use relative
openness to choose neighborhoods with trace contained in the subset,
then use compactness to take a finite cover. Thus tests on the closed
set extend, and the factorization follows. In particular $\Theta$
factors through $Z_{m-1}$, still satisfying \eqref{fiber-equiv} since
these sets are $T$-invariant.

Suppose that $\Theta$ factors through $Z_r$ with $r<m$. On
$Z_r\setminus Z_{r-1}$ the locus with a fixed set of $r$ nonzero
positions is both open and closed: requiring those $r$ components
to be nonzero specifies it. Choose an omitted position $j$ and take
$t\in T$ equal to a uniformizer of $E_j$ in that position and one in
the others. Then $t$ acts trivially on this locus, but
\[
 |\nu(t)|=|\Nm_{E_j/k}(t_j)|^{\Re s_0}<1.
\]
Here the determinant on the rank-one $E$-module is the product of
field norms, and $\chi$ is unitary. By \eqref{fiber-equiv} the
restriction to this locus is zero. Doing this for every set of
nonzero positions shows that $\Theta$ factors through $Z_{r-1}$.
Descending to $Z_{-1}$ gives $\Theta=0$, hence $\widetilde D=0$ on
product tests and then on every test. Surjectivity of $p_!$ gives
$D|_{X_U}=0$. The sets $X_U$ cover $\Omega\times R$, so partitioning a
compact support among them proves the claim.

Return to the coset $bK_1$ with $D_{s_0}(f_b,\Phi_0)\ne0$. If
$D_{s_0}$ vanished on cyclic tests over it, \eqref{equiv} would give
vanishing on cyclic tests over every conjugate coset. These cosets
form a conjugation-invariant open set of regular semisimple matrices.
Partitioning compact supports extends the vanishing to all cyclic
tests there. The claim would then give vanishing on the whole open
set, contradicting the value at $(f_b,\Phi_0)$. Thus the restriction
to cyclic pairs with matrix in $bK_1$ is nonzero.

The cyclic determinant is continuous, so its nonvanishing locus over
$bK_1$ has a basis of rectangles $b'K_j\times \mathcal C_{\mathrm{row}}$, with $b'K_j\subset bK_1$ and
$\mathcal C_{\mathrm{row}}$ a compact open row ball. Nonempty intersections are again such
rectangles. By finite covers and inclusion--exclusion their indicators
span the tests in this locus, so one rectangle has nonzero value.
Take $f=\one_{b'K_j}/\operatorname{vol}(K_j)$ and
$\Phi=\one_{\mathcal C_{\mathrm{row}}}$.
The product support is that rectangle and $D_{s_0}(f,\Phi)\ne0$.
The matrices have unit discriminant, and normality of $K_j$ in $K$
makes $f$ bi-$K_j$-invariant.
\end{proof}

Choose a place $v_*$ as in the lemma. There are only finitely many
exceptional places and the residue sizes are unbounded. Keep the
test pair at $v_*$ unchanged. Its group test is bi-invariant under a
compact open subgroup and acts with finite rank by admissibility.

At each exceptional nonauxiliary finite place and each archimedean
place we realize the selected $u\otimes\ell$ on the original $\pi_v$.
We view $\ell$ as a linear functional through the complex-bilinear
contragredient pairing. The local Hilbert factors are irreducible
unitary representations of the full local groups. The compact-level
and compact-type modules are admissible by Cogdell~\cite[Lecture~3]{CogdellFunct},
Theorem~3.6, Definition~3.5 and the comparison following it, and
Corollary~3.2.1. To check the dimension in the Hilbert realization,
tensor the smooth fixed space or finite sum of smooth compact
isotypic spaces with fixed nonzero compatible vectors at the other
places, taking the reference vectors almost everywhere. This embeds
it in one finite-dimensional global level-and-type space. Finite-place
fixed vectors are smooth. At infinity, projecting the dense space of
smooth vectors onto the specified types gives a finite-dimensional
smooth space, which is closed and therefore equals the Hilbert
projected space.

At a finite place take $e$ to be probability Haar measure on a compact
open subgroup $J\subseteq K_v$ fixing $u$ and $\ell$. At infinity
use the density $\sum_{\tau\in\mathcal T}\dim(\tau)\overline{\tr\tau}$
against probability Haar measure on $K_v$, where $\mathcal T$ contains
the types of $u$ and the duals of the types of $\ell$. The orthogonal
projector $P=\pi_v(e)$ has a finite-dimensional smooth range $E$, with
$Pu=u$ and $\ell P=\ell$. The latter equality follows because the
contragredient transfers the compact measure by inversion.

The image of $e*C_c^\infty(G(F_v))*e$ on $E$ is a unital algebra.
Compactly supported approximate identities, convolved with $e$ on
both sides, approximate the identity there, and the image is
finite-dimensional and closed. This algebra acts irreducibly. If an
invariant subspace contains a nonzero $x$, approximate point masses
at $g$ show that it contains $P\pi_v(g)x$ for every $g$. The full
orbit has dense linear span by irreducibility, so its projections
span $E$. Burnside's matrix algebra theorem applied to the
convolution algebra gives all of $\operatorname{End}(E)$. A test
realizing $B=(u\otimes\ell)|_E$ acts on the full space by $BP$, or
$x\mapsto\ell(x)u$ on smooth vectors. This test $f_v$ is bi-$J$-invariant
at finite $v$ and $K_v\times K_v$-finite at infinity. Its normalized
contraction is the selected value, and no change is made to the
auxiliary test.

\subsection{Isolation and the common integral}

We isolate the finite-rank operator on the $\pi$-summand and pair its
kernel on the diagonal with a row Eisenstein series. Choose a finite
set $T$ containing $v_*$, all exceptional finite places, including the
spherical ones, and the fixed exceptional places for the multiplier.
The tests are bi-invariant under compatible compact open subgroups at
these places, hyperspecial outside $T$, and jointly bi-compact-finite
at infinity. We use Beuzart-Plessis--Liu--Zhang--Zhu~\cite{BPLZZ},
Sections~2.3 and 3.1, Definitions~3.1--3.5 and Theorems~2.13 and 3.6.
Theorem~3.6 applies to the full level-fixed space. For split $G$ the
maximal $F$-split central torus is the scalar group. Use the
restriction of $\omega$ to the central subgroup in the theorem and
retain the invariant subspace of full central character $\omega$.
Thus no norm twist is needed in isolation.

We check the non-CAP hypothesis by the pole at one. If the spherical
data outside a finite set agreed with cuspidal inducing data
$\sigma_j$ of a proper parabolic, with $n_j<n$ and any norm shifts
absorbed in $\sigma_j$, we would have
\[
 L^{S'}(s,\pi\times\tpi)=\prod_j L^{S'}(s,\sigma_j\times\tpi),
\]
with a fixed finite deletion $S'$ and with the archimedean factors
omitted. The left side retains the simple pole at $1$.
M\"uller--Speh~\cite[Proposition~3.3]{MS} bound the absolute values
of the unitary cuspidal exponents by $1/2-1/(n^2+1)$ at every place.
The shifted tempered factors in the tensor with the contragredient
therefore have arguments of positive real part at $1$, so the
omitted factors are regular and nonzero there. The right side is
entire by unequal-rank Rankin--Selberg entireness
(Jacquet--Shalika~\cite{JS} and
Pascadi--Thorner~\cite[\S3.2, (3.7)--(3.8)]{PT}), since shifts and
multiplication by reciprocal primitive factors preserve entireness.
This contradiction establishes the required hypothesis.

Strong multiplicity one identifies the surviving cuspidal
representation with $\pi$, and cuspidal multiplicity one gives a
single copy. The multiplier equals one on this copy. Convolution
preserves the orthogonal complement of $\pi$, but its image after
isolation lies in the $\pi$-summand on the full level-fixed space.
It is therefore zero on the complement, and the level projection
extends this assertion by bi-invariance. The isolated test $h$
acts on the space of central character $\omega$ by the original
operator $\pi(f)$ on that summand and by zero elsewhere. It keeps
the finite factors at $T$, including the test at $v_*$, and may
change spherical factors at finitely many other places. The row
test $\Phi$ is unchanged. The test $h$ is a finite sum of tensors
with compact finite factors and joint algebraic-Schwartz decay in
the matrices and their inverses at infinity.

Define the central projection and rational kernel by
\[
 H(g)=\int_{Z(\A_F)}h(zg)\omega(z)\,d^\times z,
 \qquad K_H(x,y)=\sum_{B\in Z(F)\backslash G(F)}H(x^{-1}By).
\]
The sum converges locally uniformly with all archimedean
derivatives. At finite places the determinant bounds the scalar
valuations in the projection to a bounded number of shells. At a
standard place the projection is supported on $F_v^\times K_v$ and
has value $\omega_v(z)^{-1}$ on $zK_v$. At infinity, rescaling $r$
shows that integration of
$(r\|g_v\|+r^{-1}\|g_v^{-1}\|)^{-L}$ against $dr/r$ gives a constant
times $(\|g_v\|\|g_v^{-1}\|)^{-L/2}$. On fixed determinant ranges
this decays faster than every power of $1+\|g_v\|$ for $L$
sufficiently large. The algebraic Schwartz bounds give the same
estimate after any fixed invariant differentiation.

For $x,y$ in compact sets the determinants of contributing $B$ have
valuations divisible by $n$ outside a fixed finite set $S$. Their
classes modulo $n$th powers are finite by finiteness of the $n$-torsion
of the $S$-ideal class group and of the $S$-units modulo $n$th powers;
the exact sequence is given in the proof of Proposition~\ref{normal}.
Scale
$B$ to put its determinant in a fixed finite set of representatives.
The compact finite supports bound all entry denominators, since the
lifts $x,y$ contribute only bounded denominators. The entries then
belong to a fixed fractional ideal. In the Minkowski embedding the
number of such matrices of norm at most $U$ is
$O((1+U)^{n^2[F:\Q]})$. The rapid decay is summable against this
count, uniformly on compact sets and also for derivatives.

Scalar saturation preserves the auxiliary support condition.
Unfolding the scalar projection and the rational sum against
compactly supported sections gives the convolution kernel by
quotient disintegration. The substitution $z'=zz_0$ gives
$H(z_0g)=\omega(z_0)^{-1}H(g)$, the transformation required for
convolution on the space of character $\omega$. Equality of the
operators implies equality of their smooth equivariant kernels:
one tests against smooth compactly supported sections of the
central-character line bundle in local quotient charts. Hence
$K_H$ is the kernel of $\pi(f)$ on the $\pi$-summand extended by
zero, and its diagonal is central-invariant.

With the original row test, define
\begin{equation}
 \begin{split}
 I(s)&=\int_{[G]}K_H(x,x)E(x,s)\,dx,\\
 E(x,s)&=\chi(\det x)|\det x|_{\A_F}^{s}
 \int_{F^\times\backslash\A_F^\times}
 \sum_{0\ne w\in F^{1\times n}}\Phi(cwx)\chi(c)^n|c|_{\A_F}^{ns}\,d^\times c.
 \end{split}\label{common}
\end{equation}
Rational scalars permute the rows and have trivial character and
id\`ele norm, so the inner integral is defined on the scalar quotient.
A change of rational row also gives left $G(F)$-invariance. Under
$x\mapsto z_0x$, the substitution $c'=cz_0$ in the inner integral
contributes $\chi(z_0)^{-n}|z_0|^{-ns}$, canceling the change of the
outer factor. The series $E$ is used without division by
$L(ns,\chi^n)$.

\begin{lemma}\label{spec}
On $\Re s>n$, the integral \eqref{common} satisfies
\[
 I(s)=c_\pi R^*(s)A(s),\qquad
 A(s)=\prod_v\Zc_{v,s}(f_v,\Phi_v),
\]
where $c_\pi\ne0$ is constant, $A$ is entire, and $A(s_0)\ne0$.
\end{lemma}

\begin{proof}
The global pairing and the two opposite Whittaker functionals factor
on restricted tensors as $c_0\prod_v\langle\ ,\ \rangle_v$ and
$c_\pm\prod_v\lambda_v^\pm$, respectively. This uses uniqueness of
invariant pairings and Whittaker functionals and global genericity
of cuspidal $\GL_n$ (Cogdell~\cite[\S\S1.1.3, 1.2]{Cogdell}). To
see the constants, fix the spherical reference pairs almost
everywhere with pairings and Whittaker values normalized to one.
Uniqueness in each variable in any finite set gives the product on
that set of tensors. Evaluation on the reference vectors makes the
constants compatible as the set increases. They are nonzero by
nondegeneracy and global genericity, since such tensors are dense at
each finite level. The Whittaker functional is continuous on smooth
vectors by Sobolev embedding on the compact unipotent quotient, so
the factorization applies also to right translates.

Write $\pi(f)$ as a finite sum of pure tensor rank-one operators,
with spherical projections almost everywhere. For the corresponding
global vectors $u_i,\ell_i$, the kernel is
$c_0^{-1}\sum_i u_i(x)\ell_i(y)$ by the global pairing. In each
pairing with $E$, first combine the central fiber with $[G]$. The
nonzero rational rows are $e_n\gamma$ parametrized by
$\gamma\in P_n(F)\backslash G(F)$, where $P_n$ stabilizes $e_n$.
This yields an integral on $P_n(F)\backslash G(\A)$ of
$u_i(x)\ell_i(x)\Phi(e_nx)\chi(\det x)|\det x|^s$. The same
unfolding for absolute values is valid by Tonelli.

The cuspidal mirabolic expansion~\cite[\S1.1.3]{Cogdell} gives
$u_i(x)=\sum_{\gamma\in N(F)\backslash P_n(F)}W_{u_i}(\gamma x)$
with the unipotent quotient of mass one. It follows by successive
Fourier expansion in the last-column vector groups of $P_j$ for
$j=n,\ldots,2$. Cuspidality removes the trivial characters, and the
nonzero characters form a single $\GL_{j-1}(F)$-orbit with stabilizer
$P_{j-1}(F)$. For $\sigma=\Re s>n$, the sum of absolute term integrals
unfolds by Tonelli to
\[
 \int_{N(F)\backslash G(\A)}
   |W_{u_i}(x)\ell_i(x)\Phi(e_nx)|\,|\det x|^\sigma\,dx.
\]
We verify its finiteness. In Iwasawa coordinates
$x=u\,\mathrm{diag}(a_1,\ldots,a_n)k$ set $t_j=a_j/a_{j+1}$ for
$j<n$ and $t_n=a_n$. The triangular change preserves product
multiplicative measure. The inverse Borel modulus gives
$|t_j|^{-j(n-j)}$, while the determinant gives $|t_j|^{j\sigma}$,
so the resulting exponent is $j(\sigma-n+j)$.

Rapid decrease of compact-finite cusp forms on Siegel sets modulo
the unitary center bounds $\ell_i$ and every fixed right derivative
of $u_i$. Integration over the compact unipotent quotient gives the
corresponding derivative bounds for $W_{u_i}$. For $j<n$, right
multiplication by $k^{-1}(1+zE_{j,j+1})k$ at a place $v$ multiplies
this function by $\psi_v(t_{j,v}z)$. At an archimedean place,
differentiation gives arbitrary inverse powers of $1+|t_{j,v}|$,
using both real directions over $\C$. The bounds are uniform in
$k$ by compactness. At a finite place, invariance under a normal
congruence subgroup forces bounded denominators for $t_{j,v}$, and
at almost every place forces $t_{j,v}$ to be integral by the
unramified conductor of $\psi_v$. The row test on $t_ne_nk$ gives
corresponding decay and support for $t_n$.

At infinity the powers give integrability at zero and the rapid
decay gives integrability at infinity. At almost all finite places
the shell sums are bounded by the local factors of
$\prod_{j=1}^n\zeta_F(j(\sigma-n+j))$, finite for $\sigma>n$.
Exceptional finite places add only bounded shifts of the valuation
cutoffs in finitely many geometric series. This proves the required
absolute summability.

The left Whittaker equivariance of $W_{u_i}$ now gives the opposite
Whittaker coefficient of $\ell_i$ upon integration over
$N(F)\backslash N(\A)$. On $N(\A)\backslash G(\A)$ the remaining
integral factors into equal-rank zeta integrals, using the
factorization of Whittaker functionals, quotient disintegration and
absolute convergence. One can exhaust the restricted product by
imposing the standard compact at omitted places. Distributing the
finite sums of local rank-one tensors gives the product of the local
contractions. The constant is $c_+c_-/c_0$ times the positive
comparison of quotient measures. By construction each normalized
factor is entire and nonzero at $s_0$, including the auxiliary
factor, and almost all factors are identically one.
\end{proof}

\subsection{The geometric identity and its convergence}

The auxiliary support reduces the geometric expansion to regular
semisimple matrices with cyclic rows. We identify the rational orbits
of these pairs and prove that their pole-removed integrals sum normally.

In \eqref{common} combine the $c$ integration in $E$ with the quotient
by $Z(\A_F)$, setting $y=cx$. The determinant weights combine to
$\chi(\det y)|\det y|_{\A_F}^s$, and
$x^{-1}Bx=y^{-1}By$ because $c$ is central. Disintegration along the
fiber $F^\times\backslash\A_F^\times$ lifts the integral to
$G(F)\backslash G(\A_F)$. For a rational pair $(B\bmod Z(F),w)$ to
contribute, it must be regular semisimple and cyclic at $v_*$, hence
also over $F$. The action is $(B,w)\cdot g=(g^{-1}Bg,wg)$, with the
matrix taken modulo rational scalars.

The orbits are indexed by separable monic polynomials $P$ of degree
$n$ with $P(0)\ne0$, up to the scaling
$P\mapsto P_a$, where $P_a(t)=a^nP(t/a)$ for $a\in F^\times$.
Let $C_P$ be the row companion, so $e_1C_P^i=e_{i+1}$ for $0\le i<n$.
Let $S_B$ have rows $wB^i$. Multiplication on the right in this row
basis gives $S_B B S_B^{-1}=C_P$ and $wS_B^{-1}=e_1$. Thus the action
of $S_B^{-1}$ sends the pair to $(C_P\bmod Z(F),e_1)$. Put
$d_a=\operatorname{diag}(1,a,\ldots,a^{n-1})$.
Then $e_1d_a=e_1$ and $C_{P_a}=d_a(aC_P)d_a^{-1}$: the conjugate
has characteristic polynomial $P_a$, and its first-row iterates
are $a^ie_{i+1}d_a^{-1}=e_{i+1}$.

The rational stabilizer and its size are
\[
 S_P=\{d_a:a\in F^\times,\ P_a=P\},\qquad
 \iota_P=|S_P|,\qquad 1\le\iota_P\le|\mu_n(F)|.
\]
Indeed, a stabilizer element $g$ satisfies $C_Pg=agC_P$ and $e_1g=e_1$.
Taking determinants gives $a^n=1$. Iterating the relation gives
$e_{i+1}g=e_1C_P^ig=a^ie_{i+1}$, hence $g=d_a$. Conjugation forces
$P_a=P$, and the companion identity proves the converse. For example,
in degree two $P=t^2-2$ satisfies $P_{-1}=P$ as a polynomial. Then
$d_{-1}$ fixes the row and conjugates $C_P$ to $-C_P$, giving
$\iota_P=2$. In contrast, scaling $t^2+t-2$ by $-1$ gives $t^2-t-2$.
These polynomials lie in the same scalar orbit but $-1$ does not
stabilize either representative.

Unfolding a rational orbit gives an integral on
$S_P\backslash G(\A_F)$. The integrand is left $S_P$-invariant: the
row is fixed, the matrix changes by a rational scalar, and rational
character and norm factors are one. Counting measure on $S_P$ has
mass $\iota_P$, so integrating instead over $G(\A_F)$ requires the
reciprocal weight. There is no quotient by a global torus. The resulting
identity, whose absolute convergence we justify for $\Re s>1$, is
\begin{equation}
 \begin{split}
 I(s)&=\sum_{[P]}\frac{I_P(s)}{\iota_P},\\
 I_P(s)&=\int_{G(\A_F)}H(x^{-1}C_Px)\Phi(e_1x)
                          \chi(\det x)|\det x|_{\A_F}^s\,dx.
 \end{split}\label{geom}
\end{equation}
In $I_{P_a}$ substitute $x=d_ay$. The matrix becomes
$a y^{-1}C_Py$ and the row becomes $e_1y$. The measure is unchanged
and the additional factor is
$\omega(a)^{-1}\chi(\det d_a)|\det d_a|_{\A_F}^{s}=1$ by the
global character identities and the product formula. The same
substitution preserves absolute orbital integrals because the
characters are unitary. The group of scalars fixing $P$ is unchanged
by scaling $P$, so the integral and its weight are independent of
the representative.

For each finite $v$, let $\mathcal C_v$ be the union of the compact
matrix supports of the finitely many tensor summands of $h$ before
central projection. It is compact and equals $K_v$ almost everywhere.
After projection the support lies in the local scalar saturation.
Thus any orbit contributing to an absolute integral for one of the
tensors has a companion conjugate into $F_v^\times\mathcal C_v$ at
every finite $v$. We use all these orbits to choose common determinant
representatives, even when the complex integrals vanish or cancel.

\begin{proposition}\label{normal}
For the projected isolated tests, \eqref{geom} unfolds absolutely
on $\Re s>1$. The orbital integrals factor as
\[
 I_P(s)=L_{E_P}(s,\chi\circ\Nm_{E_P/F})B_P(s),\qquad E_P=F[t]/(P),
\]
where $B_P$ is holomorphic on $\Re s>0$ and rapidly decreasing in
height on compact subsets of that half-plane. With this continuation
of the terms, the series $\sum_{[P]}(s-1)^n I_P(s)/\iota_P$ converges
normally on $\Re s>0$.
\end{proposition}

\begin{proof}
We first choose representatives of bounded denominator with
determinant in a fixed finite set. Let $S_0$ contain the nonstandard
tests and the finite ramification of $\omega$ and $\chi$. Outside
$S_0$ the projected matrix support lies in $F_v^\times K_v$, so a
contributing determinant has valuation divisible by $n$. The elements
of $F^\times$ with this property, modulo $F^{\times n}$, form an
extension of $\Cl(\oo_{S_0})[n]$ by
$\oo_{S_0}^\times/(\oo_{S_0}^\times)^n$. The map to the class group
sends an element to the ideal class with valuations $1/n$ times its
valuations outside $S_0$. It is unchanged modulo $n$th powers and
is surjective because the $n$th power of an ideal representing
$n$-torsion is principal. The class is trivial precisely when the
element is an $S_0$-unit times an $n$th power. An $n$th root of an
$S_0$-unit is itself an $S_0$-unit by its outside valuations, which
identifies the kernel. Both outer groups are finite by the class
number and $S$-unit theorems~\cite[\S\S4--5]{Milne}: the localized
class group is the quotient by the classes of the primes in $S_0$,
and the $S_0$-units are finitely generated. Scaling $P$ multiplies
$\det C_P$ by an $n$th power. We may therefore choose one representative
per orbit with determinant in a fixed finite set. Enlarge $S_0$ to
$S$ to contain the support of those determinants.

Write $B_v=x_v^{-1}C_Px_v$ at a contributing point. For $v\notin S$
the unit determinant forces $B_v\in K_v$ and all data are standard.
For $v\in S$, the determinant in the fixed finite set bounds the
valuation of any scalar taking $B_v$ into its unprojected compact
support. Compactness then bounds the denominators of the entries of
$B_v$. Thus there are fixed integers $j_v\ge0$, zero outside $S$,
such that $\varpi_v^{j_v}B_v$ is integral for every tensor. For
$P=t^n+a_1t^{n-1}+\cdots+a_n$, the principal minor formula gives
$\ord_v a_k\ge-kj_v$. Put
$Y=\max(2,\max_{\tau,k}|\tau(a_k)|)$ with $\tau:F\hookrightarrow\C$.
All coefficients lie in a fixed fractional ideal, which is a full
lattice in the Minkowski embedding by an integral basis and
commensurability with $\oo_F$. Translating a bounded fundamental
parallelepiped about the lattice points of size at most $Y$ puts
these disjoint translates in a box of radius $Y+O(1)$. Thus there
are $O(Y^{[F:\Q]})$ choices per coefficient. Distinct orbits have
distinct representatives, giving $O(Y^{n[F:\Q]})$ of height at most $Y$.

At each embedding the roots have modulus at most $1+Y$: for larger
$|t|$, dividing the lower terms by $|t|^n$ bounds their sum of moduli
by $Y/(|t|-1)<1$. Choose a fixed positive integer $b$ with
$\ord_v b\ge j_v$. The monic polynomial of $bt$ is integral and has
discriminant $\Delta_b=b^{n(n-1)}\operatorname{disc}(P)$. Its conjugates
are polynomially bounded by the root bound, and the nonzero integer
$|\Nm_{F/\Q}\Delta_b|$ is at least one. Bounding the other conjugates
from above gives $|\tau(\operatorname{disc}(P))|\gg Y^{-O(1)}$ at each
embedding. The product formula for the discriminant in terms of the
root differences now gives separations $\gg Y^{-O(1)}$: bound all
other differences from above when estimating any one from below.

Set $d_v=\ord_v\operatorname{disc}(P)+n(n-1)j_v$. The polynomial of
$\varpi_v^{j_v}t$ is monic integral at $v$ with discriminant valuation
$d_v$, hence $0\le d_v\le \ord_v\Delta_b$. This proves the first two
bounds in
\begin{equation}
 d_v\ge0,\qquad \sum_{v\nmid\infty}d_v\log q_v\ll 1+\log Y,\qquad
 \prod_{D\text{ field factor of }E_P}|\operatorname{disc}D|\ll Y^{O(1)}.
 \label{height}
\end{equation}
For the last bound, the order $\oo_F[bt]$ has absolute discriminant
of modulus $|\operatorname{disc}F|^n|\Nm_{F/\Q}\Delta_b|$. To see the
formula, take products of an integral basis of $F$ and powers of $bt$.
The corresponding embedding matrix is, up to permutations, the
product of the block Vandermonde matrices over the embeddings of
$F$ and $n$ copies of the embedding matrix of $F$. Squaring its
determinant gives the trace discriminant. The maximal order in
$E_P$ is the product of the rings of integers of the field factors,
so its discriminant is the product of their discriminants. The
lattice index of $\oo_F[bt]$ in the maximal order multiplies this
product by its square. The polynomial upper bound follows.

We next estimate the local orbital integrals at the finite places.
For one tensor let $A_{P,v}(s)$ denote the local integral and let
$A^+_{P,v}(\sigma)$ denote its absolute integral at $\sigma=\Re s$.
We show holomorphy for $\Re s>0$ and a bound
$q_v^{O_{\delta,T}(d_v+\one_{v\in S})}$ on $0<\delta\le\sigma\le T$
if $v\in S$ or $d_v>0$. At the other places the complex integral
is exactly $L_{E_P,v}(s,\chi_v\circ\Nm_{E_P/F})$, its absolute version
is $L_{E_P,v}(\sigma,1)\le(1-q_v^{-\sigma})^{-n}$, and the integral
restricted to $K_v$ is one in both cases.

Fix $v$ and omit subscripts on the local data. Let
$E=E_P\otimes_F F_v$, a product of local fields, with maximal order
$\oo_E$. Identify a column $u$ with $b\in E$ by the identities
\[
 e_1\phi(C_P)u=\operatorname{Tr}_{E/F_v}(\phi(t)b)
 \qquad(\phi\in F_v[t]).
\]
Indeed $e_1C_P^i$ for $0\le i<n$ form a row basis, and the trace
pairing is nondegenerate, as it becomes the coordinate dot product
over a splitting field. In this model $C_P$ is multiplication by $t$
and $e_1$ is the trace functional. Write $\oo_t=\oo[\varpi^j t]$
and denote the trace dual of a lattice by a star. Then
\begin{equation}
 \oo_t\subset\oo_E\subset\oo_E^*\subset\oo_t^*
       \subset\varpi^{-d}\oo_t.
 \label{dual-lattices}
\end{equation}
The first two inclusions follow from integrality and the third by
duality. For the last, the integral trace matrix of the power basis
has determinant of valuation $d$, so its inverse has entries in
$\varpi^{-d}\oo$ by the adjugate formula. The lattice $L_{\mathrm{st}}$
of standard columns is dual to the span of $1,t,\ldots,t^{n-1}$.
That span lies between $\oo_t$ and $\varpi^{-(n-1)j}\oo_t$, giving
$\varpi^{(n-1)j}\oo_t^*\subset L_{\mathrm{st}}\subset\oo_t^*$.

For a contributing $x$, the lattice $L=xL_{\mathrm{st}}$ is
$\oo_t$-stable by the bound on the denominators of $x^{-1}C_Px$.
Its $\oo_E$-span is a product of fractional ideals in discrete
valuation rings. Scale by $E^\times$ to make $\oo_E L=\oo_E$.
By \eqref{dual-lattices}, $\varpi^d\oo_E\subset\oo_t$. The stability
of $L$ then gives $\varpi^d\oo_E\subset L$, and $L\subset\oo_E$ by
normalization. We obtain
\begin{equation}
 \varpi^d\oo_E\subset L\subset\oo_E,
 \qquad \varpi^{2d} L_{\mathrm{st}}\subset L
                     \subset\varpi^{-(n-1)j}L_{\mathrm{st}}.
 \label{lattice-bounds}
\end{equation}
For the second pair, use $L_{\mathrm{st}}\subset\varpi^{-d}\oo_E$
and $\varpi^{(n-1)j}\oo_E\subset L_{\mathrm{st}}$, both from
\eqref{dual-lattices}. There are at most $q^{n^2d}$ lattices between
$\varpi^d\oo_E$ and $\oo_E$: record $n$ generators modulo
$\varpi^d\oo_E$ in a quotient of cardinality $q^{nd}$. Right $K_v$-cosets
correspond to lattices, so at most this many double cosets
$E^\times yK_v$ cover the contributing points, with each
$yL_{\mathrm{st}}$ normalized. The rightmost inclusion of
\eqref{lattice-bounds} gives $|\det y|_v^\sigma\le q^{n(n-1)jT}$.

Give $\oo_E^\times$ unit Haar volume in $E^\times$. The stabilizer
$U_y=E^\times\cap yK_vy^{-1}$ lies in $\oo_E^\times$ because it
preserves $\oo_E L$. When $d>0$ it contains $1+\varpi^d\oo_E$:
these units and their inverses preserve $L$ by the first pair of
inclusions in \eqref{lattice-bounds}. When $d=0$ it is all of
$\oo_E^\times$. Reduction modulo $\varpi^d$ thus bounds
$\operatorname{vol}(U_y)^{-1}$ by $q^{nd}$. For a nonnegative integrand
$J$ one has
\begin{equation}
 \int_{E^\times yK_v}J(x)\,dx
 =\frac{1}{\operatorname{vol}(U_y)}
   \int_{E^\times}\int_{K_v}J(ayk)\,dk\,da.
 \label{double-coset}
\end{equation}
By left invariance the inner integral is over $ayK_v$. For each $x$
in the double coset, the set of $a$ such that $x\in ayK_v$ is a
translate of $U_y$. Tonelli gives \eqref{double-coset} without any
right invariance of the tests. The identity also holds for integrable
complex $J$.

Choose $\ell\ge0$ with $\operatorname{supp}\Phi_v\subset\varpi^{-\ell}\oo^n$,
taking $\ell=0$ off $S$. At $x=ayk$ the row entries pair $a$ by trace
with a basis of $L$. Thus $a\in\varpi^{-\ell}L^*$ and, by
\eqref{lattice-bounds} and \eqref{dual-lattices},
\[
 \varpi^{-\ell}L^*\subset\varpi^{-\ell-d}\oo_E^*
                  \subset\varpi^{-\ell-2d}\oo_E.
\]
The determinant of multiplication by $a$ is its norm. For a field
component of ramification index $e_i$ and residue degree $f_i$, a
valuation $k$ gives norm modulus $q^{-f_i k}$ and each shell has
volume one. Since $\sum_i e_i f_i=n$, summing the geometric series
for $k\ge-e_i(\ell+2d)$ bounds the torus integral by
$q^{n(\ell+2d)T}(1-q^{-\delta})^{-n}$. Combining this estimate with
\eqref{double-coset}, the coset count, the reciprocal stabilizer
volume and the determinant bound for $y$ yields
\begin{equation}
 A^+_{P,v}(\sigma)\le
 \|H_v\|_\infty\|\Phi_v\|_\infty
 q^{(n^2+n)d+nT((n-1)j+\ell+2d)}(1-q^{-\delta})^{-n}.
 \label{finite-bound}
\end{equation}
The endpoint estimates in \eqref{finite-bound} give an integrable
majorant independent of $s$ on the strip, using $u^\sigma\le u^\delta+u^T$ for the
determinant weight before integration. The integrand is entire in
$s$ at each point, so dominated integration proves holomorphy. Off
$S$ both norms are one and $j=\ell=0$. If also $d>0$, the remaining
prefactor is absorbed by a fixed power of $q^d$. On $S$ the factors
from the fixed local data are absorbed into the exponent of the
claimed bound.

Suppose now that $v\notin S$ and $d=0$. All lattices in
\eqref{dual-lattices} coincide with $L_{\mathrm{st}}$, and $\oo_E$
is the only normalized lattice, so take $y=1$ in
\eqref{double-coset}. Integral coefficients and unit determinant give
$C_P\in K_v$. At $x=ak$, the group factor is one because $a$
commutes with $C_P$ and $k\in K_v$. The row condition is exactly
$a\in\oo_E$ by trace self-duality. The determinant character is
trivial on $K_v$ and is the unramified character $\chi_v\circ\Nm$ on
$E^\times$. With units of volume one, the shell sums are precisely
the local Euler factor. Replacing the character by one gives the
absolute factor. For $x\in K_v$ both tests, the character and the
determinant modulus are one, as claimed.

At infinity we estimate the joint orbital integral, since the
archimedean test need not factor over the infinite places. Denote this
integral by $A_{P,\infty}(s)$ and the absolute integral by
$A^+_{P,\infty}(\sigma)$. For $0<\delta\le\sigma\le T$ and every
$M>0$ we will prove $A^+_{P,\infty}(\sigma)\ll_{\delta,T,M}Y^{-M}$,
with holomorphy of $A_{P,\infty}$ on $\Re s>0$.

The algebraic Schwartz definition and its preservation by the
multiplier~\cite[\S2.3, Theorem 2.13]{BPLZZ} give a bound for the joint
unprojected test by a constant times
$\prod_{v\mid\infty}(\|g_v\|+\|g_v^{-1}\|)^{-L}$ for every $L>0$.
Indeed, powers of sums of squares of the real coordinates of the
matrices and their inverses are regular functions. In the scalar
integral at $v$, use the ordinary modulus and rescale by putting
$r=|z|(\|B_v\|/\|B_v^{-1}\|)^{1/2}$. The integral of
$(|z|\|B_v\|+|z|^{-1}\|B_v^{-1}\|)^{-L}$ is then a constant times
$(\|B_v\|\|B_v^{-1}\|)^{-L/2}$, by integration of
$(r+r^{-1})^{-L}dr/r$ and over the compact scalar angles. On the
fixed determinant set both norms are bounded below: the largest
and smallest singular values bound $|\det B_v|^{1/n}$ from opposite
sides. Thus the height $\mathcal H\coloneqq 1+\max_v\|B_v\|$ satisfies
$|H_\infty((B_v)_v)|\ll_L\mathcal H^{-L}$ for arbitrary $L$.

At each archimedean $v$, diagonalize $C_P$ with the Vandermonde matrix
$V_v$ whose columns are $(1,\lambda_i,\ldots,\lambda_i^{n-1})^{\mathsf t}$.
Write $x_v=V_v h_v$ and divide each row of $h_v$ by its Euclidean
norm. A conjugate pair of rows at a real place has a common radius.
Writing $h_v=D_r h_{0,v}$, the rows of $h_{0,v}$ have norm one and
\[
 B_v=h_{0,v}^{-1}\operatorname{diag}(\lambda_i)h_{0,v}
\]
is independent of the radii. The spectral projector
\[
 \prod_{j\ne i}\frac{B_v-\lambda_j I}{\lambda_i-\lambda_j}
\]
is the outer product of column $i$ of $h_{0,v}^{-1}$ with row $i$ of
$h_{0,v}$. Its operator norm is the column norm because the row has
norm one. The root and separation bounds therefore give
$\|h_{0,v}^{-1}\|\ll Y^C\mathcal H^{n-1}$. This bounds the loss from
angles near a linearly dependent configuration by a polynomial in
$Y$ and $\mathcal H$.

Let $b_v=1$ at real places and $b_v=2$ at complex places. In matrix
coordinates the Haar measure is a constant times
$|\det x_v|^{-b_v n}$ times real Lebesgue measure, since the Jacobian
of left multiplication is $|\det x_v|^{b_v n}$. Over $\C$ the change
$x_v=V_v h_v$ cancels its Lebesgue Jacobian against the factor from
this Haar determinant. Over $\R$ write $h_v=U h_{\R}$ with blocks
$\left(\begin{smallmatrix}1&i\\1&-i\end{smallmatrix}\right)$ in $U$ for
the conjugate pairs. Then $V_v U$ is real and $h_{\R}$ has independent
real rows. The Jacobian for $x_v=(V_vU)h_{\R}$ cancels in the same
way. The residual determinant factor $|\det h_{\R}|^{-n}$ equals
$2^{cn}|\det h_v|^{-n}$ when there are $c$ pairs.

In Euclidean polar coordinates the radial factors are $r^{n-1}dr$
for a real row and $r^{2n-1}dr$ for an independent complex row or a
conjugate pair. The determinant denominator contributes $r^{-n}$
or $r^{-2n}$ respectively, since a pair scales two rows and a
complex place squares the modulus. Each radial measure is therefore
$dr/r$. The angular measure is a bounded factor times the product
of sphere measures with density $\prod_v |\det h_{0,v}|^{-b_v n}$.
For invertible angles put $M_0=\max(1,\max_v\|h_{0,v}^{-1}\|)$.
The density is bounded by $M_0^{n^2\sum_v b_v}$.

The determinant numerator contributes $\prod_i r_i^{\beta_i\sigma}$,
where $\beta_i=1$ for a real row at a real place and $2$ otherwise.
The remaining factor is
$\prod_v|\det V_v\det h_{0,v}|_v^\sigma\ll_T Y^{C_T}$
by the root bound and Hadamard's inequality. As the first row of
$V_v$ consists of ones, $e_1x_v=\mathbf r_v h_{0,v}$, where
$\mathbf r_v$ repeats each pair radius twice. Hence
$\max_v\|e_1x_v\|\ge\max_i r_i/M_0$. If $m_0$ is the number of
independent radii, a Schwartz bound with exponent $A m_0$ and
$A>2T$ gives a radial majorant proportional to
$\prod_i(1+r_i/M_0)^{-A}$. Substituting $r_i=M_0u_i$ bounds the
radial integral by a constant times $\prod_i M_0^{\beta_i T}$.
The common integrable majorant in the new radial variables is the
product over $i$ of
\[
 (1+u_i)^{-A}\bigl(u_i^{\beta_i\delta}\one_{u_i\le1}
             +u_i^{\beta_i T}\one_{u_i>1}\bigr)\frac{du_i}{u_i}.
\]

By $M_0\ll Y^C\mathcal H^{n-1}$, the remaining angular integrand is
bounded by $Y^{C_1}\mathcal H^{C_2}|H_\infty((B_v)_v)|$ for fixed
strip exponents. The principal minor formula for coefficients at
all embeddings gives $Y\ll\mathcal H^n$. Choose the decay exponent
of $H_\infty$ at least $C_2+n(C_1+M)$. The angular integrand is then
$O(Y^{-M})$ and integrates over a subset of a product of spheres of
finite volume. These majorants are simultaneous in $s$ on each
compact strip, so dominated integration gives holomorphy as well
as the asserted decay.

The local bounds now give the absolute unfolding and the residual
factorization. Write $\mathcal S_P=S\cup\{v:d_v>0\}$ for the
exceptional finite places of the integral indexed by $P$. The
product of their absolute integrals is bounded by a polynomial in
$Y$ by \eqref{height} and the finite estimates. Exhaust the restricted
product by taking larger finite sets containing $\mathcal S_P$ at
which integration is unrestricted, and restricting to $K_v$ at
omitted places. The omitted compact integrals are one. Tonelli and
monotone convergence express the absolute orbital as the limit of
these finite products times the joint archimedean integral. For
$\sigma>1$ the good absolute factors are bounded in product by
$\prod_v(1-q_v^{-\sigma})^{-n}\le\zeta(\sigma)^{n[F:\Q]}$, grouping
places over rational primes. The archimedean bound gives
$I_P^+(\sigma)\ll_{\sigma,M}Y^{-M}$ for arbitrary $M$, summable by
the dyadic height count. This justifies the complex unfolding
\eqref{geom}. Dominated convergence on the same exhaustion yields
the complex product, with the exact Euler factors at the good places.

For one tensor, define
\begin{equation}
 B_P(s)=A_{P,\infty}(s)\prod_{v\in\mathcal S_P}
 \bigl(A_{P,v}(s)L_{E_P,v}(s,\chi_v\circ\Nm_{E_P/F})^{-1}\bigr).
 \label{residual}
\end{equation}
Each inverse Euler factor here is a polynomial in $q_v^{-s}$.
A component contributes one if its character is ramified, and
otherwise contributes $1-\eta_i(\varpi_i)q_i^{-s}$ for the unitary
norm-pullback character $\eta_i$, a component uniformizer $\varpi_i$,
and the component residue size $q_i$. Thus each reciprocal in
\eqref{residual} is entire and has modulus at most $2^n$ on $\Re s>0$.
The number of places with $d_v>0$ is $O(1+\log Y)$ by \eqref{height},
so the product of these bounds is polynomial in $Y$. The finite
integral bounds and the arbitrary archimedean decay now give
\[
 \sup_{s\in\mathcal K}|B_P(s)|\ll_{\mathcal K,M}Y^{-M}
 \qquad(\mathcal K\subset\{\Re s>0\}\text{ compact},\ M>0).
\]
The formula is holomorphic on $\Re s>0$ and for $\Re s>1$ gives
$I_P=L_{E_P}(s,\chi\circ\Nm_{E_P/F})B_P$, where $L_{E_P}$ is the
finite Hecke product over the field factors. For the full $B_P$,
sum \eqref{residual} over the finitely many tensors. A class that
never contributes has $B_P=0$, whether or not its polynomial has
a representative in the chosen height family. The absolute sum
for the full $H$ is bounded by the sum of the positive tensor
expansions.

To complete the normal convergence argument, we show that for every
compact $\mathcal K\subset\{\Re s>0\}$ there is an estimate
\[
 \sup_{s\in\mathcal K}
 |(s-1)^n L_{E_P}(s,\chi\circ\Nm_{E_P/F})|
 \ll_{\mathcal K}Y^{C_{\mathcal K}}.
\]
For a field factor $D/F$, the norm takes principal id\`eles to
principal id\`eles, so $\eta=\chi\circ\Nm_{D/F}$ is a finite-order
Hecke character. Its finite conductor divides $\mathfrak f_\chi\oo_D$.
Indeed, multiplication by a local unit congruent to one modulo the
extended base conductor has matrix congruent to the identity in an
integral local basis, so its norm has the required congruence. At
unramified places the norm of a unit is a unit. With
$Q_D=|\operatorname{disc}D|\Nm_{D/\Q}\mathfrak f_\eta$ we have
$Q_D\ll Y^{O(1)}$ by \eqref{height}, since $\chi$ is fixed and
$[D:F]\le n$. The degree $m=[D:\Q]$ is at most $n[F:\Q]$. Finite
order implies that the infinite character is trivial at complex
places and trivial or sign at real places.

By Tate's degree-one theorem~\cite[\S\S2.5--2.6 and \S\S4.4--4.5]{TateThesis},
$Q_D^{s/2}\gamma_\eta(s)L_D(s,\eta)$ has at most simple poles at
$0,1$, only for the trivial character, and equals a constant of
modulus one times the dual completion at $1-s$. The gamma factors
are $\Gamma_{\R}(s+\epsilon)$ at a real place, with $\epsilon=0,1$
according to parity, and $\Gamma_{\C}(s)$ at a complex place, where
\[
 \Gamma_{\R}(z)=\pi^{-z/2}\Gamma(z/2),\qquad
 \Gamma_{\C}(z)=2(2\pi)^{-z}\Gamma(z).
\]
When $\eta=1$ the gamma product has a pole at zero, so dividing it
out removes the possible pole of the finite function there. Thus
$(s-1)L_D(s,\eta)$ is entire.

For interpolation it suffices to have vertical growth bounds with
constants depending on the individual $D,\eta$. In Tate's split
zeta integral use the integer-ring indicators at unramified finite
places, $\overline\eta\one_{\oo_w^\times}$ at ramified places, and
Gaussians at infinity, multiplied by $x^\epsilon$ at real places.
The local shell sums and Gaussian Mellin integrals identify the
global integral with $\gamma_\eta(s)L_D(s,\eta)$ up to a nonzero
constant independent of $s$. The split formula expresses it as
two integrals over id\`eles of norm at least one, the second using
the Fourier transform and dual exponent, plus rational polar terms
for $\eta=1$. In each restricted integral increase the real
exponent to a fixed number greater than one and greater than the
corresponding strip endpoint. This bounds its absolute value by
an absolutely convergent Schwartz--Bruhat zeta integral. Thus the
gamma-completed product is bounded as $|\Im s|\to\infty$ on a fixed
strip, with constants allowed to depend on $D,\eta$. Stirling's
formula after division by the gamma factors gives at most
exponential times polynomial vertical growth.

Choose $\sigma_1>\max(1,\max_{s\in\mathcal K}\Re s)$ and $a=-1/2$.
On the right edge the Euler product gives
$|L_D(\sigma_1+it,\eta)|\le\zeta(\sigma_1)^m$. On the left edge the
functional equation gives
$|L_D(a+it,\eta)|\ll_m Q_D(3+|t|)^m$. The conductor factor there is
$Q_D^{1/2-a}=Q_D$ and the dual Euler bound is $\zeta(3/2)^m$.
Stirling bounds each real gamma quotient by $O(3+|t|)$ and each
complex one by $O((3+|t|)^2)$. The quotients are also bounded for
bounded $t$, as their arguments on the two edges of the functional
equation avoid gamma poles.

The function $f(s)=(s-1)L_D(s,\eta)/(s+2)^{m+2}$ is holomorphic
throughout the strip and bounded by $C_{m,\sigma_1}Q_D$ on its
vertical edges. Apply the maximum principle to
$f(s)e^{\epsilon s^2}$ on truncated rectangles. For fixed
$\epsilon>0$ the horizontal edges tend to zero by the individual
growth bound, and the vertical edges are bounded by
$C_{m,\sigma_1}Q_De^{\epsilon\max(a^2,\sigma_1^2)}$. Sending
$\epsilon$ to zero gives the uniform bound $C_{m,\sigma_1}Q_D$
for $f$ and hence a polynomial bound in $Y$ for $(s-1)L_D(s,\eta)$
on $\mathcal K$. Multiply over at most $n$ fields and insert any
remaining powers of $s-1$, bounded on $\mathcal K$, to obtain the
claimed estimate.

The Hecke estimate and the arbitrary decay of \eqref{residual} give
$\sup_{\mathcal K}|(s-1)^nI_P(s)|\ll_{\mathcal K,M}Y^{-M}$ for any
$M$. Since $\iota_P\ge1$ and the dyadic height range
$2^j\le Y<2^{j+1}$ has $O(2^{jn[F:\Q]})$ representatives, taking
$M>n[F:\Q]$ makes the sum of the suprema finite. Each pole-removed
term is holomorphic by the factorization and Tate's pole theorem.
The normal convergence uses neither the spectral identity nor
Artin holomorphy nor the extended Riemann hypothesis.
\end{proof}

\begin{lemma}\label{mult}
Each zero $s_0$ of $D_\chi$ in $0<\Re s_0<1$ is a zero of $R^*$ of
at least the same multiplicity.
\end{lemma}

\begin{proof}
Lemma~\ref{spec} and Proposition~\ref{normal} identify the spectral
and geometric expansions on $\Re s>n$, and hence meromorphically on
$\Re s>0$. Suppose $D_\chi(s_0)=0$ and let
$r=\ord_{s_0}D_\chi$. Take a closed disk around $s_0$ in the open
strip. There $(s-1)^{-n}$ is holomorphic and bounded, so the
unmodified series in \eqref{geom} converges normally. By
Lemma~\ref{artin-local} and holomorphy of $B_P$, each summand has
zero derivatives of orders $0,\ldots,r-1$ at $s_0$. Cauchy's formula
passes the vanishing of each derivative to the sum. Thus we do not
need normal convergence after dividing the individual summands by
$D_\chi$. Since $c_\pi A(s_0)\ne0$, the spectral expansion shows that
$R^*$ vanishes to order at least $r$.
\end{proof}

\subsection{The completed quotient and its finite part}

We use the zero multiplicity comparison to prove entireness of the
completed quotient. The archimedean factors then determine which
poles can occur for the finite quotient.

\begin{proof}[Proof of Theorem~\ref{div}]
First consider the numerator of \eqref{completed}. In the normalization
of Section~1 of Pascadi--Thorner~\cite[\S3.2, (3.8)]{PT}, the
primitive Rankin--Selberg completion of a cuspidal pair, multiplied
by $(s(s-1))^r$, is entire of order one and satisfies the functional
equation. Here $r=1$ for contragredient inputs and $r=0$ otherwise.
To put our pair in this normalization, embed $a\in\R_{>0}$
diagonally in the archimedean id\`eles and regard it as a scalar.
The id\`ele norm identifies this subgroup with $\R_{>0}$, so
$\omega(a)=|a|_\A^{iT}$ there for some $T\in\R$. Put
$\pi^0=\pi\otimes|\det|_\A^{-iT/n}$. The representations
$\pi^0\otimes\chi$ and
$\widetilde{\pi^0}=\tpi\otimes|\det|_\A^{iT/n}$ both have trivial
central character on the subgroup: $|\det(aI_n)|_\A=|a|_\A^n$
and $\chi(a)=1$ by continuity and finite order. Their opposite norm
twists cancel in the local tensors, so the finite and gamma factors
are unchanged. The two normalized inputs are contragredient exactly
when $\pi\otimes\chi\simeq\pi$. More generally, a pole-producing
relation $\pi\otimes\chi\simeq\pi\otimes|\det|_\A^{it}$ would force
$|a|_\A^{int}=1$ on the positive scalar subgroup by equality of the
central characters. Hence $t=0$.

The Rankin--Selberg pole theorem gives genuine simple poles of $R^*$
at $0,1$ precisely for a self-twist. Omitting a conductor power or
replacing $s(s-1)$ by $p(s)$ does not change zero multiplicities or
the order bound. The numerator of \eqref{completed} is therefore
entire of order at most one.

For the denominator use Tate's primitive continuation and functional
equation~\cite[Main Theorem 4.4.1 and \S4.5]{TateThesis}. The
completed function has poles only for the trivial finite-order
character, with genuine simple poles at both $0$ and $1$. Its
pole-removed completion has order at most one. On fixed strips the
split zeta integrals over id\`eles of norm at least one are bounded
in absolute value by increasing the real exponents, with the polar
terms extracted. In $\Re s\ge2$, the absolutely convergent Euler
product and Stirling's formula give a bound
$\exp(O((1+|s|)\log(2+|s|)))$, and the functional equation gives the
analogous bound on $\Re s\le-1$. The finite-order gamma factors
$\Gamma_{\R}(s+\epsilon)$, $\epsilon=0,1$, and $\Gamma_{\C}(s)$ are
holomorphic and nonzero on $\Re s>0$.

We verify that the pole-removed denominator has no zeros on the
boundary of the strip. At $1+iu$ with $u\in\R$, put
$\vartheta=\chi|\cdot|_{\A_F}^{iu}$ and omit the finite set $S$ of
ramified primes. The omitted factors do not change the orders at
one, since their nontrivial local reciprocal roots have modulus one.
For $\sigma>1$ the logarithm of
\[
 \zeta_F^S(\sigma)^3|L_F^S(\sigma,\vartheta)|^4
                         |L_F^S(\sigma,\vartheta^2)|
\]
is nonnegative. Indeed each coefficient in the absolutely convergent
Euler logarithms is a positive weight times
$3+4\cos x+\cos(2x)=2(1+\cos x)^2$, with $x$ the argument of the
corresponding prime power of the local character value. If
$\vartheta^2\ne1$, the last factor is regular at one by Tate's pole
theorem, since a unitary character can have a pole there only if it
is trivial. A zero of $L_F(s,\vartheta)$ at one would then make the
product $O(\sigma-1)$ because the zeta pole is simple. This
contradicts the product being at least one. If $\vartheta=1$ the
pole is genuine. If $\vartheta\ne1$ but $\vartheta^2=1$, quadratic
class field theory gives $L_F(s,\vartheta)=\zeta_K(s)/\zeta_F(s)$ for
the corresponding quadratic extension $K/F$. The two simple nonzero
residues give a nonzero value at one.

Absolute Euler convergence gives nonvanishing for $\Re s>1$. At
$s=1$ for $\chi=1$, multiplication by $p$ gives a nonzero value
by the genuine pole. The functional equation for $\chi$ and
$\bar\chi$, together with $p(1-s)=p(s)$, gives nonvanishing on
$\Re s\le0$. In the open strip neither the gamma factors nor pole
removal changes zero multiplicities. Every denominator zero in
\eqref{completed} is therefore accounted for by Lemma~\ref{mult},
with its full multiplicity, and $Q_\chi$ is entire.

To bound the order, denote the entire numerator and denominator of
\eqref{completed} by $F_0$ and $G_0$. Write $m(t,U)$ for the mean
of $\log^+|U|$ on the circle of radius $t$. By Jensen's formula
and $G_0(0)\ne0$,
\[
 m(t,1/G_0)\le m(t,G_0)-\log|G_0(0)|.
\]
Thus
\[
 m(t,Q_\chi)\le m(t,F_0)+m(t,G_0)-\log|G_0(0)|
          =O_\epsilon(t^{1+\epsilon})
\]
for every $\epsilon>0$. The subharmonic Poisson bound on the circle
of radius $2t$ gives $\log^+|Q_\chi(s)|\le3m(2t,Q_\chi)$ for $|s|\le t$.
It follows that $Q_\chi$ has order at most one, proving Theorem~\ref{div}.
\end{proof}

\begin{corollary}\label{finitead}
Under the hypotheses of Theorem~\ref{div}, the primitive quotient
$R/D_\chi$ is entire unless $\chi\ne1$ and
$\pi\otimes\chi\simeq\pi$. In that case it has a genuine simple
pole at $1$ and no other poles. In all cases $pR/D_\chi$ is entire
of order at most one.
\end{corollary}

\begin{proof}
Let $G_\chi=R_\infty/D_{\chi,\infty}$, the quotient of the
archimedean gamma products. The local trace-zero splitting makes
$G_\chi^{-1}$ a product of reciprocal gamma factors, hence entire
of order at most one. By \eqref{completed}, $R/D_\chi=Q_\chi/G_\chi$
except for a nontrivial self-twist, when $R/D_\chi=Q_\chi/(pG_\chi)$.
This gives the order bound for $pR/D_\chi$ and leaves possible
poles at $0$ and $1$ only for a nontrivial self-twist. The pole
at $1$ is then genuine and simple: the completed convolution has
that pole, its infinite factors are regular and nonzero at $1$
by the local exponent bound used in the isolation argument, and
$D_\chi(1)\ne0$.

To cancel the possible finite pole at zero, it suffices to find a
trivial line in $\operatorname{End}^0 V_v\otimes\chi_v$ at one
infinite place, since its gamma factor has a pole there. Local
self-twist gives an invariant in
$(\operatorname{End} V_v)\otimes\chi_v$. If $\chi_v\ne1$, the
invariant must lie in the trace-zero summand, because the twisted
scalar summand has no invariants. If $\chi_v=1$ and $V_v$ is
reducible, a nonzero trace-zero combination of the projections
onto its summands gives the required invariant. The irreducibles
of the complex Weil group have dimension one, and those of the
real Weil group have dimension at most two. Thus the only case
not yet covered is totally real rank two, with all real $\chi_v=1$
and all real parameters irreducible.

In that case equality of the central characters makes $\chi$
quadratic. By Asgari--Raghuram~\cite[Lemma 5.2]{AsgariRaghuram},
the rank-one inducing case of their self-twist result, $\pi$ is
quadratically automorphically induced from the field $E$ cut out
by $\chi$. Every real place splits in $E$ by local reciprocity.
Henniart~\cite[Theorems 1 and 4]{Henniart} and the remark after
Theorem~4 give the local conclusion: the stabilizer has order two,
so the base change is the parabolic sum of a unitary Hecke
character and its conjugate. At a place $w$ above a split real
$v$, its component is the base change of $\pi_v$ along
$E_w/F_v=\R/\R$. Thus the parameter of $\pi_v$ is already a
direct sum of two rank-one parameters, contradicting irreducibility.
The possible pole at zero is therefore canceled in all cases,
which proves Corollary~\ref{finitead}.
\end{proof}

\section{Local factors and ray estimates}\label{ray}

We derive two estimates in wide ray classes from the functional equations
of the twisted adjoint $L$-functions. Throughout the argument for the local
bound, assume $n\ge5$ and put
\[
 D\coloneqq n^2,\qquad d\coloneqq D-1,\qquad
 \varrho\coloneqq\frac{2}{D+1},\qquad A\coloneqq1-\varrho.
\]
Fix a place $v_0$ of $F$. We use the local factors of
Definition~\ref{ad-data}.

\subsection{Local factors and the choice of weight}

The largest real exponent in the inducing data of $\pi_v$ determines a
pole of its adjoint factor whenever that exponent is positive.

\begin{lemma}\label{local-poles}
At a finite place $v$, the factor $L_v$ has at most $d$ inverse roots, each
of modulus at most $q_v^A$. At an infinite place, $L_v$ is a product of
shifted real and complex gamma factors whose shifts have real part at
least $-A$. If $m_v>0$, then $L_v$ has a pole at the real point $2m_v$.
\end{lemma}

\begin{proof}
M\"uller--Speh~\cite{MS}, Proposition~3.3, gives $2m_v\le A$ for the
unitary cuspidal representation $\pi$. Each Hom between tempered blocks
has a shift given by the difference of their real exponents, so its shift
is at least $-2m_v$. At a finite place a tempered parameter has bounded
Weil part in the Weil times $\mathrm{SL}_2$ description. In the standard
$L$-factor convention, a special block of length $r$ contributes modulus
$q_v^{-(r-1)/2}$ on the monodromy kernel. The remaining bounded Weil part
has eigenvalues of modulus one there, and taking inertia invariants only
restricts this space. Thus all inverse roots have modulus at most
$q_v^{2m_v}$, and their number is at most the dimension $d$ of the
trace-zero parameter. At infinity a unitary character or a bounded
irreducible real Weil representation contributes a gamma shift with
nonnegative real part. In particular the contributions from sign and
angular type are nonnegative (cf. Jacquet, \S16). Adding the exponent
difference gives the asserted lower bound for the real part of each shift.

Unitarity of the generic local representation and uniqueness of the
inducing data pair each tempered type at a given exponent with the same
type at the opposite exponent; see M\"uller--Speh~\cite[\S3]{MS}, (3.1).
Their Lemma~3.1 gives the corresponding pole for the convolution. To
locate the pole in the adjoint factor, take a tempered type at exponent
$m_v>0$ and the matching type at $-m_v$. The identity intertwiner from
the first copy to the second spans a line in the off-diagonal Hom. This
line is invariant before the shift by $-2m_v$ and has trace zero. At a
finite place it is fixed by inertia, and its commutator with monodromy
vanishes because the identity intertwines the two tempered monodromy
operators. This argument applies to ramified tempered types as well.
The line contributes $(1-q_v^{2m_v-s})^{-1}$ at a finite place,
$\Gamma_{\R}(s-2m_v)$ at a real place, and $\Gamma_{\C}(s-2m_v)$ at a
complex place. The remaining factors are reciprocal polynomials or gamma
functions, none of which has a zero that could cancel the pole.
\end{proof}

\begin{definition}\label{raydata}
For a finite target $v_0=\fp$, let $\Sigma_{v_0}$ be the set of other
primes over the rational prime below $\fp$. Take $\fb=\fp^j$ and
$X=\Nm\fp^j$ with $j\to\infty$, and let $\mathcal W(t)=te^{-t}$. For an
infinite target take $\Sigma_{v_0}=\varnothing$, $\fb=\oo_F$, and let $X$
tend to infinity through real values. In this case put
\[
 \mathcal W(t)\coloneqq\frac{1}{2\pi i}\int_{(2)}L_{v_0}(s)t^{-s}\,ds.
\]
In both cases $a(\fa)$ denotes the coefficient at $\fa$ of the primitive
finite untwisted adjoint product with only $\Sigma_{v_0}$ deleted. In
particular, a finite target factor is retained.

Fix a finite set $S$ containing $\Sigma_{v_0}$, the finite target if
present, the primes where $\pi$ ramifies, the primes dividing the
different (where the finite trace additive conductor is nonstandard),
all primes over rational primes at most $D+1$, and the prime supports of
fixed integral representatives of the ordinary ideal classes. The set
$S$ restricts the modulus, not the coefficients $a$.

An admissible modulus is a squarefree wide ray modulus $\fm$ prime to
$S$, including the unit modulus, whose norm $m\coloneqq\Nm\fm$ satisfies
$m\le X^{O(1)}$. We require the image of the global units in
$(\oo_F/\fm)^\times$ to have size $X^{o(1)}$ and the number
$\Omega(\fm)$ of prime divisors of $\fm$ to be $o(\log X)$, both uniformly
in the moduli under consideration. A wide modulus has no infinite
component. An equality $[\fa]_{\fm}=C$ of ray classes requires $\fa$ to
be prime to $\fm$. We extend a character of the ray group by zero on
integral ideals not prime to $\fm$. Its primitive inducing Hecke
character, of exact conductor $\mathfrak f$, instead has unramified
uniformizer values of modulus one at the primes of $\fm/\mathfrak f$.
\end{definition}

The finite series for $a$ converges absolutely on $\Re s>1$.
Jacquet--Shalika~\cite[Part I]{JS}, Theorem~(5.3), as used in Part~II,
\S3.2, gives absolute convergence of the incomplete self-convolution
there, and the reciprocal of the incomplete zeta function also has an
absolutely convergent series there. Their product gives the adjoint
series with $S$ omitted. The inverse roots of the factors in
$S\setminus\Sigma_{v_0}$ have modulus at most $q_v^A$ by
Lemma~\ref{local-poles}. Since $A<1$, restoring those factors preserves
absolute convergence and gives
\[
 \sum_{\fa}|a(\fa)|(\Nm\fa)^{-1-\eta}<\infty\qquad(\eta>0).
\]
Omitting finitely many further factors also preserves absolute
convergence, since this amounts to multiplying by fixed polynomials in
inverse powers of prime norms.

The weight satisfies, for all $\eta,L>0$,
\begin{equation}\label{weight}
 |\mathcal W(t)|\ll_{L,\eta}t^{-A-\eta}(1+t)^{-L}.
\end{equation}
For $te^{-t}$ this follows directly. At an infinite target all gamma
poles lie to the left of $A+\eta$ by Lemma~\ref{local-poles}. The gamma
product is nonempty since $d>0$, so Stirling's formula gives exponential
decay on vertical lines, uniformly at large height on bounded strips.
For $t\ge1$ we can therefore move the inverse Mellin line arbitrarily
far right. For $t\le1$ we move it to $A+\eta$ to obtain the small-$t$
bound in \eqref{weight}. Mellin inversion identifies
$\widehat{\mathcal W}(s)$ with $\Gamma(1+s)$ at a finite target and with
$L_{v_0}(s)$ at an infinite target on the starting line.

\subsection{A positive majorant}

A single convolution of the self-convolution coefficients with the
constant function bounds the absolute adjoint coefficients away from $S$.
Let $a_0$, $b_0$, and $1_0$ denote the adjoint coefficients, the
Rankin--Selberg self-convolution coefficients, and the constant function
one, respectively, on ideals prime to $S$. Extend all three by zero on
other ideals, and write $*$ for ideal convolution. Removing the scalar
line gives $b_0=a_0*1_0$. At a prime outside $S$, unitarity identifies
the contragredient Satake list with the complex conjugate of the Satake
list $\boldsymbol\alpha$. The Schur Cauchy identity
\cite[Ch.~I, \S4]{Macdonald} gives the degree-$j$ self-convolution
coefficient
\[
 b_j=\sum_{|\nu|=j}|s_\nu(\boldsymbol\alpha)|^2\ge0,
\]
where $\nu$ ranges over partitions of $j$ and $s_\nu$ is a Schur
polynomial. The degree-$j$ adjoint coefficient is $b_j-b_{j-1}$, with
$b_{-1}=0$. Its absolute value is at most $\sum_{i=0}^j b_i$, with
equality at $j=0$. Multiplicativity now gives the pointwise inequality
\begin{equation}\label{conv}
 b_0*1_0\ge |a_0|.
\end{equation}

Define $a^+$ multiplicatively by taking the prime-power values of
$b_0*1_0$ outside $S$ and of $|a|$ in $S$. Thus $|a|\le a^+$ on all
ideals. At any $S$-supported ideal $\mathfrak h$ we have
\begin{equation}\label{pointwise}
 a^+(\mathfrak h)\ll_{S,\eta}(\Nm\mathfrak h)^{A+\eta}\qquad(\eta>0).
\end{equation}
Indeed, Lemma~\ref{local-poles} bounds the coefficient at a $j$th prime
power by $\binom{j+d-1}{d-1}q^{Aj}$, where $q$ is the prime norm. At a
deleted prime the coefficient is zero for $j>0$. For each of the finitely
many primes in $S$ we absorb the binomial factor into a constant times
$q^{j\eta}$ and multiply the resulting bounds.

We will also use the bound $O_{r,\eta}((\Nm\fa)^\eta)$ for the number of
ordered factorizations of $\fa$ into a fixed number $r$ of integral
ideals, and the analogous bound for integers. At a prime with exponent
$j$ the count is $\binom{j+r-1}{r-1}\le r^j$. For all sufficiently large
prime norms $q$ we have $r^j\le q^{j\eta}$. At the finitely many smaller
primes the ratios $\binom{j+r-1}{r-1}/q^{j\eta}$ are bounded uniformly in
$j$. Multiplying proves the bound.

\subsection{Signed sums in ray classes}

The first estimate concerns the sum with the target weight. The second
keeps two ideal variables at separate scales so that the positive
majorant can be estimated later.

\begin{lemma}\label{two}
The following estimates hold with the data of Definition~\ref{raydata},
uniformly in admissible moduli and ray classes $C$, for every
$\epsilon>0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The signed sum satisfies
\begin{equation}\label{signed}
 \left|\sum_{[\fa]_{\fm}=C} a(\fa)\mathcal W(\Nm\fa/X)\right|
 \ll_\epsilon X^\epsilon\left(X/m+m^{(D-2)/2}\right).
\end{equation}
\item Let $U,V$ be fixed smooth compactly supported functions on
$(0,\infty)$. If $H,E$ lie between a fixed positive constant and
$X^{O(1)}$, then
\begin{equation}\label{mixed}
 \begin{split}
 &\left|\sum_{[\mathfrak h\mathfrak e]_{\fm}=C}
   a_0(\mathfrak h)1_0(\mathfrak e)
   U(\Nm\mathfrak h/H)V(\Nm\mathfrak e/E)\right|\\
 &\hspace{5em}\ll_\epsilon X^\epsilon(HE/m+m^{(D-1)/2}).
 \end{split}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
A wide ray character induces a finite-order Hecke character trivial at
infinity. Let $\chi^*$ be the primitive character inducing a ray
character of exact conductor $\mathfrak f\ne\oo_F$, with
$\mathfrak f\mid\fm$. At each $\fl\mid\mathfrak f$ the parameter of
$\pi$ is unramified, whereas twisting by $\chi^*$ introduces nontrivial
scalar inertia. Thus the twist is not isomorphic to $\pi$, even after a
unitary norm twist. Since $\chi^*$ is itself nontrivial, neither factor
in \eqref{completed} requires pole removal. Write
\[
 G_d(s)\coloneqq\prod_{v\mid\infty}L_v(s),\qquad
 L_{d,\chi^*}(s)\coloneqq L(s,\pi,\Ad\otimes\chi^*)
                         =\frac{L(s,(\pi\otimes\chi^*)\times\tpi)}{L(s,\chi^*)}.
\]
Theorem~\ref{div} gives
entireness of order at most one for $G_d L_{d,\chi^*}$. In particular,
the theorem supplies cancellation with multiplicity at the zeros of the
primitive Hecke completion. The inertia argument only excludes the
self-twist. As $\chi^*_{\infty}=1$, all the archimedean factors are
untwisted. Multiplying by the entire reciprocal gamma factors shows that
both the finite adjoint quotient and its partial completion
\begin{equation}\label{partial}
 L_{v_0}(s)L_{d,\chi^*}(s)
  =(G_d L_{d,\chi^*})(s)\prod_{\substack{v\mid\infty\\v\ne v_0}}L_v(s)^{-1}
\end{equation}
are entire of order at most one, with \eqref{partial} used at an
infinite target. For this partial completion we need entireness of the
completed quotient, not just of its finite part.

Ray character orthogonality expresses the sum in \eqref{signed} as the
average of Mellin integrals on $\Re s=1+\eta$, with each integral weighted
by $\overline{\chi(C)}$ and $0<\eta<1$. Before the deletions, the
integrand is $L_{d,\chi^*}(s)\widehat{\mathcal W}(s)X^s$. To omit the
primes of $\fm$ and $\Sigma_{v_0}$, multiply by the reciprocal
primitive trace-zero factor at each such prime. These reciprocals are
polynomials in inverse norm powers, and at a conductor prime the
primitive factor is already one.

For $\mathfrak f\ne\oo_F$ we shift to $\Re s=-\eta$, choosing $\eta$
small and avoiding the fixed gamma pole lines. No pole is crossed: for a
finite target $\Gamma(1+s)$ is holomorphic on $\Re s>-1$, and for an
infinite target we use \eqref{partial}. The quotient of the primitive
Rankin--Selberg and Hecke functional equations, as meromorphic identities,
expresses the finite quotient on the left edge in terms of the absolutely
convergent dual series and fixed gamma ratios. The ratios have polynomial
growth at large height by Stirling's formula, and the finite series on
the right edge is bounded. The finite quotient has order at most one, so
Phragm\'en--Lindel\"of gives a polynomial bound in the strip, after
dividing by a sufficiently large power of a linear factor with its zero
outside the strip. For each fixed modulus the deletion polynomials are
bounded throughout this vertical strip. The Mellin weight decays
exponentially at large height, so the horizontal integrals tend to zero.
This argument uses no automorphy of an adjoint lift.

The primitive finite dual series have uniformly bounded absolute sums
at $1+\eta$. Outside $S$ the majorant in \eqref{conv} has an absolutely
convergent series there by Jacquet--Shalika and convergence of
$\zeta_F(1+\eta)$. This also applies to the dual self-convolution, since
its untwisted list of roots is unchanged on taking the contragredient.
At the finitely many primes in $S$ we use Lemma~\ref{local-poles}.
Unramified twisting changes the coefficients only by phases, and at
conductor primes the factor is one.

Write $f\coloneqq\Nm\mathfrak f$, let $\mathfrak d_F$ be the different,
and let $\mathfrak c_d$ be the finite Artin conductor ideal of the
untwisted trace-zero parameters. The conductor number in the primitive
functional equation is $\Nm(\mathfrak c_d\mathfrak d_F^d)f^d$. On the
shifted line its variable part therefore has modulus
$f^{d(1/2+\eta)}$. We record the dependence of its phase on $\chi^*$.
Away from $\mathfrak f$, an unramified twist multiplies the local epsilon
factor by the value of $\chi^*$ at the uniformizer raised to the
conductor exponent plus the dimension times the different exponent
(Tate~\cite[\S\S3--4]{Tate}). These evaluations combine into the value
of $\chi^*$ at the fixed ideal $\mathfrak c_d\mathfrak d_F^d$, prime to
$\mathfrak f$.

At $\fl\mid\mathfrak f$ the additive conductor is $\oo_{F_{\fl}}$.
Write $q=\Nm\fl$ and $\varpi_{\fl}$ for a uniformizer. Let $\vartheta$
be the inverse residue-unit character of $\chi^*_{\fl}$ and let $\psi_0$
be the nontrivial additive character on $\F_q$ induced by
$t\mapsto\psi(\widetilde t/\varpi_{\fl})$. Put
\[
 \tau_{\fl}(\vartheta)\coloneqq
       \sum_{t\in\F_q^\times}\vartheta(t)\psi_0(t).
\]
In the positive Fourier convention, the Fourier transform of
${\chi^*}^{-1}\one_{\oo^\times}$ at $u/\varpi_{\fl}$, for a local
unit $u$, is $q^{-1}\chi^*_{\fl}(u)\tau_{\fl}(\vartheta)$ and vanishes
away from this valuation shell. The dual zeta integral thus gives the
Tate multiplier $q^{-s}\chi^*_{\fl}(\varpi_{\fl})\tau_{\fl}(\vartheta)$
for a conductor-one line. Its conductor is $q$ and its normalized
phase is $\chi^*_{\fl}(\varpi_{\fl})\tau_{\fl}(\vartheta)/\sqrt q$.
The uniformizer values of the $d$ untwisted unramified lines have
product one. After twisting them by $\chi^*_{\fl}$ the conductor is
$q^d$, and the phase is the $d$th power of the normalized line phase.

At each prime $\fl\mid\fm/\mathfrak f$, expand the deletion polynomial
in the primitive value $\chi^*(\fl)$, not the zero-extended ray
character value. The $d$ untwisted roots $\gamma_i$ come from
trace-zero endomorphisms, so their list is invariant under inversion.
At most $d/2$ have modulus greater than one and none has modulus greater
than $q=\Nm\fl$. The sum of the absolute values of the polynomial
coefficients on the shifted line is consequently at most
\[
 \prod_i(1+q^\eta|\gamma_i|)\le 2^d q^{d/2+d\eta}.
\]
The fixed deletions contribute bounded factors. Expand the dual series
absolutely along with the deletion polynomials. For each term of these
expansions the character dependence outside the Gauss sums has the form
$\chi^*(z)$, with $z$ a fixed id\`ele whose component at each
$\fl\mid\mathfrak f$ is $\varpi_{\fl}^d$. The other components account
for evaluations at prime-to-$\mathfrak f$ ideals: an inverse
representative of $C$ prime to the modulus, the fixed conductor,
deletion powers, and inverse dual ideals. The dual ideals are prime to
$\mathfrak f$ because the primitive local factors there are one.

For each such $z$, the sum over exact-conductor characters of the
resulting phases is bounded in modulus by
$h_F(d+1)^{\Omega(\mathfrak f)}f^{1/2}$. To prove this, use the map from
the id\`elic wide ray group modulo $\mathfrak f$ onto the ordinary ideal
class group, whose order is $h_F$. The kernel is the product of the
residue unit groups modulo the image of the global units: an id\`ele
with principal ideal becomes a unit id\`ele after division by a generator.
A tuple of nontrivial residue characters that is trivial on the global
unit image defines a character of the kernel. It extends to the full
ray group, since a character of a subgroup of a finite abelian group
can be extended by adjoining generators one at a time and taking
roots. There are $h_F$ extensions, and they differ by class-group
characters. Their sum at $z$ vanishes unless the full ideal of $z$,
including the conductor valuations $d$, is principal.

If the ideal is principal, divide by a generator so that the remaining
character evaluations are on fixed residue units. The sum over
extensions now contributes a factor $h_F$. To impose compatibility of
the residue characters, insert a normalized average over the global
unit image. For each unit in that average the sums separate by prime,
without any additional factor. At a prime of norm $q$, write the
remaining residue character evaluation as $\vartheta(c)$ with
$c\in\F_q^\times$. Expand the $d$th power of the Gauss sum and use
orthogonality over all residue characters, temporarily restoring the
trivial one. The resulting local sum is
\[
 (q-1)q^{-d/2}
    \sum_{\substack{x_1,\ldots,x_d\in\F_q^\times\\x_1\cdots x_d=c^{-1}}}
           \psi_0(x_1+\cdots+x_d).
\]
Deligne's hyper-Kloosterman estimate~\cite[p.~219]{Deligne} bounds the
inner sum by $dq^{(d-1)/2}$, since $\psi_0$ is nontrivial and the
prescribed product is nonzero. The correction for the trivial
character has modulus $q^{-d/2}$ because its Gauss sum is $-1$.
Thus the sum at each prime has modulus at most $(d+1)\sqrt q$.
Multiplying these bounds and taking the unit average proves the
asserted phase bound.

The order of the ray group modulo $\fm$ is $h_F$ times the order of
$(\oo_F/\fm)^\times$ divided by the size of the global unit image. Its
reciprocal is at most $X^{o(1)}/m$: the unit image has size $X^{o(1)}$,
and squarefreeness gives $m/\#(\oo_F/\fm)^\times\le2^{\Omega(\fm)}$.
On the shifted line the exponential factors in the fixed gamma
quotients cancel, leaving polynomial growth by Stirling's formula.
The weight gives exponential decay, and $X^{-\eta}\le1$. The absolute
convergence of the dual series thus permits termwise phase averaging
and integration. Combining the reciprocal ray group order, the phase
bound, the conductor power, and the deletion estimate, we obtain for
each exact nonunit conductor the contribution
\[
 \ll X^{o(1)}m^{-1} f^{(d+1)/2+d\eta}(m/f)^{d/2+d\eta}
 \le X^{o(1)}m^{(d-1)/2+d\eta}.
\]
Here the factors $(d+1)^{\Omega(\mathfrak f)}$ and
$2^{d\Omega(\fm/\mathfrak f)}$ have been absorbed into $X^{o(1)}$.
The number of exact conductors is at most
$2^{\Omega(\fm)}=X^{o(1)}$. As $m\le X^{O(1)}$, choosing $\eta$
sufficiently small gives $m^{d\eta}\le X^{\epsilon/2}$.

There are at most $h_F$ conductor-one characters. For them we keep the
line $1+\eta$, so poles at $1$ do not enter the estimate. Uniform
absolute convergence and integrability of the weight give a total
contribution $O(X^{1+\eta+o(1)}/m)$ after ray normalization. Taking
$\eta$ small in terms of $\epsilon$ and the fixed upper bound for
$\log(m)/\log(X)$ proves \eqref{signed}, since $d-1=D-2$.

For \eqref{mixed}, orthogonality uses the same ray character in both
Mellin variables. Before deletions the factors are $L_{d,\chi^*}(s)$
and $D_{\chi^*}(w)$, with weights $H^s\widehat U(s)$ and
$E^w\widehat V(w)$. In both factors we omit $S$ in place of
$\Sigma_{v_0}$, and at modulus primes we again use primitive values in
the deletion polynomials. For nonunit conductor the finite adjoint
factor is entire by Theorem~\ref{div} and division by its infinite
factors. The finite Hecke factor for $\chi^*\ne1$ is entire by
Tate~\cite[Main Theorem 4.4.1 and \S4.5]{TateThesis}. The argument for
the denominator of \eqref{completed} gives order at most one for the
Hecke completion and, by multiplication by the reciprocal gamma
factors, for its finite part. The functional equation and Stirling's
formula consequently give the same polynomial strip bounds as for the
adjoint quotient. Integration by parts with $t\,d/dt$ gives arbitrary
power decay for the Mellin transforms of both smooth compactly
supported weights. We can therefore move each line separately to
$-\eta$, with no residues and vanishing horizontal integrals. The strip
bounds for these shifts need only hold for each fixed modulus. The
bounds used on the shifted lines are uniform.

The total degree in the two functional equations is $d+1=D$. The
Hecke line adds the fixed ideal $\mathfrak d_F$ and the arithmetic
conductor factor $f$. At conductor primes it contributes the same
normalized line phase. Thus the variable conductor factor on the
shifted lines is $f^{D/2+D\eta}$. Adding the scalar root to the deletion
polynomials leaves the list invariant under inversion, so the total
absolute weight of the deletion expansions is at most
$2^{D\Omega(\fm/\mathfrak f)}(m/f)^{D/2+D\eta}$, apart from bounded
factors for the fixed deletions. Both dual series expand absolutely
on $1+\eta$, by the uniform adjoint bound and by $\zeta_F(1+\eta)$
for the Hecke line. The id\`ele $z$ now has conductor valuations $D$,
and the phase involves the $D$th power of one normalized Gauss sum at
each conductor prime rather than two independently averaged phases.
Class-group and unit orthogonality as before, with $D$ in place of $d$,
give the bound $h_F(D+1)^{\Omega(\mathfrak f)}f^{1/2}$. The absolute
convergence of the expansions and rapid decay of the two weights
against the fixed gamma ratios justify applying this bound term by
term under the integrals. Since $H^{-\eta}E^{-\eta}$ is bounded, the
normalized contribution for each exact nonunit conductor is
\[
 \ll X^{o(1)}m^{-1}f^{(D+1)/2+D\eta}(m/f)^{D/2+D\eta}
 \le X^{o(1)}m^{(D-1)/2+D\eta}.
\]
For the at most $h_F$ conductor-one characters, keep both lines at
$1+\eta$ and use the uniform absolute sums to get
$O(X^{o(1)}(HE)^{1+\eta}/m)$. The number of conductors is $X^{o(1)}$,
and the scales and the modulus are polynomially bounded in $X$. Taking
$\eta$ sufficiently small gives the $X^\epsilon$ loss in \eqref{mixed}.
\end{proof}

\subsection{Fields with finitely many units}

Over $\Q$ and imaginary quadratic fields, ordinary prime ideal moduli
suffice to isolate the target term on average.

\begin{lemma}\label{finiteunits}
Suppose $F=\Q$ or $F$ is imaginary quadratic. For the fixed-target data
of Definition~\ref{raydata} and every $\epsilon>0$,
\[
 |a(\fb)\mathcal W(\Nm\fb/X)|\ll_\epsilon X^{1-2/D+\epsilon}.
\]
\end{lemma}

\begin{proof}
Set $M=X^{2/D}$ and average \eqref{signed}, with $C=[\fb]_{\mathfrak q}$,
over prime ideals $\mathfrak q\notin S$ of norm in $(M,2M]$. The prime
ideal theorem gives $\gg_F M/\log M$ such primes. They are admissible
moduli because $\oo_F^\times$ is finite by Dirichlet's unit theorem and
$\Omega(\mathfrak q)=1$. The target ideal is prime to each modulus:
it is either the unit ideal or supported on $S$ with norm $X$.

Fix $\fa\ne\fb$ with $\Nm\fa\le X^2$. If $\fa/\fb$ is not principal,
these ideals cannot agree in a ray class. Otherwise write
$\fa/\fb=(\alpha)$. Since $F$ has just one infinite place, every
embedding modulus of $\alpha$ is
$\ll_F(\Nm\fa/\Nm\fb)^{1/[F:\Q]}$; at a complex place the two
embeddings have the same ordinary modulus. Equality of ray classes
implies $\alpha\equiv e\pmod{\mathfrak q}$ for some
$e\in\oo_F^\times$. In particular $\mathfrak q\mid(\alpha-e)\fb$.
The latter ideal is integral since $(\alpha)\fb=\fa$ and $e$ is a unit.
It is nonzero since $\fa\ne\fb$. The embedding moduli of $e$ are one,
so
\[
 \Nm\big((\alpha-e)\fb\big)\ll_F\Nm\fa+\Nm\fb\ll_F X^2.
\]
For each $e$ there are therefore $O_{F,n}(1)$ prime divisors in the
range $(M,2M]$ of norms. Since the unit group is finite, the fraction
of sampled moduli for which the two classes agree is
$O_{F,n}(\log M/M)$, uniformly in $\fa$.

For every small $\eta>0$, \eqref{weight} and the arbitrary decay for
large $t$ give $|\mathcal W(t)|\ll_\eta t^{-1-\eta}$. Absolute
convergence at $1+\eta$, together with the fraction just estimated,
bounds the average of the absolute off-diagonal sum over
$\Nm\fa\le X^2$ by $O_\epsilon(X^{1+\epsilon}/M)$. The tail
$\Nm\fa>X^2$ is $O_B(X^{-B})$ for any $B$, without any restriction on
ray classes. Indeed, for $Y=\Nm\fa>X^2$ use
$|\mathcal W(Y/X)|\ll(Y/X)^{-L'}$. The absolute sum is then
$O(X^{L'}X^{2(1+\eta-L')})$ by absolute convergence at $1+\eta$,
and $L'$ can be arbitrarily large. Subtracting the average signed
off-diagonal sum from the average in \eqref{signed} now bounds the
target term, since
$X/M=M^{(D-2)/2}=X^{1-2/D}$. This argument uses neither the split-prime
estimate nor the extended Riemann hypothesis for Dedekind zeta functions.
\end{proof}

\section{An absolute estimate from the mixed sum}\label{recur}

We use \eqref{mixed} to bound the positive majorant in a ray class. The
key point is that a large divisor in the convolution can be transferred
to the variable for which direct counting is effective.

\begin{proposition}\label{positive}
For $1\le Y\le X^2$ and every ray class $C$ modulo an admissible modulus
of Definition~\ref{raydata},
\begin{equation}\label{unsigned}
 \sum_{\substack{[\fa]_{\fm}=C\\Y\le\Nm\fa<2Y}}(b_0*1_0)(\fa)
       \ll_\epsilon X^\epsilon \big(Y/m+m^{(n^2-1)/2}\big).
\end{equation}
\end{proposition}

\begin{proof}
All ideal variables are nonzero and integral. For $j\ge1$ and a dyadic
value $E=2^k$ with $k\ge0$, put
\[
 M_j(E)\coloneqq
 \sum_{\substack{[\mathfrak c\mathfrak e]_{\fm}=C\\
                 E\le\Nm\mathfrak e<2E\\
                 2^{-j}Y/E\le\Nm\mathfrak c\le2^jY/E}}
           b_0(\mathfrak c)1_0(\mathfrak e)\ge0.
\]
When $Y\le\Nm(\mathfrak c\mathfrak e)<2Y$ and
$E\le\Nm\mathfrak e<2E$, we have
$Y/(2E)\le\Nm\mathfrak c\le2Y/E$. By the convolution in \eqref{conv}
and nonnegativity, the left side of \eqref{unsigned} is thus at most
$\sum_E M_1(E)$. Also, $M_j(E)=0$ for $E>2^jY$, since then the upper
bound for $\Nm\mathfrak c$ is less than one.

In a prescribed ray class, the number of ideals $\mathfrak e$ with
$E\le\Nm\mathfrak e<2E$ is $O_F(X^{o(1)}(1+E/m))$. To obtain this
bound, write $\mathfrak e=(\alpha)\fb_i$ with $\fb_i$ the fixed
integral representative of the ordinary class. The unit logarithm
lattice is cocompact in the sum-zero hyperplane. Thus Dirichlet's unit
theorem allows a choice of generator $\alpha\in\fb_i^{-1}$ with
$|\sigma(\alpha)|\ll_F E^{1/[F:\Q]}$ for every embedding $\sigma$.
The allowed residues in $\fb_i^{-1}/\fm\fb_i^{-1}$ form a single orbit
under the global unit image. Indeed, $\fb_i$ is prime to $\fm$, and
generators of two ideals in the same ray class have a ratio congruent
to a global unit modulo $\fm$. This gives at most $X^{o(1)}$ residues.

Within one residue, the difference $\gamma$ of two distinct generators
lies in $\fm\fb_i^{-1}$. The nonzero integral ideal $(\gamma)\fb_i$ is
divisible by $\fm$, so $|\Nm_{F/\Q}(\gamma)|\ge m/\Nm\fb_i$.
The absolute norm is at most the $[F:\Q]$th power of the largest embedding
modulus. Thus the chosen generators are separated by
$\gg_F m^{1/[F:\Q]}$ in the sup norm on the real embedding space of
dimension $[F:\Q]$, where each complex embedding contributes two real
dimensions. Packing disjoint balls of half that separation radius
inside the enlarged embedding box gives, per residue,
\[
 O_F\big((1+(E/m)^{1/[F:\Q]})^{[F:\Q]}\big)=O_F(1+E/m).
\]
Summing over the residues proves the count.

For $E\ge m$, fix $\mathfrak c$ in $M_j(E)$. The condition on
$\mathfrak c\mathfrak e$ prescribes a ray class for $\mathfrak e$, so
there are $O_F(X^{o(1)}E/m)$ choices. The incomplete Rankin--Selberg
series with $S$ omitted converges absolutely on $\Re s>1$, as in
\S\ref{ray}. In particular, for every $\nu>0$,
$\sum_{\mathfrak c} b_0(\mathfrak c)(\Nm\mathfrak c)^{-1-\nu}<\infty$.
The sum of $b_0(\mathfrak c)$ up to $2^jY/E$ is therefore
$O_{j,\nu}((Y/E)^{1+\nu})$. Choosing $2\nu<\eta$ and using $Y\le X^2$
gives
\begin{equation}\label{long}
 M_j(E)\ll_{j,\eta} X^\eta Y/m \qquad(E\ge m).
\end{equation}

For $E<m$, fix $0<\delta<1$. Majorize the two cutoffs by nonnegative
smooth functions $V(\Nm\mathfrak e/E)$ and
$U_j(\Nm\mathfrak c\,E/Y)$ supported in $[1/2,4]$ and
$[2^{-j-1},2^{j+1}]$, respectively. This is an upper bound because
$b_0\ge0$. Only after smoothing do we expand
\[
 b_0(\mathfrak c)=\sum_{\mathfrak d\mathfrak h=\mathfrak c}
             1_0(\mathfrak d)a_0(\mathfrak h).
\]
For $\Nm\mathfrak d\le X^\delta$, fix $\mathfrak d$ prime to $S$ and
$\fm$. Apply \eqref{mixed} with $H=Y/(E\Nm\mathfrak d)$ and ray class
$C[\mathfrak d]_{\fm}^{-1}$. If $H<2^{-j-1}$ the sum is zero, since
$\Nm\mathfrak h\ge1$ and $U_j$ is supported at arguments at most
$2^{j+1}$. Otherwise $H$ is bounded below as required in \eqref{mixed},
and $H\le Y\le X^2$. We keep both $\mathfrak h$ and $\mathfrak e$
inside the mixed sum before taking absolute values, since $a_0$ may
have either sign. The bound for each $\mathfrak d$ is a factor
$X^\epsilon$ times $Y/(m\Nm\mathfrak d)+m^{(n^2-1)/2}$. The packing
bound at the unit modulus, summed over ordinary classes and dyadic
intervals, gives $\sum_{\Nm\mathfrak d\le Z}1\ll_F Z$. Partial
summation then bounds the sum of $1/\Nm\mathfrak d$ by $O_F(1+\log X)$.
Using \eqref{mixed} with a smaller exponent to absorb this logarithm,
we obtain the total bound
\[
 \ll_{j,\eta} X^\eta\big(Y/m+X^\delta m^{(n^2-1)/2}\big).
\]

For $\Nm\mathfrak d>X^\delta$, take absolute values and apply
\eqref{conv} in the form
\[
 |a_0(\mathfrak h)|\le\sum_{\mathfrak k\mathfrak t=\mathfrak h}
                   1_0(\mathfrak k)b_0(\mathfrak t).
\]
Put $\mathfrak e'\coloneqq\mathfrak e\mathfrak d\mathfrak k$. The
supports of the two cutoffs imply
\[
 [\mathfrak e'\mathfrak t]_{\fm}=C,\qquad
 \Nm\mathfrak e'>EX^\delta/2,\qquad
 2^{-j-2}Y\le\Nm(\mathfrak e'\mathfrak t)\le 2^{j+3}Y.
\]
Indeed, $\Nm\mathfrak e\ge E/2$ and
$\mathfrak e'\mathfrak t=\mathfrak e\mathfrak c$. For fixed
$\mathfrak e'$ the number of triples $(\mathfrak e,\mathfrak d,\mathfrak k)$
is at most the ternary divisor function, whose local value at exponent
$b$ is $\binom{b+2}{2}$. Since $\Nm\mathfrak e'\le2^{j+3}X^2$, the
factorization bound of \S\ref{ray} with exponent $\eta/3$ bounds this
number by $O_{j,\eta}(X^\eta)$. The smooth weights are bounded by a
constant depending on $j$ and the chosen functions. If
$E'\le\Nm\mathfrak e'<2E'$ for a dyadic $E'$, the product bounds give
$2^{-j-3}Y/E'\le\Nm\mathfrak t\le2^{j+3}Y/E'$. The ideal
$\mathfrak e'$ remains prime to $S$ and $\fm$, so the pair contributes
to $M_{j+3}(E')$. Combining the two ranges for $\mathfrak d$ gives
\begin{equation}\label{recursion}
 M_j(E)\ll_{j,\eta}X^\eta
 \Big(Y/m+X^\delta m^{(n^2-1)/2}+
   \sum_{\substack{E'\ \mathrm{dyadic}\\
           EX^\delta/4\le E'\le2^{j+3}Y}}M_{j+3}(E')\Big)
 \qquad(E<m).
\end{equation}

To sum this recursion, take $0<\epsilon<1$ and put $\delta=\epsilon/4$.
For large $X$, each $E'$ in \eqref{recursion} satisfies
$E'\ge EX^{\delta/2}$. After $J=\lceil6/\delta\rceil+1$ applications,
starting from $j=1$ and $E\ge1$, the lower bound $X^{J\delta/2}$ exceeds
$2^{1+3J}X^2$. Hence every branch either reaches the range of
\eqref{long} or has an empty range by that depth. There are
$O_\epsilon((1+\log X)^{J+1})$ terms, including the initial dyadic
sum. The factor $X^\delta$ occurs only on the additive term in
\eqref{recursion}, so it occurs at most once per summand. Choose
$\eta<\epsilon/(4J+4)$. Each summand has a factor at most
$X^{\delta+(J+1)\eta}\le X^{\epsilon/2}$, and the count of terms is
$O_\epsilon(X^{\epsilon/2})$. This proves \eqref{unsigned}.
\end{proof}

The modulus can be reduced to suit the smaller norm scale that remains
after the factors at $S$ have been separated.

\begin{lemma}\label{restore}
Suppose $\mathfrak r$ satisfies the conditions of \S\ref{ray}, all its
prime factors have norm $X^{o(1)}$ uniformly, and
$\Nm\mathfrak r=Y^\varrho X^{o(1)}$ with $1\le Y\le X^2$. Then
\[
 \sum_{\substack{[\fa]_{\mathfrak r}=C\\Y\le\Nm\fa<2Y}}|a(\fa)|
 \le\sum_{\substack{[\fa]_{\mathfrak r}=C\\Y\le\Nm\fa<2Y}}a^+(\fa)
 \ll_\epsilon X^\epsilon Y^{1-\varrho}.
\]
\end{lemma}

\begin{proof}
Write $\fa=\mathfrak h\mathfrak a_0$ with $\mathfrak h$ supported on
$S$ and $\mathfrak a_0$ prime to $S$, and set $H=\Nm\mathfrak h\le2Y$.
By multiplicativity, $a^+(\fa)$ is $a^+(\mathfrak h)$ times
$(b_0*1_0)(\mathfrak a_0)$. Suppose first that $H\le Y$. Choose a divisor
of $\mathfrak r$ by adjoining prime factors until its norm reaches
$(Y/H)^\varrho$ or until there are no factors left. If the norm reaches
the threshold, it exceeds it by at most the largest prime norm,
$X^{o(1)}$. If all primes are used without reaching it, the norm is
$\Nm\mathfrak r=Y^\varrho X^{o(1)}$, which is at least
$(Y/H)^\varrho X^{-o(1)}$. In either case the divisor has norm
$(Y/H)^\varrho X^{o(1)}$. It is itself admissible, since taking a
divisor does not increase the number of primes or the size of the unit
image.

Project the ray class to this divisor and divide by the class of
$\mathfrak h$, which is prime to the modulus. This only enlarges the
set of possible $\mathfrak a_0$. Apply \eqref{unsigned} at scale $Y/H$.
Both terms on its right are
$O_\eta(X^\eta(Y/H)^{1-\varrho})$, after absorbing the subpower factors
in the modulus norm, because $1-\varrho=\varrho(n^2-1)/2$. If
$Y<H\le2Y$, the prime-to-$S$ part has norm less than two. Only the
unit ideal can contribute, with weight one. As $1/2\le Y/H<1$, this
bound is also $O((Y/H)^{1-\varrho})$.

The remaining sum over $\mathfrak h$ is bounded by
\[
 \sum_{\substack{\mathfrak h\ \text{supported on }S\\\Nm\mathfrak h\le2Y}}
       a^+(\mathfrak h)(\Nm\mathfrak h)^{\varrho-1}
 \ll_\eta X^\eta.
\]
Indeed, there are $O_S((1+\log X)^{|S|})$ such ideals, since each
prime exponent is $O(1+\log X)$, and \eqref{pointwise} with a smaller
exponent bounds each summand by an arbitrarily small power of $2Y$.
Taking $\eta$ sufficiently small in the two estimates proves the
upper bound. The first inequality is the pointwise majorization
$|a|\le a^+$.
\end{proof}

\section{Split primes \texorpdfstring{$p$ with $p-1$}{p with p-1} smooth}\label{splitprimes}

We count primes that split completely in the normal closure $\widetilde F$
of $F/\Q$ and whose predecessor has no large prime factor. These primes
supply the moduli in \S\ref{average}. The extended Riemann hypothesis for
Dedekind zeta functions from~\cite{Artin} enters only in this section.
Write $P^+(a)$ for the largest prime factor of an integer $a>1$ and put
$P^+(1)=1$. We use $\varphi$ for Euler's totient function, $\mu$ for the
M\"obius function, and $\zeta_m$ for a primitive $m$th root of unity. The
variables $m$ and $k$ range over positive integers.

\begin{lemma}\label{split}
For every fixed $\beta$ with $1/(2\sqrt{\mathrm e})<\beta<\frac12$,
\begin{equation}\label{splitbound}
 \#\{x<p\le 2x:\ p\text{ splits completely in }\widetilde F,\
                           P^+(p-1)\le x^\beta\}=x^{1-o(1)}
 \qquad(x\to\infty).
\end{equation}
Consequently, for any $0<\lambda<\frac12-\frac1{4\sqrt{\mathrm e}}$, we may
fix such a $\beta$ and a $\kappa>1$ with $2\lambda<1-1/\kappa$ and
$\beta<1/\kappa$.
\end{lemma}

\begin{proof}
We count factorizations $p-1=mk$ in which both factors are close to
$\sqrt p$ on a logarithmic scale. On the smaller side, the prime ideal
theorem in $\widetilde F(\zeta_m)$ gives an asymptotic for the weight of
those $m$ with a prime factor exceeding $x^\beta$. On the larger side,
we recover the same asymptotic by averaging over the ways to distribute
prime factors of intermediate size between $m$ and $k$. This averaging
takes place at fixed $p$, so it preserves complete splitting.

\subsection{Counting divisors on the smaller side}
We first compute the total weight of the factorizations and the portion
for which the smaller factor has a prime divisor exceeding $x^\beta$.
Put $L\coloneqq\log x$ and $H\coloneqq L^{1/4}$. Write
$\mathcal P_{\widetilde F}(x)$ for the rational primes in $(x,2x]$ that
split completely in $\widetilde F$. Fix a nonnegative, nonzero function
$w_{\mathrm{spl}}\in C_c^\infty((-2,-1))$ and define
\[
 w_-(m)\coloneqq w_{\mathrm{spl}}\left(\frac{\log m-L/2}{H}\right),\qquad
 w_+(m)\coloneqq w_{\mathrm{spl}}\left(-\frac{\log m-L/2}{H}\right).
\]
Put $J_\beta(m)\coloneqq\one_{P^+(m)>x^\beta}$. For functions of the two
factors, write
\[
 \ScriptS(f)\coloneqq\sum_{p\in\mathcal P_{\widetilde F}(x)}\ \sum_{mk=p-1}f(m,k),
 \qquad \ScriptS_0\coloneqq\ScriptS(w_-(m)).
\]
We will show that for some $c>0$,
\begin{equation}\label{smallside}
 \ScriptS_0\sim c\frac{xH}{L}\int_{\R} w_{\mathrm{spl}},
 \qquad
 \ScriptS(w_-(m)J_\beta(m))
   =\left(\log\frac{1}{2\beta}+o(1)\right)\ScriptS_0.
\end{equation}

The field $E_m\coloneqq\widetilde F(\zeta_m)$ encodes the two conditions
$p\in\mathcal P_{\widetilde F}(x)$ and $m\mid p-1$. For $m\le\sqrt x$, put
$j(m)\coloneqq[\widetilde F\cap\Q(\zeta_m):\Q]$. The degree of $E_m$ is
$[\widetilde F:\Q]\varphi(m)/j(m)$, and the logarithm of its root
discriminant is $O_F(1+\log m)$. To see the discriminant bound, take the
minimal polynomial of $\zeta_m$ over $\widetilde F$. It is a monic
integral factor of $t^m-1$, so its derivative at $\zeta_m$ divides
$m\zeta_m^{m-1}$. The relative different divides the ideal generated by
that derivative. Taking norms in the discriminant formula for the tower
gives
\[
 \frac{\log|\Delta_{E_m}|}{[E_m:\Q]}
 \le \frac{\log|\Delta_{\widetilde F}|}{[\widetilde F:\Q]}+\log m.
\]
The Dedekind zero-location result~\cite[component~B, extended Riemann hypothesis]{Artin}
places the zeros of
the entire continuation of $(s-1)\zeta_E(s)$ in $\Re s>0$ on the line
$\Re s=1/2$. We apply it to all the fields $E_m$, including $m=1$.

For a number field $E$, let $d_E\coloneqq[E:\Q]$ and define
$\psi_E(t)\coloneqq\sum_{\Nm\fl^k\le t}\log\Nm\fl$, where $\fl$ ranges
over prime ideals and $k\ge 1$. Under Dedekind GRH for $E$,
Greni\'e--Molteni~\cite[Corollary~1.2, (1.5)]{GM} give, for $t\ge100$,
\[
 |\psi_E(t)-t|\le\sqrt t\left[
 \left(\frac{\log t}{2\pi}+2\right)\log|\Delta_E|
 +\left(\frac{(\log t)^2}{8\pi}+2\right)d_E\right].
\]
For $x\le t\le2x$, the normalized increment
$(\psi_{E_m}(t)-\psi_{E_m}(x))/d_{E_m}$ therefore has main term
$(t-x)/d_{E_m}$ and error $O_F(\sqrt x L^2)$, uniformly for
$m\le\sqrt x$. A term of residue degree $f$ and power $k$ with
$fk\ge2$ lies over a rational prime $p\le\sqrt{2x}$. Each prime ideal
over $p$ contributes at most $\log(2x)$ in total over its powers, and
there are at most $d_{E_m}$ such ideals, so the total normalized weight
removed at this step is $O(\sqrt x L)$. We also remove degree-one terms
over ramified rational primes. These divide $m\Delta_{\widetilde F}$
by the different bound, and their normalized cost is at most $\log p$
per prime, hence $O_F(\log(2m))$ in total. Both removals are absorbed
in the error for the normalized increment.

At an unramified rational prime, residue degree one is equivalent to
complete splitting because $E_m/\Q$ is Galois. Each such prime contributes
$\log p$ to the normalized increment. Restricting Frobenius to the two
fields in the compositum shows that splitting in $E_m$ is equivalent
to splitting in $\widetilde F$ and congruence to $1$ modulo $m$.
Partial summation against $1/\log t$ now gives
\begin{equation}\label{splitAP}
 \#\{p\in\mathcal P_{\widetilde F}(x):p\equiv1\bmod m\}
 =\frac{j(m)}{[\widetilde F:\Q]\varphi(m)}\int_x^{2x}\frac{dt}{\log t}
              +O_F(\sqrt x L^2).
\end{equation}
The moduli in the support of $w_-$ are at most $\sqrt x\,e^{-H}$.
Summing the errors in \eqref{splitAP} over them gives
$O_F(xe^{-H}L^2)=o(xH/L)$.

The dependence of $j(m)$ on $m$ is periodic. By the Kronecker--Weber
theorem~\cite[Lecture 20, Theorem 20.1]{SutherlandKW}, the maximal abelian
subfield of $\widetilde F$ is contained in $\Q(\zeta_M)$ for some fixed $M$.
Every intersection $\widetilde F\cap\Q(\zeta_m)$ lies in that subfield.
The identity $\Q(\zeta_M)\cap\Q(\zeta_m)=\Q(\zeta_{(m,M)})$ follows by
comparing degrees, using the cyclotomic compositum of conductor
$\mathrm{lcm}(m,M)$ and the totient identity
$\varphi(m)\varphi(M)=\varphi((m,M))\varphi(\mathrm{lcm}(m,M))$.
Thus $j(m)$ depends only on $(m,M)$. We use this to obtain
\begin{equation}\label{periodic}
 \sum_{\upsilon\le z}\frac{j(\upsilon)}{\varphi(\upsilon)}=c'\log z+O_F(1)
 \qquad(z\ge1),\qquad c'>0.
\end{equation}
Indeed, expand $\upsilon/\varphi(\upsilon)=\sum_{a\mid \upsilon}\mu^2(a)/\varphi(a)$ and write
$\upsilon=ab$. The sum on the left of \eqref{periodic} becomes
\[
 \sum_{a\le z}\frac{\mu^2(a)}{a\varphi(a)}
                \sum_{b\le z/a}\frac{j(ab)}{b}.
\]
For each $a$, the sum of $j(ab)$ up to any endpoint differs from its
periodic mean times the length by $O_F(1)$, uniformly in $a$. Partial
summation against $1/b$ gives that mean times $\log(z/a)$ plus $O_F(1)$,
with the error bounded using $1+\int_1^\infty t^{-2}\,dt$. The series
$\sum_{a\ge1}(1+\log a)/(a\varphi(a))$ converges by the bound
$\varphi(a)\gg\sqrt a$, which holds prime power by prime power with a
possible factor $1/\sqrt2$ at two. This convergence bounds the terms
involving $\log a$ and allows us to extend the coefficient of $\log z$
to all $a$, since $\log z\le\log a$ on the tail. The term $a=1$ has
positive mean, so $c'>0$.

Partial summation in \eqref{periodic} replaces the weighted sum against
$w_-$ by $c'\int_0^\infty w_-(t)\,dt/t+O_{F,w_{\mathrm{spl}}}(1)$. The error is bounded
by the total variation $\int_0^\infty|w_-'(t)|\,dt=\int_{\R}|w_{\mathrm{spl}}'(z)|\,dz$,
and the substitution $(\log t-L/2)/H$ evaluates the integral as
$H\int_{\R}w_{\mathrm{spl}}$. Together with \eqref{splitAP} and
$\int_x^{2x}dt/\log t\sim x/L$, this proves the first assertion of
\eqref{smallside}, with $c=c'/[\widetilde F:\Q]$. The same partial
summation applies when the argument of $w_-$ is rescaled.

On the support of $w_-$, a modulus counted by $J_\beta$ has exactly one
prime factor $\ell>x^\beta$, and this factor occurs to the first power:
indeed $\beta>\frac14$ implies $\ell^2>\sqrt x$. Write $m=\ell \upsilon$.
Then $\upsilon<\ell$, so $\varphi(m)=(\ell-1)\varphi(\upsilon)$. For large $x$,
$\ell>M$, which gives $(m,M)=(\upsilon,M)$ and therefore $j(m)=j(\upsilon)$. When
$x^\beta<\ell\le\sqrt x\,e^{-2H}$, the support of $w_-(\ell t)$ lies
in $t>1$. Applying \eqref{periodic} to this rescaled weight gives
\[
 \sum_\upsilon\frac{j(\upsilon)}{\varphi(\upsilon)}w_-(\ell \upsilon)
           =c'H\int_{\R}w_{\mathrm{spl}}+O_{F,w_{\mathrm{spl}}}(1).
\]
For $\sqrt x\,e^{-2H}<\ell\le\sqrt x\,e^{-H}$, the same argument on
$t\ge1$ bounds the inner sum by $O_{F,w_{\mathrm{spl}}}(H)$. The prime number theorem
with its classical error term bounds the sum of $1/(\ell-1)$ over this
latter interval by $O(H/L)$. On the main range Mertens' theorem gives
$\sum 1/(\ell-1)=\log(1/(2\beta))+o(1)$, since the logarithms of the
endpoints are $\beta L$ and $L/2-2H$. The difference between
$1/(\ell-1)$ and $1/\ell$ contributes $o(1)$ there. Substituting these
estimates into \eqref{splitAP} proves the second assertion of
\eqref{smallside}.

\subsection{Interchanging the two factors}
The total weight of factorizations with a large prime factor on the
larger side agrees asymptotically with that on the smaller side. More
precisely,
\begin{equation}\label{reflected}
 \ScriptS(w_-(m)J_\beta(k))=\ScriptS(w_-(m)J_\beta(m))+o(xH/L).
\end{equation}
The argument also works with any uniformly bounded prime weight in
place of the complete-splitting indicator, because the prime $p$ stays
fixed throughout the redistribution of its factors.

Interchange $m$ and $k$ on the left of \eqref{reflected}. The resulting
weight $w_-(k)$ differs from $w_+(m)$ by $O_{w_{\mathrm{spl}}}(1/H)$, since
$\log(mk)=L+O(1)$. Either weight can be nonzero only when $\log m$ lies
in an interval of length $O(H)$ about $L/2$. In this range
$\log(x/m)\asymp L$, so the Brun--Titchmarsh inequality~\cite[Chapter~6]{IK}
bounds the number of pairs, even without the splitting condition, by
$\ll (x/L)\sum_m1/\varphi(m)\ll xH/L$. The last bound follows from
\eqref{periodic} and $j(m)\ge1$. The replacement thus has error
$O_{w_{\mathrm{spl}}}(x/L)$, and it suffices to prove
\begin{equation}\label{reflection}
 \ScriptS\big(J_\beta(m)\Upsilon(\log m-L/2)\big)=o(xH/L),
 \qquad \Upsilon(t)\coloneqq w_{\mathrm{spl}}(t/H)-w_{\mathrm{spl}}(-t/H).
\end{equation}

We redistribute the prime factors with logarithms between
$U\coloneqq L^{1/10}$ and $V\coloneqq L^{4/5}$. Let $\mathcal B_{\mathrm{spl}}$ be the
set of primes $\ell$ with $e^U<\ell\le e^V$, and let $Q$ be the part of
$mk$ supported on $\mathcal B_{\mathrm{spl}}$, including all powers. We may discard
pairs for which $Q$ is not squarefree or $\log Q>V\log^2 L$. To bound
the first set, note that if $\ell^2\mid Q$, then $\ell^2$ divides one
of $m,k$ or $\ell$ divides both. Removing the two factors of $\ell$
leaves at most $\sum_{a\le 2x/\ell^2}2x/(\ell^2a)\ll xL/\ell^2$ pairs
in each case. Summation over $\ell>e^U$ bounds the number by
$\ll xL\sum_{\ell>e^U}\ell^{-2}=o(xH/L)$, even over all $mk\le2x$.
For the second set, bound the indicator of $mk\le2x$ by
$(2x/(mk))^{1+1/L}$ and sum the resulting geometric series for $m$ and
$k$ at each prime. This gives
\[
 \sum_{mk\le2x}Q^{1/V}\ll
 x\zeta(1+1/L)^2
 \prod_{\ell\in\mathcal B_{\mathrm{spl}}}
 \left(\frac{1-\ell^{-1-1/L}}{1-\ell^{-1-1/L+1/V}}\right)^2
 \ll xL^2.
\]
The product is bounded because
$\ell^{1/V}-1\ll(\log\ell)/V$ in this range and
$V^{-1}\sum_{\ell\le e^V}(\log\ell)/\ell=O(1)$. On the discarded set,
$Q^{1/V}>e^{\log^2 L}$, so its cardinality is
$O(xL^2e^{-\log^2 L})$. Both sets therefore contribute $o(xH/L)$ to
\eqref{reflection}, since the weights are bounded.

For a fixed retained $Q$, write $m=m_0\upsilon$ and $k=k_0Q/\upsilon$, where $\upsilon\mid Q$
and $m_0,k_0$ have no prime factors in $\mathcal B_{\mathrm{spl}}$. All the primes of
$\mathcal B_{\mathrm{spl}}$ are below $x^\beta$ for large $x$, so
$J_\beta(m)=J_\beta(m_0)$. The primality and splitting conditions on
$Qm_0k_0+1$ are likewise independent of $\upsilon$. With $\Omega$ counting
prime factors with multiplicity and $\delta_t$ the unit point mass at
$t$, put
\[
 \mu_Q\coloneqq 2^{-\Omega(Q)}\sum_{\upsilon\mid Q}\delta_{-\log \upsilon},
 \qquad \Upsilon_Q\coloneqq\mu_Q*\Upsilon.
\]
Thus $\Upsilon_Q(t)=2^{-\Omega(Q)}\sum_{\upsilon\mid Q}\Upsilon(t+\log \upsilon)$.
Summing over $\upsilon$ at fixed $Q,m_0,k_0$ replaces the signed factor by
$2^{\Omega(Q)}\Upsilon_Q(\log m_0-L/2)$. We take absolute values only
after this sum. At that point we can drop the complete-splitting
condition from the upper bound: no independence between splitting and
the factorization of $p-1$ is required.

\subsection{An upper bound after summing over divisors}
We bound the sum over $m_0,k_0$ by an elementary sieve. Partition the
range of $\log m_0$ into intervals of length one. On an interval
$M_0\le m_0<\mathrm e M_0$ meeting the support of
$\Upsilon_Q(\log m_0-L/2)$, we have
$\log M_0=L/2+O(H+\log Q+1)$. Since $\log Q\le V\log^2 L=o(L)$,
both $M_0$ and $x/(QM_0)$ are $x^{1/2+o(1)}$, uniformly in the retained
$Q$. We show that the number of contributing pairs on this interval,
without the splitting condition, is
\begin{equation}\label{intervalsieve}
 \ll \frac{x}{QL}\left(\frac UV\right)^2.
\end{equation}

We use the following form of the upper-bound sieve. Suppose that for
each prime $q\le z\coloneqq R^{1/10}$ there are $\nu(q)\le 2$ excluded
residue classes, with $\nu(q)<q$. The number of positive integers up to
$R$ avoiding all these classes is
$\ll R\prod_{q\le z}(1-\nu(q)/q)$. To derive the bound from the additive
large sieve~\cite[Chapter~7]{IK}, omit the primes with $\nu(q)=0$. For
each remaining prime, take the function that is $1$ on the allowed
classes and $-(q-\nu(q))/\nu(q)$ on the excluded classes. Its mean is
zero and its normalized squared norm is $(q-\nu(q))/\nu(q)$. For a
squarefree $\upsilon$ made up of these primes, multiply the functions for
$q\mid \upsilon$. By the Chinese remainder theorem, the product has Fourier
support on reduced fractions with denominator $\upsilon$ and normalized
squared norm $\prod_{q\mid \upsilon}(q-\nu(q))/\nu(q)$.

Let $\mathcal M$ be the sifted set and put
$S(\alpha)\coloneqq \sum_{m\in\mathcal M}\exp(2\pi im\alpha)$. The
product function is $1$ on $\mathcal M$, so Cauchy's inequality and
Parseval on the cyclic group give
\[
 |\mathcal M|^2\prod_{q\mid \upsilon}\frac{\nu(q)}{q-\nu(q)}
 \le \sum_{\substack{a\bmod \upsilon\\(a,\upsilon)=1}} |S(a/\upsilon)|^2,
\]
with $|S(0)|^2$ on the right for $\upsilon=1$. The reduced fractions with
denominators at most $\sqrt R$ are $1/R$-separated modulo one, so the
large sieve bounds the sum of the right-hand sides by
$O(R|\mathcal M|)$. If $\mathcal M$ is nonempty, division by
$|\mathcal M|$ bounds its size by $O(R)$ divided by
\[
 \sum_{\substack{\upsilon\le\sqrt R\\\upsilon\mid\prod_{q\le z}q}}
      \prod_{q\mid \upsilon}\frac{\nu(q)}{q-\nu(q)}.
\]
The unrestricted sum of the weights in the denominator is
$\prod_{q\le z}(1-\nu(q)/q)^{-1}$. In the probability measure obtained
by normalizing this sum, the prime $q$ divides $\upsilon$ with probability
$\nu(q)/q$. Thus the mean of $\log \upsilon$ is
$\sum_{q\le z}\nu(q)\log q/q\le 2\log z+O(1)$. By Markov's inequality,
the mass with $\log \upsilon>\frac12\log R$ is at most
$(2\log z+O(1))/(\frac12\log R)=\frac25+o(1)$. At least half of the
unrestricted weight therefore lies in $\upsilon\le\sqrt R$ for large $R$,
which proves the stated sieve bound.

For a fixed $m_0$ in the interval with no prime factor in $\mathcal B_{\mathrm{spl}}$,
sieve $k_0\le 2x/(QM_0)$ with
$\nu(q)=\one_{q\in\mathcal B_{\mathrm{spl}}}+\one_{q\nmid Qm_0}$. The first exclusion
is $k_0\equiv0\bmod q$ and the second is
$k_0\equiv-(Qm_0)^{-1}\bmod q$. The two classes are distinct when
both occur. The prime $p=Qm_0k_0+1>x$ is larger than every sieving
prime, and $2\notin\mathcal B_{\mathrm{spl}}$, so $\nu(q)<q$ also holds at $q=2$.
The sieve range contains all of $\mathcal B_{\mathrm{spl}}$, since
$\log(x/(QM_0))\sim L/2$ and $V=o(L)$. When both exclusions occur,
$1-2/q\le(1-1/q)^2$, so the primality exclusions contribute at most
$\prod_{q\le z}(1-1/q)\prod_{q\mid Qm_0}(1-1/q)^{-1}$. The exclusions
from $\mathcal B_{\mathrm{spl}}$ contribute $\prod_{q\in\mathcal B_{\mathrm{spl}}}(1-1/q)\asymp U/V$
by Mertens' theorem. Using that theorem also for $q\le z$, we bound the
number of choices for $k_0$ by
\[
 \ll \frac{x}{QM_0L}\frac UV\frac{Qm_0}{\varphi(Qm_0)}.
\]
Here $Q/\varphi(Q)\ll1$: the logarithm of this ratio is
$O(\sum_{\ell\mid Q}1/\ell)$, which is
$O(e^{-U}\log Q/U)$ because every prime of $Q$ exceeds $e^U$.

It remains to sum $m_0/\varphi(m_0)$ over the allowed $m_0$. Expand this
ratio over divisors $a$ as in the proof of \eqref{periodic}. Each such
$a$ has no prime factor in $\mathcal B_{\mathrm{spl}}$. For $a\le\sqrt{M_0}$, use the
sieve with only the exclusions from $\mathcal B_{\mathrm{spl}}$ on the integers
$m_0/a\le\mathrm e M_0/a$; the sieve range still contains $\mathcal B_{\mathrm{spl}}$.
The count is $O((M_0/a)U/V)$, and the sum of $1/(a\varphi(a))$
converges. For $a>\sqrt{M_0}$, the unrestricted bound
$\mathrm e M_0/a$ for the number of multiples gives a contribution
\[
 \ll M_0\sum_{a>\sqrt{M_0}}\frac1{a\varphi(a)}\ll M_0^{3/4}.
\]
The total sum of $m_0/\varphi(m_0)$ is therefore $O(M_0U/V)$. Combining
this with the bound for $k_0$ proves \eqref{intervalsieve}.

We now sum the interval bounds against $|\Upsilon_Q|$. On each unit
interval the supremum of a differentiable function in absolute value
is bounded by its mean absolute value plus the integral of its
absolute derivative. Hence the sum of the suprema for $\Upsilon_Q$ is
at most $\|\Upsilon_Q\|_1+\|\Upsilon'\|_1$, since $\Upsilon_Q'$ is an
average of translates of $\Upsilon'$. Here $\|\cdot\|_j$ denotes the
$L^j(\R,dt)$ norm, and $\|\Upsilon'\|_1=O_{w_{\mathrm{spl}}}(1)$. Inserting
\eqref{intervalsieve} and extending the positive sum to all squarefree
$Q$ supported on $\mathcal B_{\mathrm{spl}}$, we bound the retained contribution to
\eqref{reflection} by
\[
 \ll_{w_{\mathrm{spl}}} \frac{x}{L}\left(\frac UV\right)^2
   \sum_{Q\mid\prod_{\ell\in\mathcal B_{\mathrm{spl}}}\ell}
     \frac{2^{\Omega(Q)}}{Q}\big(1+\|\Upsilon_Q\|_1\big)
 \ll_{w_{\mathrm{spl}}} \frac{x}{L}\big(1+\mathbb E\|\Upsilon_Q\|_1\big).
\]
In the last inequality we used
$\prod_{\ell\in\mathcal B_{\mathrm{spl}}}(1+2/\ell)\asymp(V/U)^2$. The expectation
$\mathbb E$ and probability $\mathbb P$ refer to the measure on these
squarefree $Q$ with weights proportional to $2^{\Omega(Q)}/Q$.
Expanding the product shows that each $\ell\in\mathcal B_{\mathrm{spl}}$ divides $Q$
independently with probability $2/(\ell+2)$.

\subsection{A Fourier estimate for the random divisor measure}
We show that the random average of translates satisfies
$\mathbb E\|\Upsilon_Q\|_1=o(H)$. Let $\mathcal Q$ be the set of $Q$ with
$\log Q\le V\log^2 L$ and satisfying the following condition for every $a=2^jH$ with integer $j\ge0$ and
$a\le V/L^{1/50}$
\[
 r_a\coloneqq\#\{\ell\mid Q:\log\ell>a\}\ge 1.8\log(V/a).
\]
The expected values of $\log Q$ and $r_a$ are
\[
 \mathbb E\log Q=\sum_{\ell\in\mathcal B_{\mathrm{spl}}}\frac{2\log\ell}{\ell+2}\ll V,
 \qquad
 \mathbb E r_a=\sum_{e^a<\ell\le e^V}\frac2{\ell+2}
       =2\log(V/a)+o(1).
\]
The second estimate is uniform by Mertens' theorem, since $a\ge H>U$ and
replacing $1/(\ell+2)$ by $1/\ell$ has error $O(e^{-a})$ in the sum.
With $t=\frac1{10}$, apply Markov's inequality to $e^{-t r_a}$. Using
independence and $1+x\le e^x$ gives
\[
 \mathbb P(r_a<1.8\log(V/a))
 \le \exp\big(1.8t\log(V/a)+(e^{-t}-1)\mathbb E r_a\big).
\]
Since $1.8t+2(e^{-t}-1)<-0.01$, this probability is $\ll(a/V)^{0.01}$,
which is at most a constant times $L^{-0.01/50}$ at each of the
$O(\log L)$ values of $a$. The union bound tends to zero. Also,
$\mathbb P(\log Q>V\log^2 L)\ll 1/\log^2 L$ by Markov's inequality.
Thus $\mathbb P(Q\notin\mathcal Q)=o(1)$, and the complement of
$\mathcal Q$ contributes $o(H)$ to the expectation, because
$\|\Upsilon_Q\|_1\le\|\Upsilon\|_1\ll_{w_{\mathrm{spl}}} H$.

We use the Fourier transform with kernel $e^{-i\xi t}$. Each prime
$\ell\mid Q$ contributes $(1+e^{i\xi\log\ell})/2$ to
$\widehat\mu_Q(\xi)$, because $\mu_Q$ assigns equal mass to the divisors
of the squarefree integer $Q$. The squared modulus of this factor is
$\cos^2(\xi\log\ell/2)$. For each admissible $a$ and
$1/a\le |\xi|\le L$, we have
\begin{align}
 \mathbb E\big[\one_{\mathcal Q}|\widehat\mu_Q(\xi)|^2\big]
 &\le 2^{-1.8\log(V/a)}
     \mathbb E\Big[2^{r_a}\prod_{\ell\mid Q}
                     \cos^2\Big(\frac{\xi\log\ell}{2}\Big)\Big]\notag\\
 &\le 2^{-1.8\log(V/a)}
        \prod_{e^a<\ell\le e^V}
              \Big(1+\frac{2\cos(\xi\log\ell)}{\ell+2}\Big)
 \ll (a/V)^{1.24}.
 \label{randomFourier}
\end{align}
For the first inequality, use $2^{r_a}\ge 2^{1.8\log(V/a)}$ on
$\mathcal Q$. In the second, the factors from $\ell\le e^a$ have
expectations at most one. For each $\ell>e^a$, independence gives the
expected factor
$1+\frac2{\ell+2}(2\cos^2(\xi\log\ell/2)-1)$, which is the factor in
the product. The logarithm of the product is at most
$2\sum_{e^a<\ell\le e^V}\cos(\xi\log\ell)/\ell+O(1)$ by
$\log(1+t)\le t$.

The prime number theorem with its classical error term gives, for
some $c_1>0$,
\[
 \sum_{e^a<\ell\le e^V}\frac{\cos(\xi\log\ell)}{\ell}
 =\int_a^V\frac{\cos(\xi t)}{t}\,dt
  +O\big((1+L)(1+a)^3e^{-c_1\sqrt a}\big)=O(1).
\]
Indeed, write the prime counting function as the logarithmic integral
plus $O(te^{-c_1\sqrt{\log t}})$. The derivative of
$t^{-1}\cos(\xi\log t)$ is at most $(1+|\xi|)/t^2$ in absolute value.
Partial summation then bounds the error, including endpoint terms, by a
constant times
$(1+L)(e^{-c_1\sqrt a}+\int_a^\infty e^{-c_1\sqrt u}\,du)$. Substituting
$v=\sqrt u$ and decreasing $c_1$ if necessary gives the displayed
error, which is bounded because $a\ge L^{1/4}$. Integration by parts
with primitive $\sin(\xi t)/\xi$ bounds the integral by
$3/(|\xi|a)\le3$. The product in \eqref{randomFourier} is therefore
bounded, and $1.8\log 2>1.24$ proves its final estimate.

The Fourier transform of $\Upsilon$ satisfies
\[
 |\widehat\Upsilon(\xi)|\ll_{w_{\mathrm{spl}}}
 \min\big(H^2|\xi|,\ H(1+H|\xi|)^{-3}\big).
\]
The first bound follows from $\int\Upsilon=0$ by subtracting the
constant term of the Fourier kernel. The second follows from smoothness
and dilation. Since $\widehat\Upsilon_Q=\widehat\mu_Q\widehat\Upsilon$,
on each band $1/a\le |\xi|\le2/a$ the integral of
$\mathbb E[\one_{\mathcal Q}|\widehat\Upsilon_Q|^2]$ is
$O_{w_{\mathrm{spl}}}(H^4a^{-3}(a/V)^{1.24})$ by \eqref{randomFourier}. As $a$ doubles,
these bounds decrease by the ratio $2^{-3+1.24}<1$, so their sum is
bounded by a constant times the bound at $a=H$. For $1/H\le |\xi|\le L$,
use \eqref{randomFourier} with $a=H$ and integrate the rapid-decay
bound for $\widehat\Upsilon$; this gives $O_{w_{\mathrm{spl}}}(H(H/V)^{1.24})$ as well.
The largest admissible $a$ exceeds $V/(2L^{1/50})$, so the bands and
this last interval cover all remaining frequencies except those with
$|\xi|\le2L^{1/50}/V$ or $|\xi|>L$. On these two ranges use
$|\widehat\mu_Q|\le1$, so that the integrand is bounded by
$O_{w_{\mathrm{spl}}}(H^4|\xi|^2)$ and $O_{w_{\mathrm{spl}}}(H^{-4}|\xi|^{-6})$, respectively.
Plancherel thus gives
\[
 \mathbb E[\one_{\mathcal Q}\|\Upsilon_Q\|_2^2]
 \ll_{w_{\mathrm{spl}}} H(H/V)^{1.24}+H^4 L^{3/50}/V^3+H^{-4}L^{-5}
       =o\left(\frac{H^2}{V\log^2 L}\right).
\]
With $H=L^{1/4}$ and $V=L^{4/5}$ the three terms are
$L^{-0.432}$, $L^{-1.34}$, and $L^{-6}$, each a smaller power of $L$
than $H^2/V=L^{-0.3}$.

For $Q\in\mathcal Q$, the support of $\Upsilon_Q$ lies in
$[-2H-\log Q,2H]$, an interval of length $O(V\log^2 L)$. Applying
Cauchy's inequality first on this interval and then in probability
shows that
\[
 \mathbb E[\one_{\mathcal Q}\|\Upsilon_Q\|_1]
 \ll (V\log^2 L)^{1/2}
      \big(\mathbb E[\one_{\mathcal Q}\|\Upsilon_Q\|_2^2]\big)^{1/2}
 =o(H).
\]
Adding the contribution from the complement of $\mathcal Q$ gives
$\mathbb E\|\Upsilon_Q\|_1=o(H)$. The bound for the retained pairs and
the estimate for the discarded pairs now give \eqref{reflection} and
hence \eqref{reflected}.

\subsection{Completion of the prime count}
We retain the factorizations for which neither factor has a prime
divisor exceeding $x^\beta$. Because $w_-$ is nonnegative, subtracting
the weight of the two exceptional sets gives, by \eqref{smallside}
and \eqref{reflected},
\[
 \ScriptS\big(w_-(m)(1-J_\beta(m))(1-J_\beta(k))\big)
 \ge\left(1-2\log\frac1{2\beta}+o(1)\right)\ScriptS_0.
\]
The constant is positive exactly when $\beta>1/(2\sqrt{\mathrm e})$.
Every prime that contributes has $P^+(p-1)\le x^\beta$. Its total
weight is $O_{w_{\mathrm{spl}}}(\tau(p-1))=x^{o(1)}$, where $\tau$ is the divisor
function. Since $\ScriptS_0\asymp xH/L$, the lower bound gives at
least $x^{1-o(1)}$ distinct primes, and the number is at most $O(x)$.
This proves \eqref{splitbound}.

Finally, the assumed range for $\lambda$ makes the interval
$(1/(2\sqrt{\mathrm e}),\min(\frac12,1-2\lambda))$ nonempty. Choose
$\beta$ in that interval and then choose
$1/(1-2\lambda)<\kappa<1/\beta$. These choices give $\kappa>1$ and both
required strict inequalities.
\end{proof}

\section{Averaging over ray classes}\label{average}

We bound the total absolute contribution of the ideals other than $\fb$
by averaging over moduli built from the primes of Lemma~\ref{split}.
An ideal can belong to the target ray class only if one global unit gives
compatible congruences at all the sampled primes. We exclude the few ideals
for which a unit gives many such congruences and estimate the probability
of belonging to the target class for the remaining ideals.

\begin{lemma}\label{average-bound}
Use the fixed-target data of Definition~\ref{raydata}. Let
$0<\lambda<\frac12-\frac1{4\sqrt{\mathrm e}}$, and put
\[
 u\coloneqq\varrho+\frac{2}{(D+1)(D-2+2\lambda)}.
\]
The family constructed in the proof has moduli $\mathfrak q$ of norm
$X^{u+o(1)}$ and satisfies
\[
 \mathbb E\!\sum_{\substack{[\fa]_{\mathfrak q}=[\fb]_{\mathfrak q}\\
                            \fa\ne\fb}}
 |a(\fa)\mathcal W(\Nm\fa/X)|
 \ll_{\lambda,\epsilon} X^{1-\varrho-\lambda(u-\varrho)+\epsilon}
 \qquad(\epsilon>0).
\]
\end{lemma}

\begin{proof}
Choose $\beta$ and $\kappa$ as in Lemma~\ref{split}, and put
$y=(\log X)^\kappa$. For each rational prime counted in \eqref{splitbound}
with $x=y$, other than those below a place in $S$, choose one degree-one
prime ideal above it in $F$. Denote the resulting set by $\mathcal P$.
We take an ordered, uniformly distributed sample of
$N_1=\lfloor u\log X/\log y\rfloor$ primes from $\mathcal P$ without
replacement. There are enough primes because $|\mathcal P|=y^{1-o(1)}$
and $N_1=O(y^{1/\kappa}/\log y)$, with $\kappa>1$. In particular,
$N_1/|\mathcal P|=o(1)$. The norm of the sample product is between
$y^{N_1}$ and $(2y)^{N_1}$. The logarithms of both bounds are
$u\log X+O(\log y+N_1)$, so the norm is $X^{u+o(1)}$ uniformly over all
samples. We will multiply the sample product by one ideal that depends
on $X$ and the target but not on the sample.

One set of $X^{o(1)}$ units suffices to represent the unit images in all
the sample products. In fact, every residue field in $\mathcal P$ is
$\F_p$ with $p\le 2y$ and $P^+(p-1)\le y^\beta$. Its multiplicative group
therefore has exponent dividing
\[
 \mathcal J\coloneqq\prod_{\substack{\ell\le y^\beta\\\ell\ \mathrm{prime}}}
     \ell^{\lfloor\log(2y)/\log\ell\rfloor}.
\]
The inequality $\kappa\beta<1$ gives
\[
 \log\mathcal J\le y^\beta\log(2y)
     =(\log X)^{\kappa\beta}\log(2y)=o(\log X).
\]
Choose generators for the free part of the unit group and let $\mathcal U$
consist of their products with exponents taken modulo $\mathcal J$,
multiplied by every root of unity in $F$. Writing $\mu(F)$ for the group
of roots of unity and $r_1,r_2$ for the numbers of real and complex places,
we have $|\mathcal U|\le |\mu(F)|\mathcal J^{r_1+r_2-1}=X^{o(1)}$. Every
global unit has the same residues as one member of $\mathcal U$
simultaneously at all primes in $\mathcal P$, because $p-1\mid\mathcal J$
for each underlying rational prime $p$. Only these residues matter, so no
height bound on $\mathcal U$ is needed. A product of at most $N_1$ primes
from $\mathcal P$ is squarefree, prime to $S$, and of polynomially bounded
norm in $X$. Together with the bound on the unit image and
$N_1=o(\log X)$, this verifies the conditions on moduli in \S\ref{ray}.

Absolute convergence and \eqref{weight} allow us to restrict the count
to $\Nm\fa\le X^2$. More generally, for any $\nu>0$ and $Y\ge X$, the
contribution of all ideals with $Y\le\Nm\fa<2Y$ is
$O_{\nu,L}(Y^{1+\nu}(Y/X)^{-L})$: the absolute coefficient sum on this
range is $O_\nu(Y^{1+\nu})$, and \eqref{weight} bounds the weight by
$O_L((Y/X)^{-L})$. For any fixed $\xi>0$ and $L>1+\nu$, summing over
dyadic ranges starting at $X^{1+\xi}$ gives
\[
 O_{\nu,L}\bigl(X^{(1+\xi)(1+\nu)-\xi L}\bigr).
\]
Taking $\xi=1$ and choosing $L$ sufficiently large makes the contribution
from norms above $X^2$ smaller than any prescribed power of $X^{-1}$,
uniformly in the modulus.

\subsection{Ideals agreeing often with a unit}
We count the ideals of norm at most $X^2$ that agree with a fixed unit at
many primes in $\mathcal P$. A necessary condition for an ideal $\fa$ to
belong to the target ray class is that $\fa/\fb$ be principal. For each
such $\fa$ choose a balanced generator $\alpha_{\fa}$ of $\fa/\fb$.
To make this choice, translate the vector of logarithms of the
archimedean moduli of any generator by the logarithmic vector of a unit.
Dirichlet's unit theorem permits a translate at bounded distance, in
terms of $F$ alone, from the vector with all coordinates equal to
$[F:\Q]^{-1}\log(\Nm\fa/\Nm\fb)$. Thus
\[
 |\sigma(\alpha_{\fa})|\ll_F
    (\Nm\fa/\Nm\fb)^{1/[F:\Q]}
 \qquad(\sigma:F\hookrightarrow\C).
\]
If $\fa\ne\fa'$, their generators differ and both belong to $\fb^{-1}$.
Consequently $(\alpha_{\fa}-\alpha_{\fa'})\fb$ is a nonzero integral
ideal. Taking the product of the bounds at all embeddings and multiplying
by $\Nm\fb$ gives
$\Nm((\alpha_{\fa}-\alpha_{\fa'})\fb)\ll_F X^2$.

For $e\in\mathcal U$ define
\[
 I_e(\fa)\coloneqq\{\fl\in\mathcal P:\alpha_{\fa}\equiv e\bmod\fl\}.
\]
The congruence is defined since the denominator of $\alpha_{\fa}$ is
prime to every sampled prime. If $\fl$ belongs to both $I_e(\fa)$ and
$I_e(\fa')$, subtracting the congruences eliminates $e$ and shows that
$\fl$ divides $(\alpha_{\fa}-\alpha_{\fa'})\fb$. The product of all such
primes divides that ideal, and each has norm greater than $y$. The norm
bound therefore yields
\begin{equation}\label{overlap}
 |I_e(\fa)\cap I_e(\fa')|\ll_F\frac{\log X}{\log y}
 \qquad(\fa\ne\fa').
\end{equation}
Indeed, the cardinality multiplied by $\log y$ is at most
$2\log X+O_F(1)$.

Call an ideal frequent if $|I_e(\fa)|\ge |\mathcal P|y^{-\lambda}$ for
some $e\in\mathcal U$. There are only $X^{o(1)}$ frequent ideals. To see
this, fix $e$, denote by $J_0$ the number of ideals satisfying the
threshold for this $e$, and let $c_{\fl}$ count those whose set
$I_e(\fa)$ contains $\fl$. Then
$\sum_{\fl\in\mathcal P}c_{\fl}\ge J_0|\mathcal P|y^{-\lambda}$.
In the sum of $c_{\fl}^2$, the diagonal pairs contribute at most
$J_0|\mathcal P|$, while each ordered pair of distinct ideals contributes
at most $O_F(\log X/\log y)$ by \eqref{overlap}. Applying Cauchy's
inequality to the sum of $c_{\fl}$ gives
\[
 J_0^2|\mathcal P|y^{-2\lambda}
 \le J_0|\mathcal P|+O_F(J_0^2\log X/\log y).
\]
The factor $|\mathcal P|y^{-2\lambda}=y^{1-2\lambda-o(1)}$ grows faster
than $\log X=y^{1/\kappa}$ because $1-2\lambda>1/\kappa$. For all
sufficiently large $X$, the last term on the right is thus at most half
the left side. If $J_0>0$, dividing the resulting inequality by
$\frac12 J_0|\mathcal P|y^{-2\lambda}$ gives $J_0\le 2y^{2\lambda}$.
Summing over $\mathcal U$ gives the claimed $X^{o(1)}$ bound.

\subsection{One additional prime}
We adjoin a rational prime to the modulus to exclude every frequent ideal
$\fa\ne\fb$ with $a(\fa)\ne0$. For each of these ideals the integer
$(\Nm\fa)^2-(\Nm\fb)^2$ is nonzero. At an infinite target this follows
because $\fb=\oo_F$ is the only ideal of norm one. At a finite target,
an ideal with the same norm as $\fb=\fp^j$ is supported over the rational
prime below $\fp$. Deleting the factors at $\Sigma_{v_0}$ leaves only
powers of $\fp$ among such ideals with nonzero coefficient, and the norm
then determines the power.

Let $R\le X^{o(1)}$ be the number of these frequent ideals, allowing
$R=0$. Each of the nonzero integers just considered has absolute value
$O(X^4)$, so together they have $O(R\log X)$ distinct prime divisors.
Set
\[
 Z\coloneqq(R+1)^2(\log X)^4+y^2.
\]
Here $Z=X^{o(1)}$ and $Z/\log Z$ grows faster than $(R+1)\log X$.
The prime number theorem therefore gives a prime $p_*\in[Z,2Z]$ that
divides none of these integers, is unramified in $F$, and lies below no
prime in $S$. Moreover, $p_*>2y$ and $p_*^{[F:\Q]}=X^{o(1)}$.

For every sample define $\mathfrak q$ to be its product times $p_*\oo_F$.
This modulus is squarefree and has norm $X^{u+o(1)}$. The unit image
grows by at most the size $p_*^{[F:\Q]}$ of $\oo_F/p_*\oo_F$, and the
number of prime factors grows by at most $[F:\Q]$. Thus \eqref{signed}
applies to $\mathfrak q$.

Suppose that $[\fa]_{\mathfrak q}=[\fb]_{\mathfrak q}$. Then $\fa/\fb$
has a generator $a$ congruent to one at every prime above $p_*$. Since
$p_*$ is unramified, $p_*\oo_F$ is the product of the distinct primes
above it. Thus $a$ belongs to $1+p_*(\oo_F\otimes\Z_{p_*})$. In the
free $\Z_{p_*}$-algebra $\oo_F\otimes\Z_{p_*}$, multiplication by $a$
has matrix congruent to the identity modulo $p_*$. Taking determinants
shows that $\Nm_{F/\Q}(a)\equiv1\bmod p_*$. Its absolute value is
$\Nm\fa/\Nm\fb$, with denominator prime to $p_*$. It follows that
$\Nm\fa\equiv\pm\Nm\fb\bmod p_*$, so $p_*$ divides
$(\Nm\fa)^2-(\Nm\fb)^2$. The choice of $p_*$ rules this out for every
frequent ideal with $a(\fa)\ne0$ and $\fa\ne\fb$, independently of the
sample.

\subsection{The remaining ideals}
We estimate the contribution of the nonfrequent ideals by using the first
part of the sample to apply Lemma~\ref{restore} and the rest to bound the
conditional probability of ray class equality. Fix a dyadic range
$Y\le\Nm\fa<2Y$ with $\Nm\fa\le X^2$. Let $\mathfrak r$ be the product
of the first
\[
 j_0\coloneqq\min(N_1,\lfloor\varrho\log Y/\log y\rfloor)
\]
primes in the sample, with the empty product interpreted as the unit
ideal. If $j_0<N_1$, then
$\log\Nm\mathfrak r=\varrho\log Y+O(\log y+j_0)$ by the bounds on the
sampled norms and the rounding in $j_0$. The same estimate holds when
$j_0=N_1$ and $Y^\varrho\le X^u$, because in that case both rounded
indices equal $N_1$. In particular $\Nm\mathfrak r=Y^\varrho X^{o(1)}$
uniformly when $Y^\varrho\le X^u$.

Ray class equality modulo $\mathfrak q$ requires
$[\fa]_{\mathfrak r}=[\fb]_{\mathfrak r}$. Fix the first $j_0$ primes
and a nonfrequent ideal satisfying this necessary condition. If it lies
in the target class modulo $\mathfrak q$, the ratio of its balanced
generator to a generator congruent to one modulo $\mathfrak q$ is a
global unit. Some $e\in\mathcal U$ represents that unit at every sampled
prime. All of the remaining $N_1-j_0$ primes must therefore belong to a
single $I_e(\fa)$. For a fixed $e$, each draw has at most
$|\mathcal P|y^{-\lambda}$ eligible primes and at least
$|\mathcal P|-N_1$ candidates. Ignoring the congruence at $p_*$ and
summing the probabilities over $e\in\mathcal U$, we obtain the bound
\[
 |\mathcal U|\left(\frac{|\mathcal P|y^{-\lambda}}{|\mathcal P|-N_1}\right)^{N_1-j_0}
 \le X^{o(1)}(X^u/Y^\varrho)^{-\lambda}
 \qquad(Y^\varrho\le X^u).
\]
Here $(N_1-j_0)\log y=u\log X-\varrho\log Y+O(\log y)$, and the factor
$(1-N_1/|\mathcal P|)^{-N_1}$ is $X^{o(1)}$: its logarithm is
$O(N_1^2/|\mathcal P|)=o(\log X)$ since $N_1/|\mathcal P|=o(1)$ and
$N_1=o(\log X)$. The bound holds for every choice of the first $j_0$
primes.

For $Y^\varrho\le X^u$, the conditions of Lemma~\ref{restore} hold for
$\mathfrak r$: it is an admissible modulus, its prime factors have norm
at most $2y=X^{o(1)}$, and its norm is $Y^\varrho X^{o(1)}$. Thus the
sum of $|a(\fa)|$ over the dyadic range in the target class modulo
$\mathfrak r$ is $O_{\epsilon}(X^{\epsilon/3}Y^A)$. Multiply this bound
by the uniform conditional probability and by the weight bound
\eqref{weight}, then average over the first $j_0$ primes. Absorbing the
subpower factor into $X^{\epsilon/3}$, we find that the expected weighted
absolute contribution of this range is at most
\[
 O_{\epsilon,\eta,L}\bigl(X^{2\epsilon/3-\lambda u+A+\eta}
        Y^{\lambda\varrho-\eta}(1+Y/X)^{-L}\bigr).
\]
Choose $0<\eta<\lambda\varrho$ and $L>\lambda\varrho$. The dyadic sum of
$Y^{\lambda\varrho-\eta}(1+Y/X)^{-L}$ is
$O(X^{\lambda\varrho-\eta})$. For $Y\le X$ this follows from the positive
exponent of $Y$, and for $Y>X$ it follows from the decay of
$(1+Y/X)^{-L}$. If $Y^\varrho>X^u$, then
$Y>X^{1+(u-\varrho)/\varrho}$. The absolute tail estimate proved above,
now with $\xi=(u-\varrho)/\varrho$, makes these ranges negligible to
any prescribed power of $X^{-1}$ by taking $L$ sufficiently large.
Together with the tail beyond $X^2$ and the exclusion of the frequent
ideals, this gives the claimed estimate, since
$A-\lambda u+\lambda\varrho=1-\varrho-\lambda(u-\varrho)$.
\end{proof}

The target ideal is coprime to every sampled modulus, so its term in the
ray sum is independent of the sample. It equals the expected signed ray
sum minus the expected signed sum over the other ideals in the target
class. Lemma~\ref{two} bounds the first expectation by \eqref{signed},
and Lemma~\ref{average-bound} bounds the absolute value of the second.
The split-prime set is used for the conditional probability estimate;
there is no restriction on the signs of the coefficients.

Put $b_\lambda\coloneqq A-\lambda(u-\varrho)$. For
$m=\Nm\mathfrak q=X^{u+o(1)}$, the two terms $X/m$ and $m^{(D-2)/2}$
in \eqref{signed} have exponents $1-u$ and $u(D-2)/2$, up to $o(1)$.
The definition of $u$ gives
\[
 (u-\varrho)\bigl((D-2)/2+\lambda\bigr)
    =\frac1{D+1}=A-\varrho(D-2)/2.
\]
Thus $u(D-2)/2=b_\lambda$, while
$1-u=A-(u-\varrho)\le b_\lambda$ because $\lambda<1$. Absorbing the
subpower factors into the arbitrary $X^\epsilon$ loss, we conclude that
\begin{equation}\label{gen-diag}
 |a(\fb)\mathcal W(\Nm\fb/X)|\ll_{\lambda,\epsilon}X^{b_\lambda+\epsilon}.
\end{equation}

\section{Extraction at the target and the constants}\label{sec:extraction}

We deduce the bounds on the local inducing exponents by converting the
estimate for the target term into a half-plane of holomorphy for its local
factor.

\begin{lemma}\label{local-extract}
For either target in Definition~\ref{raydata}, suppose that $0<b<1$ and
that for every sufficiently small $\epsilon>0$ one has
$|a(\fb)\mathcal W(\Nm\fb/X)|\ll_\epsilon X^{b+\epsilon}$ along the
prescribed $X$. Then $2m_{v_0}\le b$.
\end{lemma}

\begin{proof}
At a finite target, $\mathcal W(1)=\mathrm e^{-1}$ and the coefficients
$a(\fp^j)$ are those of the primitive factor $L_{v_0}$, which is retained
whether or not $v_0$ is ramified. The hypothesis gives
$|a(\fp^j)|\ll_\epsilon (\Nm\fp^j)^{b+\epsilon}$. On a compact subset of
$\Re s>b$, choose $\epsilon$ smaller than its distance to $\Re s=b$.
The terms of $\sum_{j\ge0}a(\fp^j)(\Nm\fp^j)^{-s}$ are then bounded by
a summable geometric sequence, so this series defines a holomorphic
function on $\Re s>b$. It agrees with $L_{v_0}$ in the original
half-plane of absolute convergence and hence continues that factor.

At an infinite target, $a(\oo_F)=1$ and $X$ ranges over all sufficiently
large real numbers. Taking $t=1/X$ in the hypothesis yields
$\mathcal W(t)=O_\epsilon(t^{-b-\epsilon})$ as $t\downarrow0$. Hence
\[
 \int_0^\infty \mathcal W(t)t^s\,\frac{dt}{t}
\]
converges locally uniformly and is holomorphic on $\Re s>b$. Near zero
we again choose $\epsilon$ smaller than the distance to the boundary on
each compact set, and at infinity we use the rapid decay in \eqref{weight}.
Writing $t=\exp x$ in Definition~\ref{raydata} identifies
$\exp(2x)\mathcal W(\exp x)$ as the inverse Fourier transform, with
kernel $\exp(-i\tau x)$ and normalization $1/(2\pi)$, of
$\tau\mapsto L_{v_0}(2+i\tau)$. The latter function is integrable by
the exponential decay of the gamma product. The former is integrable
in $x$ by the bounds at zero and infinity. Fourier inversion therefore
identifies the Mellin integral with $L_{v_0}(s)$ on $\Re s=2$. This
continues the gamma product at the chosen real or complex place to
$\Re s>b$.

At either target, if $m_{v_0}>0$, the pole at $2m_{v_0}$ from
Lemma~\ref{local-poles} cannot lie in the half-plane of holomorphy.
Therefore $2m_{v_0}\le b$. The same inequality holds immediately if
$m_{v_0}=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{newbound}]
For an arbitrary $F$, the exponent in \eqref{gen-diag} satisfies
$0<b_\lambda=u(D-2)/2$ and $b_\lambda\le A<1$. In terms of $n$, the
identity $b_\lambda=1-\varrho-\lambda(u-\varrho)$ gives
\[
 b_\lambda=1-\frac{2}{n^2+1}
 -\frac{2\lambda}{(n^2+1)(n^2-2+2\lambda)}
 <1-\frac{2}{n^2+1}.
\]
Lemma~\ref{local-extract} therefore gives $2m_{v_0}\le b_\lambda$ for
each fixed $0<\lambda<\lambda_*$, where
$\lambda_*\coloneqq\frac12-\frac1{4\sqrt{\mathrm e}}$. We may let
$\lambda$ tend to $\lambda_*$ in this numerical inequality without any
uniformity in the implicit constants of \eqref{gen-diag}. Since
$(u-\varrho)/2=1/((D+1)(D-2+2\lambda))$, we obtain
\[
 m_{v_0}\le\frac12-\frac1{D+1}
      -\frac{\lambda_*}{(D+1)(D-2+2\lambda_*)}.
\]
Substituting $D=n^2$ and using
\[
 \frac{\lambda_*}{D-2+2\lambda_*}
   =\frac{2\sqrt{\mathrm e}-1}{4\sqrt{\mathrm e}(D-1)-2}
\]
 gives the first inequality of \eqref{allbound}.

The difference between this bound and $1/2-1/D$, multiplied by $D^2$,
is
\[
 \begin{aligned}
 \frac{D}{D+1}\left(1-\frac{D\lambda_*}{D-2+2\lambda_*}\right)
   &= (1-\lambda_*)\frac{D(D-2)}{(D+1)(D-2+2\lambda_*)} \\
   &< 1-\lambda_* = \frac12+\frac1{4\sqrt{\mathrm e}} < 0.652.
 \end{aligned}
\]
The first strict inequality uses $D>2$ and $0<\lambda_*<1$. The last
follows from $\mathrm e>65/24>(125/76)^2$. This proves the second
inequality in \eqref{allbound}.

For $F=\Q$ or $F$ imaginary quadratic, Lemma~\ref{finiteunits} gives the
target estimate with $b=1-2/D\in(0,1)$. Applying
Lemma~\ref{local-extract} proves \eqref{rational}. The place $v_0$ was
arbitrary throughout.
\end{proof}

\section{Conductors and coefficient estimates}\label{conductors}

We compare the adjoint and standard conductors and establish coefficient
and strip estimates for the primitive adjoint $L$-function. Throughout
this section and the rest of the proof of Theorem~\ref{infinite}, we take
$n\ge2$ and retain every finite Euler factor of $L(s,\pi,\Ad)$, including
those omitted in Section~\ref{ray}. The analytic inputs to the proof are
Rankin--Selberg theory, \eqref{LRSbound}, and the entireness and finite
order of $L(s,\pi,\Ad)$. Corollary~\ref{finitead} with $\chi=\one$ gives
entireness and shows that $p(s)L(s,\pi,\Ad)$ has order at most one.
Dividing by the polynomial $p(s)=s(1-s)$ preserves this order bound.
For the trivial twist, the only arithmetic input in
Lemma~\ref{artin-local} is the Dedekind zeta quotient theorem in
\cite[component~C, quotient theorem]{Artin}. The proof of Theorem~\ref{infinite}
is independent of the extended Riemann hypothesis
and uses neither the nontrivial twists in Theorem~\ref{div} nor the
improvement in Theorem~\ref{newbound}.

In ranks $2\le n\le4$, both analytic properties follow independently of
the divisibility argument and of \cite{Artin}. Yang
\cite[Corollary~3]{Yang4} gives entireness of $L(s,\pi,\Ad)$. Let
$R_\infty(s)$ and $D_{\one,\infty}(s)$ be the archimedean products of
$L(s,\pi\times\tpi)$ and $\zeta_F(s)$, respectively, and put
$G_1(s)\coloneqq R_\infty(s)/D_{\one,\infty}(s)$. For $\chi=\one$ we have
$R^*(s)=L(s,\pi\times\tpi)R_\infty(s)$. With the opposite determinant twists
of Section~\ref{sec:divisibility}, the primitive Rankin--Selberg theorem
\cite[\S3.2, (3.8) and the following sentence]{PT} gives that $pR^*$ is
entire of order at most one. The argument for the completed Hecke function
in that section gives the same conclusion for $p\zeta_F^*$. By
Definition~\ref{ad-data}, $G_1^{-1}$ is a product of reciprocal gamma
factors, each entire of order at most one \cite[\S5.8]{DLMF}. Thus
\[
 L(s,\pi,\Ad)=\frac{p(s)R^*(s)G_1(s)^{-1}}{p(s)\zeta_F^*(s)}
\]
is an entire quotient of two entire functions of order at most one.
The pole of $\zeta_F^*$ at zero is simple and genuine, so the denominator
does not vanish there. The Jensen and subharmonic Poisson estimates of
Section~\ref{sec:divisibility} therefore give order at most one for the
quotient: Jensen bounds the circle mean of the positive logarithm of the
reciprocal denominator by that of the denominator up to an additive
constant, and the Poisson estimate bounds the maximum on a disk by the
corresponding mean on a circle of twice the radius. The interpolation
arguments below require only finite order for each fixed $\pi$.

\subsection{Normalization of the conductors}
We normalize the analytic conductors using real gamma factors at every
archimedean place. At the finite places, let $\mathfrak q_\pi$ and
$\mathfrak q_{\pi\times\tpi}$ denote the conductor ideals of $L(s,\pi)$
and $L(s,\pi\times\tpi)$, respectively. The local Langlands correspondence
\cite{LLC,HT01} and its compatibility with local pair factors
\cite[\S1.5(iii) and \S2.9]{LLCpairs} identify their exponents with the
Artin conductor exponents of the corresponding Weil--Deligne
representations, including the contribution of monodromy
\cite[\S 4.1]{Tate}.

Write $\pi_\infty\coloneqq\bigotimes_{v\mid\infty}\pi_v$. With the conventions
\[
 \GR(s)=\pi^{-s/2}\Gamma(s/2),\qquad
 \Gamma_{\C}(s)=2(2\pi)^{-s}\Gamma(s)=\GR(s)\GR(s+1),
\]
the archimedean products take the form
\[
 \begin{aligned}
 L(s,\pi_\infty)&=\prod_{j=1}^{n[F:\Q]}\GR(s+\nu_j),\\
 L(s,\pi_\infty,\Ad)&=\frac{L(s,\pi_\infty\times\tpi_\infty)}
   {\zeta_{F,\infty}(s)}
   =\prod_{j=1}^{(n^2-1)[F:\Q]}\GR(s+\mu_j).
 \end{aligned}
\]
Here $\zeta_{F,\infty}(s)$ has one factor $\GR(s)$ for each real place
and one factor $\Gamma_\C(s)$ for each complex place. The shifts are
counted with multiplicity, and the adjoint list is obtained from the
self-pair list by removing the factors for the scalar line at each place.
We use the conductor quantities
\[
 \begin{aligned}
 \cc_\pi&\coloneqq |\Delta_F|^n\Nm\mathfrak q_\pi
        \prod_{j=1}^{n[F:\Q]}(3+|\nu_j|),\\
 q_{\Ad\pi}&\coloneqq |\Delta_F|^{n^2-1}\Nm\mathfrak q_{\pi\times\tpi},\qquad
 \cc_{\Ad\pi}\coloneqq q_{\Ad\pi}
        \prod_{j=1}^{(n^2-1)[F:\Q]}(3+|\mu_j|).
 \end{aligned}
\]
The scalar line splits off the local tensor parameter because
$T\mapsto(\tr T/n)\operatorname{Id}$ commutes with the Weil action and
with commutator monodromy. Its conductor ideal is $\oo_F$, so removing
it leaves the finite conductor ideal unchanged. The conductor number
also includes the norm of the different to the power of the dimension,
from the additive character obtained by trace to $\Q$. Removing the
scalar line therefore lowers the power of $|\Delta_F|$ in that number
by one. In particular, $\cc_\pi,\cc_{\Ad\pi}\ge1$. In
Sections~\ref{conductors}--\ref{primefinish}, implicit constants may
depend on $n$ and $[F:\Q]$ as well as on the indicated subscripts.

The adjoint shifts satisfy $\Re\mu_j\ge-1$ for all $j$ and $|\mu_j|\le1$
for some $j$. The first assertion follows because an archimedean tensor
shift has real part at least $-2m_v$: the weight shifts in the tempered
tensor product are nonnegative, and $-2m_v\ge-1+2/(n^2+1)$ by
\cite[Proposition~3.3]{MS}. For the second assertion, restrict the local
parameter at an infinite place to $\C^\times$ in the Weil group. In a
basis of characters, the diagonal trace-zero endomorphisms give an
$(n-1)$-dimensional subspace of the $\C^\times$-invariants. At a complex
place, a trivial summand gives the two real shifts $0$ and $1$. At a
real place, the full space of $\C^\times$-invariants is stable under the
real Weil group, which acts on it through its quotient of order two.
This nonzero space therefore has a trivial or sign constituent, giving
shift $0$ or $1$, respectively.

\begin{lemma}\label{condlemma}
The analytic conductors satisfy
\begin{equation}\label{cond}
 \cc_{\Ad\pi}\ll \cc_\pi^{2n-2}.
\end{equation}
\end{lemma}

\begin{proof}
At a finite place let $(V,N)$ be the local Weil--Deligne representation
of $\pi_v$, and let $I$ be inertia. Its conductor exponent is
\[
 a(V,N)=\operatorname{Sw}(V)+n-\dim(\ker N)^I,
\]
where the Swan conductor $\operatorname{Sw}(V)$ is the integral of
$\operatorname{codim}V^{I^u}$ over the positive upper ramification
indices $u$. For $H=I^u$, put $k\coloneqq n-\dim V^H$. The action of
inertia factors through a finite group, so $V^H$ has an $H$-stable
complement. If $k>0$, the endomorphisms of $V^H$ extended by zero on that
complement, together with the identity on the complement extended by
zero on $V^H$, give a subspace of dimension $(n-k)^2+1$ in
$\operatorname{End}(V)^H$. Consequently
\[
 \operatorname{codim}\operatorname{End}(V)^H
 \le n^2-(n-k)^2-1=(2n-2)k-(k-1)^2\le(2n-2)k.
\]
If $k=0$, the codimension is zero. Integrating the inequality gives
$\operatorname{Sw}(\operatorname{End}V)\le(2n-2)\operatorname{Sw}(V)$.

We bound the monodromy term by the same codimension inequality. Put
$k\coloneqq n-\dim(\ker N)^I$. As $N$ commutes with $I$, it preserves both
$V^I$ and the sum of the nontrivial inertia-isotypic subspaces. Let
$\ell_i$ be the lengths of the Jordan blocks of $N$ on $V^I$. A map
between two blocks that commutes with their nilpotent operators is
determined by the image of a cyclic generator. That image must be
annihilated by the power of the target operator given by the length of
the source block, so the space of maps has dimension
$\min(\ell_i,\ell_j)$. Summing over ordered pairs gives
\[
 \sum_{i,j}\min(\ell_i,\ell_j)
   =\sum_{a\ge1}\#\{i:\ell_i\ge a\}^2\ge(n-k)^2.
\]
The last bound is the $a=1$ term, since the number of blocks is
$\dim(\ker N)^I$. If $k>0$, either a block has length at least two and
contributes to the $a=2$ term, or the nontrivial inertia part is nonzero
and its identity supplies one more commuting endomorphism, independent
of those on $V^I$. In either case $\ker(\operatorname{ad}N)^I$, where
$\operatorname{ad}N(T)=NT-TN$, has dimension at least $(n-k)^2+1$.
The preceding codimension inequality applies. If $k=0$, both inertia
and monodromy are trivial, so the codimension vanishes. Removing the
scalar line changes neither of the codimensions, since it is fixed by
inertia and killed by $\operatorname{ad}N$. We conclude that
$\Nm\mathfrak q_{\pi\times\tpi}\le(\Nm\mathfrak q_\pi)^{2n-2}$.
The conductor formula also shows that the standard exponent is zero
precisely when inertia is trivial and $N=0$, which is the unramified
case under the local Langlands correspondence.

At an infinite place, the $n$ restricted weights on $\C^\times$ have
characters $|z|_\C^{t_i}(z/|z|)^{k_i}$ with $k_i\in\Z$ and
$|\Re t_i|\le\tfrac12$, with no restriction on the imaginary parts.
At a complex place each weight contributes
$\Gamma_\C(s+t_i+|k_i|/2)$. At a real place a one-dimensional constituent
has $k_i=0$ and contributes $\GR(s+t_i+\delta_i)$ with
$\delta_i\in\{0,1\}$. A real two-dimensional constituent
\cite[\S3.3.1]{Tate} has restricted weights $(t_i,k_i),(t_i,-k_i)$ with
$k_i\ne0$ and contributes $\Gamma_\C(s+t_i+|k_i|/2)$. After splitting
the complex gamma factors, we can thus assign one real shift to each
restricted weight at a real place and two to each weight at a complex
place.

Put $A(t,k)\coloneqq3+|t|+|k|$. For a shift
$\theta=t+|k|/2+\delta$ with $|\Re t|\le1$ and $0\le\delta\le1$,
comparison of imaginary parts gives $|t|\le1+|\theta|$, and comparison
of real parts gives $|k|\le2(1+|\theta|)$. These bounds and the triangle
inequality give
\[
 \tfrac13 A(t,k)\le 3+|\theta|\le\tfrac43 A(t,k).
\]
This comparison applies to the standard parameter and the full tensor
parameter. The tensor weights are the differences
$(t_i-t_j,k_i-k_j)$. The diagonal comparison factors are $A(0,0)=3$,
and for $i\ne j$ the triangle inequality gives
\[
 A(t_i-t_j,k_i-k_j)\le A(t_i,k_i)A(t_j,k_j).
\]
Each index occurs $n-1$ times in each position among the off-diagonal
pairs. At a complex place both comparison products are squared, so the
same exponent $2n-2$ applies. The archimedean product for the full
tensor parameter is therefore bounded by the standard product to the
power $2n-2$, with an effective constant depending only on $n$ and
$[F:\Q]$. Removing the scalar divides that product by $3$ at a real
place and by $12$ at a complex place. Finally,
$n(2n-2)-(n^2-1)=(n-1)^2\ge0$ gives the requisite bound for the
discriminant factor. This proves \eqref{cond}.
\end{proof}

\subsection{The local logarithmic coefficients}
We express the logarithmic coefficients of each primitive self-pair
factor as sums of squares, including at ramified primes. At a finite
place $v$, define the adjoint coefficients by the formal identity in
$z=q_v^{-s}$
\[
 L(s,\pi_v,\Ad)=\sum_{j\ge0}a_{v,j}z^j
   =\exp\Bigl(\sum_{k\ge1}h_{v,k}z^k\Bigr).
\]
These formal definitions do not require $z$ to lie in a disk of
convergence. Triangularizing a matrix $T$ gives
$-\log\det(1-zT)=\sum_{k\ge1}\tr(T^k)z^k/k$. Let $S_v$ denote the
diagonal matrix of Satake parameters at an unramified place. We will
show that
\begin{equation}\label{logpos}
 h_{v,k}\in\R,\qquad h_{v,k}\ge-1/k,\qquad
 h_{v,k}=\frac{|\tr(S_v^k)|^2-1}{k}
     \quad(v\text{ unramified for }\pi).
\end{equation}
At an unramified place, unitarity identifies the multiset of inverse
Satake eigenvalues with the conjugate multiset. Taking the logarithm
of the tensor Euler factor thus gives $|\tr(S_v^k)|^2/k$, and removing
the scalar subtracts $1/k$. This gives all of \eqref{logpos} at such a
place.

At a ramified place, we compute the trace on the inertia invariants of
the tensor monodromy kernel. For nonnegativity of the primitive
self-pair logarithm, see also \cite[Lemma~3.1]{HT}. Write the parameter
of $\pi_v$ as $\bigoplus_i r_i\otimes\mathrm{Sp}(\ell_i)$, where $r_i$
is a Weil representation and $\mathrm{Sp}(\ell)$ is the centered
special representation of dimension $\ell$. This representation has
one monodromy block and geometric Frobenius eigenvalue
$q_v^{-(\ell-1)/2}$ on its monodromy kernel. We write $\mathrm{Fr}$ for
geometric Frobenius, so $|\mathrm{Fr}|=q_v^{-1}$. Each $r_i$ is a
bounded Weil representation times a real norm twist. The dual of the
bounded representation is its conjugate, and the centered special
representation is real and self-dual. The symmetry of the unitary
Langlands data \cite[\S 3, (3.1)]{MS} says that negating the real
inducing exponents while leaving the unitary blocks unchanged preserves
the multiset of inducing data. It follows that the dual of the whole
parameter is isomorphic to its conjugate. This identification is on
the direct sum and need not hold for each shifted constituent.

In the tensor product of special representations of dimensions
$\ell_i$ and $\ell_{i'}$, the Clebsch--Gordan formula gives one block of
each dimension $\ell_i+\ell_{i'}-2j+1$ for
$1\le j\le\min(\ell_i,\ell_{i'})$. Indeed, multiplying the weight sums
$x^{\ell-1}+x^{\ell-3}+\dots+x^{1-\ell}$ and regrouping gives the
characters of those dimensions, and complete reducibility for
$\mathrm{SL}_2$ yields the decomposition. The monodromy kernel of the
$j$th block contributes the multiplier
$q_v^{-k((\ell_i+\ell_{i'})/2-j)}$ to the trace of $\mathrm{Fr}^k$.

The inertia average with Haar mass one projects the full tensor
monodromy kernel onto its inertia invariants. This projection commutes
with $\mathrm{Fr}$ because $\mathrm{Fr}$ normalizes $I$. The determinant
formula identifies the trace of $\mathrm{Fr}^k$ on these invariants
with $1+kh_{v,k}$, where the $1$ represents the scalar line. We can
therefore compute that trace by averaging the trace of
$\mathrm{Fr}^kh$ on the full monodromy kernel over $h\in I$. The block
decomposition gives
\[
 1+kh_{v,k}=
 \sum_{j\ge1}\int_I
 \Bigl|\sum_{\ell_i\ge j}q_v^{-k(\ell_i-j)/2}
                  \tr r_i(\mathrm{Fr}^k h)\Bigr|^2\,dh.
\]
In fact, the $(i,i')$ term in the square contains
$\tr r_i(\mathrm{Fr}^k h)$ times the conjugate trace for $i'$, since the
same element $h$ acts in both tensor factors. The product of the two
powers of $q_v$ is exactly the multiplier for the $j$th block. This
proves \eqref{logpos} also at ramified places. In particular, the
logarithm of $L(s,\pi_v\times\tpi_v)$ has nonnegative coefficients, and
formal exponentiation gives the same conclusion for the Euler factor
itself.

\subsection{Absolute convergence and a bound to the right of one}
We bound the absolute sum of the primitive adjoint coefficients by first
estimating the Rankin--Selberg self-pair on the real axis. Apply the
opposite imaginary determinant twists of Section~\ref{sec:divisibility}
so the cuspidal pair satisfies the central-character convention of
\cite{PT}, with every local pair factor unchanged. By
\cite[\S3.2, Lemma~3.2]{PT}, the sum up to norm $Y\ge3$ of the nonnegative
self-pair coefficients weighted by $(\Nm\fa)^{-1}$ is
$O_\epsilon(\cc_\pi^\epsilon\log Y)$ with the conductor of the
normalized representation in this estimate. For any $a>0$, partial
summation against $y^{-a}$ shows that the sum with the additional
weight $(\Nm\fa)^{-a}$ converges: the boundary term tends to zero and
$\int_1^\infty\log(2y)y^{-1-a}\,dy<\infty$. Thus the self-pair series
converges absolutely on $\Re s>1$. Expansion of the finite Euler
products with their nonnegative coefficients then gives absolute
convergence of the full primitive product there.

The convolution of the self-pair coefficients with the ideal
M\"obius function also converges absolutely on $\Re s>1$, since the
latter function is bounded by one in modulus. Grouping the resulting
series by norms gives
\[
 L(s,\pi,\Ad)=\sum_{r\ge1}c(r)r^{-s},\qquad
 c(r)=\sum_{\Nm\fa=r}\prod_{v\nmid\infty}a_{v,\ord_v(\fa)},
\]
with $c(1)=1$. For every $a,\delta>0$ we have
\begin{equation}\label{right}
 \sum_{r\ge1}|c(r)|r^{-1-a}
 \le\zeta_F(1+a)L(1+a,\pi\times\tpi)\ll_{a,\delta}\cc_\pi^\delta.
\end{equation}
The first inequality is the triangle inequality for this convolution,
using the nonnegative self-pair coefficients. The Euler product gives
$\zeta_F(1+a)\le\zeta(1+a)^{[F:\Q]}$. We prove the second inequality
with an effective constant, by a direct argument related to
\cite[Lemma~3.2]{PT}. By positivity it suffices to take $0<a<1$.

The analytic conductor of the self-pair is obtained by restoring the
scalar factors. If $r_1$ and $r_2$ count the real and complex places,
respectively, then
\[
 \cc_{\pi\times\tpi}=3^{r_1}12^{r_2}|\Delta_F|\cc_{\Ad\pi}
    \ll \cc_\pi^{2n-2+1/n}.
\]
The scalar adds the weight $3$ at a real place and the weights $3$ and
$4$ at a complex place. The inequality follows from \eqref{cond} and
$|\Delta_F|^n\le\cc_\pi$. At a complex place our convention is comparable
to the weight $3+|z|^2$ for $\Gamma_\C(s+z)$, because
$(3+|z|)(3+|z+1|)\asymp3+|z|^2$.

We first obtain a polynomial conductor bound on the strip
$-1\le\Re s\le2$. Each local inverse root of $L(s,\pi\times\tpi)$ has
modulus at most $q_v^{1-2/(n^2+1)}$, and each real-gamma shift has real
part at least $2/(n^2+1)-1$. The bound for the inverse roots includes
the ramified factors by \cite[Proposition~3.3]{MS} and
\cite[\S3.1, (3.5)--(3.7)]{PT}. There are at most $n^2$ roots per place,
so the Euler product gives
\[
 |L(2+it,\pi\times\tpi)|\le\zeta(1+2/(n^2+1))^{n^2[F:\Q]}.
\]
The reflected finite series at $1-s$ on $\Re s=-1$ has the same bound.
In the functional equation the dual shifts are the conjugates of the
original shifts, with multiplicity, because the contragredient of a
unitary representation is its complex conjugate. Conjugating the
numerator in the gamma ratio thus gives the following estimate, for
each self-pair shift $\theta$:
\[
 \Bigl|\frac{\GR(2+\theta+it)}{\GR(-1+\theta+it)}\Bigr|
        \ll_n(3+|\theta|+|t|)^{3/2}.
\]
Indeed, with $z=\theta+it$ we have $\Re z\ge-1+2/(n^2+1)$, so for large
$|z|$ the arguments $(z+2)/2$ and $(z-1)/2$ of the ordinary gamma
functions lie in a fixed sector away from the negative real axis.
Sectorial Stirling \cite[\S5.11(ii)]{DLMF} for these fixed translates
gives the power $3/2$. In the bounded range the gamma integral bounds
the numerator, whose argument has real part bounded away from zero.
The canonical product for $1/\Gamma$ bounds the reciprocal denominator
effectively, including at its zeros. The conductor number contributes
$(|\Delta_F|q_{\Ad\pi})^{3/2}$, and hence
\[
 |L(-1+it,\pi\times\tpi)|
   \ll\cc_{\pi\times\tpi}^{3/2}(3+|t|)^{3n^2[F:\Q]/2}.
\]

The primitive Rankin--Selberg theorem
\cite[\S3.2, (3.8) and the following sentence]{PT} gives at most simple
poles at $0$ and $1$ for the unregularized completion and entireness of order at most
one for the pole-removed completion. For this input we may normalize
the central character on the diagonal positive reals by an imaginary
determinant twist. It cancels with its dual twist in the pair, so the
pair factors are unchanged and the conductor bound still uses the
original $\cc_\pi$. The reciprocal archimedean product is entire of
order at most one and vanishes at $0$ because it contains $1/\GR(s)$.
Multiplying by this reciprocal therefore cancels the possible pole
at $0$, and $(s-1)L(s,\pi\times\tpi)$ is entire of finite order. Divide
it by $(s+3)^{2n^2[F:\Q]+3}$, which is zero-free throughout the strip.
The power of $s+3$ bounds the height factors, including the factor
$|s-1|$, on both edges. Phragm\'en--Lindel\"of bounds the quotient on
the whole strip by $O(\cc_{\pi\times\tpi}^{3/2})$. At $s=1+a/2$, dividing
back by $s-1$ contributes $2/a$, and the factor involving $s+3$ is
bounded in terms of $n$ and $[F:\Q]$. We obtain the effective estimate
\[
 0\le\log L(1+a/2,\pi\times\tpi)\ll_a1+\log\cc_\pi.
\]
The lower bound follows from \eqref{logpos} with the scalar restored.

Positivity of the logarithmic coefficients improves this estimate at
$1+a$. For real $s>1$ we have
\[
 \begin{gathered}
 \log L(s,\pi\times\tpi)=\sum_{v\nmid\infty}\sum_{k\ge1}
       (h_{v,k}+1/k)q_v^{-ks},\\
 0\le h_{v,k}+1/k\le n^2q_v^{k(1-2/(n^2+1))}/k.
 \end{gathered}
\]
The upper bound is the trace bound for at most $n^2$ inverse roots.
The same bound gives convergence of the local logarithm series on the
real axis for $s>1$. Taking logarithms of finite partial Euler
products and passing to the limit gives the displayed identity:
the primitive self-pair product converges there and the local
logarithmic terms are nonnegative.

Let $Y\coloneqq2+\log\cc_\pi$. At $s=1+a$, a term with $q_v^k\le Y$ is
at most $n^2(q_v^k)^{-a}$. A rational prime power $p^j$ occurs at most
$[F:\Q]$ times as $q_v^k$, because each place above $p$ determines at most
one such $k$. The contribution of these terms is at most
$n^2[F:\Q]\sum_{2\le m\le Y}m^{-a}\ll_a Y^{1-a}$. For $q_v^k>Y$ we
factor off $(q_v^k)^{-a/2}\le Y^{-a/2}$ and bound the sum of the
remaining nonnegative terms by the full logarithm at $1+a/2$. Thus
\[
 \log L(1+a,\pi\times\tpi)
 \ll_a Y^{1-a}+Y^{-a/2}\log L(1+a/2,\pi\times\tpi)
 \ll_a Y^{1-a/2}.
\]
If $C$ is the effective constant in the last bound, then
$CY^{1-a/2}\le\delta Y$ for $Y\ge(C/\delta)^{2/a}$. Below this threshold
the logarithm is bounded effectively in terms of $a$, $\delta$, $n$,
and $[F:\Q]$. Since $e^{\delta Y}=e^{2\delta}\cc_\pi^\delta$,
exponentiating proves \eqref{right}.

\subsection{Functional equation and strip estimate}
We use the primitive adjoint functional equation to transfer the
coefficient bound to the left edge of the interpolation strip. On
trace-zero endomorphisms the trace form $(X,Y)\mapsto\tr(XY)$ is
nondegenerate, since on the full endomorphism space it is nondegenerate
and the scalar line is its nondegenerate orthogonal complement to the
trace-zero space. The form is invariant under conjugation and satisfies
\[
 \tr([N,X]Y)+\tr(X[N,Y])=0
\]
for the monodromy operator $N$. These identities give self-duality of
the adjoint parameter, including its monodromy. By unitarity the
contragredient is the conjugate of the whole local representation.
At infinity conjugation sends $(t,k)$ to $(\overline t,-k)$, with parity
unchanged in the one-dimensional real case. The dual adjoint shifts
are therefore the $\overline{\mu_j}$ with multiplicity. By self-duality
and the reality of the finite coefficients in \eqref{logpos}, the
reflected dual finite factor is $\overline{L(1-\bar s,\pi,\Ad)}$.

Divide the conductor-weighted self-pair equation, whose conductor
number is $|\Delta_F|q_{\Ad\pi}$, by the Dedekind zeta equation
\cite[Main Theorem~4.4.1 and \S4.5]{TateThesis}, whose conductor number
is $|\Delta_F|$ and whose sign is $+1$. The pole-removal factors cancel,
yielding the meromorphic identity
\begin{equation}\label{fe}
 \begin{aligned}
 \mathcal G(s)L(s,\pi,\Ad)&=\epsilon_{\Ad\pi}
                         \overline{L(1-\bar s,\pi,\Ad)},\\
 \mathcal G(s)&=q_{\Ad\pi}^{s-1/2}
       \prod_{j=1}^{(n^2-1)[F:\Q]}
       \frac{\GR(s+\mu_j)}{\GR(1-s+\overline{\mu_j})}.
 \end{aligned}
\end{equation}
Here $|\epsilon_{\Ad\pi}|=1$. On $\Re s<0$ the Dirichlet expansion of
the right side is absolutely convergent by \eqref{right}, and its
constant coefficient is $\epsilon_{\Ad\pi}$ because $c(1)=1$.

For $0<a<\tfrac1{12}$ and $\eta>0$, we claim that throughout
$-a\le\sigma\le1+a$,
\begin{equation}\label{convex}
 |L(\sigma+it,\pi,\Ad)|\ll_{a,\eta}
 \cc_\pi^\eta\cc_{\Ad\pi}^{(1+a-\sigma)/2}
 (3+|t|)^{2(n^2-1)[F:\Q]+2}.
\end{equation}
The right edge follows from \eqref{right}. On the left edge, the
numerator argument of each gamma ratio in $1/\mathcal G$ has real part
$1+a+\Re\mu_j\ge a$. After conjugating this argument when taking the
modulus, the two arguments of $\GR$ differ by $1+2a$. For
$|\mu_j+it|\ge4$, Stirling's formula in a fixed sector away from the
negative real axis bounds the ratio of moduli by
$O_a((3+|\mu_j|+|t|)^{1/2+a})$. For bounded $|\mu_j+it|$, the numerator
is uniformly bounded since its argument has real part at least $a$,
and the reciprocal denominator is bounded by continuity of $1/\GR$ on
a compact set. With the conductor number in \eqref{fe} and the bound
\eqref{right} at the reflected point, the left edge is therefore
\[
 |L(-a+it,\pi,\Ad)|\ll_{a,\eta}
 \cc_\pi^\eta\cc_{\Ad\pi}^{1/2+a}
 (3+|t|)^{(n^2-1)[F:\Q](1/2+a)}.
\]
The entireness and finite order established at the start of the section
allow us to apply Phragm\'en--Lindel\"of to
\[
 \frac{L(s,\pi,\Ad)\cc_{\Ad\pi}^{(s-1-a)/2}}
      {(s+3)^{2(n^2-1)[F:\Q]+2}}.
\]
The conductor multiplier cancels the factor $\cc_{\Ad\pi}^{1/2+a}$ on
the left edge and has modulus one on the right edge. On both edges
the denominator absorbs the height powers, so the quotient is
$O_{a,\eta}(\cc_\pi^\eta)$ throughout the strip. Solving for the original
function gives \eqref{convex}. The argument uses neither a lower bound
for a residue nor a zero-free region.

\section{A lower bound for sums of absolute coefficients}\label{frequency}

We use the functional equation to bound the mass of the absolute
Dirichlet coefficients of $L(s,\pi,\Ad)$ on a fixed proportion of the
range up to $X$. The argument uses an integral whose dual expansion is
dominated by its first term. In the original expansion, the phase of
the gamma quotient confines the significant terms to the desired range.

\begin{lemma}\label{lowerlem}
There is an effective constant $0<c_\star<\frac12$ with the following
property. For every $\eta>0$ there is a sufficiently large effective
constant $C_{\eta,n,[F:\Q]}$ such that, whenever
$X\ge C_{\eta,n,[F:\Q]}\cc_{\Ad\pi}\cc_\pi^\eta$, one has
\begin{equation}\label{lower}
 \sum_{c_\star X\le r\le X/2}|c(r)|
 \gg_\eta X^{1/2}(X/\cc_{\Ad\pi})^{1/(2(n^2-1)[F:\Q])}.
\end{equation}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lowerlem}]
We choose the height $T$ so that the conductor at that height is
comparable to $X$ and every archimedean shift is separated in size from
$T$. For $U\ge0$, set
\[
 \mathcal R(U)\coloneqq q_{\Ad\pi}
   \prod_{j=1}^{(n^2-1)[F:\Q]}(3+|\mu_j|+U).
\]
Let $K_\star>1$ be a constant to be fixed after the gamma estimates.
The function $\mathcal R$ is continuous and strictly increasing from
$\mathcal R(0)=\cc_{\Ad\pi}$ to infinity. Thus if
$X>K_\star\cc_{\Ad\pi}$, there is a unique $U>0$ with
$\mathcal R(U)=X/K_\star$. The inequality
$\mathcal R(U)\le\cc_{\Ad\pi}(1+U)^{(n^2-1)[F:\Q]}$ gives
\[
 U\ge (X/(K_\star\cc_{\Ad\pi}))^{1/((n^2-1)[F:\Q])}-1
   \gg (X/\cc_{\Ad\pi})^{1/((n^2-1)[F:\Q])},
\]
where the last bound holds once $X/\cc_{\Ad\pi}$ exceeds
$2^{(n^2-1)[F:\Q]}K_\star$.

Set $J\coloneqq120(n^2-1)[F:\Q]+4$. For the $(n^2-1)[F:\Q]+1$
candidate heights $T=(2J^2)^jU$, $0\le j\le(n^2-1)[F:\Q]$, the
intervals $[T/J,JT]$ are disjoint. In fact, the left endpoint for the
next candidate is twice the right endpoint for the preceding one.
There are only $(n^2-1)[F:\Q]$ shifts, counted with multiplicity, so we
may choose a $T$ for which this interval contains no $|\mu_i|$.
Each factor of $\mathcal R(T)$ lies between its value at $U$ and
$(T/U)$ times that value. Consequently,
\begin{equation}\label{Rrange}
\begin{aligned}
 \frac{X}{K_\star}&\le \mathcal R(T)
       \le (2J^2)^{((n^2-1)[F:\Q])^2}\frac{X}{K_\star},\qquad T\ge U,\\
 U&\gg (X/\cc_{\Ad\pi})^{1/((n^2-1)[F:\Q])}
       \gg \cc_\pi^{\eta/((n^2-1)[F:\Q])}.
\end{aligned}
\end{equation}
We may require $U$ to exceed any fixed constant depending on $n$ and
$[F:\Q]$ by increasing the lower cutoff for $X/\cc_{\Ad\pi}$. In
particular, take $U>2J$. We call a shift small if $|\mu_i|<T/J$ and
large if $|\mu_i|>JT$. By the choice of $T$ every shift is in one of
these two classes, and by Section~\ref{conductors} at least one shift
has modulus at most one and is therefore small.

\subsection*{The gamma phase}
We estimate the modulus and phase of the gamma quotient on a rectangle
about the chosen height. Fix $a\coloneqq\frac1{20}$ and, for
$-a\le\sigma\le1+a$ and $T/2\le t\le3T$, put
$z_j\coloneqq\mu_j+it$. For a small shift we have $|z_j|\ge T/2-T/J$,
and for a large shift we have $|z_j|\ge |\mu_j|-3T$. Together with the
triangle inequality these bounds give $|z_j|\asymp3+|\mu_j|+T$.
Since $\Re z_j\ge-1$, the $z_j$, their bounded real translates, and
their conjugates lie in a fixed sector away from the negative real
axis for sufficiently large $T$. In particular $\mathcal G$ has
neither zeros nor poles in the rectangle. For each $\sigma$ write
$\mathcal G(\sigma+it)=g_\sigma(t)\exp(i\phi_\sigma(t))$, with
$g_\sigma>0$ and with a continuously differentiable choice of argument.

On this sector let $\mathcal L(z)\coloneqq\log\GR(z)$. Stirling's
formula and its differentiated forms give
\[
\begin{aligned}
 \mathcal L'(z)&=\tfrac12\log(z/(2\pi))+O(|z|^{-1}),\\
 \mathcal L''(z)&=\frac1{2z}+O(|z|^{-2}),\qquad
 \mathcal L^{(k)}(z)\ll_k |z|^{1-k}\quad(k\ge2).
\end{aligned}
\]
For explicit control of the errors, the remainder after
$(w-\frac12)\log w-w+\frac12\log(2\pi)$ in Stirling's formula for
$\log\Gamma(w)$ is at most $\sec^2(\arg(w)/2)/(12|w|)$ in modulus
for $|\arg w|<\pi$ \cite[(5.11.1) and \S5.11(ii)]{DLMF}, with the sum
in that expansion taken to be empty. For $T\ge20$ we have
$|\arg w|\le2\pi/3$ at $w=(z_j+b)/2$ for $-a\le b\le1+a$ and
likewise at the conjugate arguments. On the disk of radius $|w|/8$
about such a point the argument has modulus at most $5\pi/6$ and the
modulus of the variable is at least $7|w|/8$. Applying Cauchy's
formula on these disks bounds the differentiated remainders with
effective constants at each fixed order. This also makes the
$O(T^{-2})$ error in \eqref{gphase} uniform over both the small and the
large shifts.

The identity $\GR(\bar z)=\overline{\GR(z)}$ shows that the $j$th
gamma ratio contributes
$\Re(\mathcal L(z_j+\sigma)-\mathcal L(z_j+1-\sigma))$ to
$\log g_\sigma(t)$. Integration of $\mathcal L'$ between the two
real translates gives
$(\sigma-\frac12)\log(|z_j|/(2\pi))+O(|z_j|^{-1})$.
After $k\ge1$ derivatives in $t$, the integral of
$i^k\mathcal L^{(k+1)}$ is $O_k(T^{-k})$. Including the conductor
factor and exponentiating, we obtain
\begin{equation}\label{gamplitude}
 g_\sigma(t)\asymp \mathcal R(T)^{\sigma-1/2},\qquad
 |g_\sigma^{(k)}(t)|\ll_k \mathcal R(T)^{\sigma-1/2}T^{-k}.
\end{equation}
For the derivative bound, each differentiated term is the amplitude
times a product of logarithmic derivatives of total order $k$.

The argument of the $j$th ratio is the sum of the imaginary parts of
$\mathcal L(z_j+\sigma)$ and $\mathcal L(z_j+1-\sigma)$, up to an
additive multiple of $2\pi$, because the denominator is conjugated.
Differentiating in $t$, including the contribution of the conductor,
gives
\begin{align}
 \phi_\sigma'(t)
  &=\log q_{\Ad\pi}+\sum_j\Re\bigl(\mathcal L'(z_j+\sigma)
                              +\mathcal L'(z_j+1-\sigma)\bigr)\notag\\
  &=\log \mathcal R(T)+O(1),\notag\\
 \phi_\sigma''(t)
  &=\sum_j\frac{t+\Im\mu_j}{|z_j|^2}+O(T^{-2}),\qquad
   |\phi_\sigma^{(k)}(t)|\ll_k T^{1-k}\quad(k\ge2).
 \label{gphase}
\end{align}
In the second derivative, the main term from each pair of translates
is $-\Im(1/z_j)$, since replacing either translate by $z_j$ in the
reciprocal changes it by $O(|z_j|^{-2})$.

The small shifts give a uniform lower bound for the second derivative.
In the main sum in \eqref{gphase}, each small shift contributes at
least
\[
 \frac{\frac12-\frac1J}{(3+\frac1J)^2T}>\frac1{30T}.
\]
Each large shift contributes at worst $-1/((J-3)T)$, since
$|t+\Im\mu_j|\le|z_j|$ and $|z_j|\ge |\mu_j|-3T$. The total
possible negative contribution is therefore bounded in modulus by
$(n^2-1)[F:\Q]/((J-3)T)<1/(120T)$. For sufficiently large $T$ the
remainder in the second derivative is at most $1/(120T)$ in modulus.
As there is at least one small shift, we obtain
\begin{equation}\label{curvature}
 \frac1{60T}\le\phi_\sigma''(t)\ll T^{-1}.
\end{equation}

All these estimates apply to every such separated $T$ sufficiently
large in terms of $n$ and $[F:\Q]$. Let $C_\star\ge0$ be an effective
bound for the error in $\phi_\sigma'(t)=\log\mathcal R(T)+O(1)$ in
\eqref{gphase}. It depends only on $n$ and $[F:\Q]$, not on $K_\star$
or $\eta$. We now fix
\[
\begin{aligned}
 c_1&\coloneqq\exp(-C_\star-1), &
 c_2&\coloneqq\exp(C_\star+1),\\
 K_\star&\coloneqq4c_2(2J^2)^{((n^2-1)[F:\Q])^2}, &
 c_\star&\coloneqq c_1/K_\star .
\end{aligned}
\]
With this $K_\star$, choose $U$ from $\mathcal R(U)=X/K_\star$ and
choose $T=(2J^2)^jU$ by the disjoint-interval argument. Then
$0<c_\star<1/2$, and \eqref{Rrange} gives
\[
 c_1\mathcal R(T)\ge c_\star X,\qquad
 c_2\mathcal R(T)\le X/4<X/2.
\]
We keep these constants fixed and impose the remaining lower cutoffs
on $U$ and $T$ by enlarging $C_{\eta,n,[F:\Q]}$ for each $\eta>0$.

\subsection*{Evaluation on the dual line}
We choose an entire weight whose integral on the dual line is
essentially unchanged by truncation and whose Fourier transform is
small at every frequency $\log r$ with $r\ge2$.
Take a nonnegative $w\in C_c^\infty((1,2))$ of integral one, namely
the normalization of
\[
 \exp\bigl(-1/((u-\tfrac54)(\tfrac74-u))\bigr)
 \qquad (\tfrac54<u<\tfrac74),
\]
extended by zero. The unnormalized integral is at least $e^{-64}/4$
by restriction to $[11/8,13/8]$. In the interior of the support, put
$p=(u-5/4)(7/4-u)$. The derivatives there are sums of bounded
polynomials in $u$ times $p^{-m}e^{-1/p}$. The inequality
$p^{-m}e^{-1/p}\le(m+1)!p$ gives effective bounds for the derivatives
and shows that they all vanish at the endpoints after extension.
Define
\[
 \Xi(s)\coloneqq\frac1{\sqrt\pi}\int_{\R}w(u/T)\exp((s-iu)^2)\,du.
\]
Compactness of the $u$-support makes $\Xi$ entire. At $s=\sigma+it$
the derivative $\partial_t$ acts on the kernel as $-\partial_u$.
Integration by parts moves $k$ derivatives onto $w(u/T)$ without
boundary terms. The kernel has modulus $e^{\sigma^2}e^{-(t-u)^2}$,
so the convolution estimates, uniform for $-a\le\sigma\le1+a$, are
\[
 \|\partial_t^k\Xi(\sigma+i\cdot)\|_\infty\ll_k T^{-k},\qquad
 \|\partial_t^k\Xi(\sigma+i\cdot)\|_1\ll_k T^{1-k}.
\]
For $t\le T/2$ or $t\ge3T$ and $T\le u\le2T$, we have
$(t-u)^2\ge(T^2+t^2)/10$. Using half of the Gaussian exponent for
this bound and retaining the other half in the convolution gives
$O_k(T^{-k}e^{-c'(T^2+t^2)})$ there, including at the two endpoints,
with an effective absolute $c'>0$. Finally,
$\int_{\R}e^{(\sigma+iv)^2}\,dv=\sqrt\pi$, by translating the contour
of the real Gaussian. Fubini's theorem and $\int w(u/T)\,du=T$
therefore give $\int_{\R}\Xi(\sigma+it)\,dt=T$.

Consider the integral
\[
 I\coloneqq\frac1{2\pi i}\int_{-a+iT/2}^{-a+3iT}
                  \mathcal G(s)L(s,\pi,\Ad)\Xi(s)\,ds.
\]
By \eqref{fe} and the absolute convergence in \eqref{right}, we may
expand the integrand using the dual Dirichlet series. Its $r=1$ term
contributes $\epsilon_{\Ad\pi}T/(2\pi)+O(e^{-c'T^2})$, decreasing
$c'$ if necessary. For each $r\ge2$, extend the integral of
$\Xi(-a+it)\exp(it\log r)$ to the whole line. The tails give an
error $O(e^{-c'T^2})$ uniformly in $r$. After $J_1$ integrations by
parts on the whole line, the integral is
$O_{J_1}(T^{1-J_1}(\log r)^{-J_1})$, since the $L^1$ norm of the
$J_1$th derivative of the weight is $O_{J_1}(T^{1-J_1})$.
By $\log r\ge\log2$ and \eqref{right} with $\delta=1$, the errors sum to
\[
 O_{J_1}\bigl(\cc_\pi(T^{1-J_1}+e^{-c'T^2})\bigr).
\]
Since $\cc_\pi\ll_\eta T^{(n^2-1)[F:\Q]/\eta}$ by \eqref{Rrange},
we may take $J_1>2+(n^2-1)[F:\Q]/\eta$. For all sufficiently large
$T$ the error is then at most $T/(4\pi)$, so $|I|\ge T/(4\pi)$.

\subsection*{Evaluation on the original line}
We move the finite segment defining $I$ to $\sigma=1+a$ and use
the phase estimates to bound the resulting Dirichlet integrals.
The integrand is holomorphic in the rectangle because $L(s,\pi,\Ad)$
and $\Xi(s)$ are entire and the gamma arguments are separated from
the poles. On the horizontal edges, \eqref{convex} with auxiliary
exponent $1$ and \eqref{gamplitude} give
\[
 |\mathcal G(s)L(s,\pi,\Ad)|
 \ll \cc_\pi\mathcal R(T)^{(\sigma+a)/2}T^{2(n^2-1)[F:\Q]+2}
 \ll \cc_\pi\mathcal R(T)^{1/2+a}T^{2(n^2-1)[F:\Q]+2}.
\]
Here $\cc_{\Ad\pi}\le\mathcal R(T)$ and $-a\le\sigma\le1+a$,
so the conductor exponent in \eqref{convex} is nonnegative.
For $T\ge1$, we have $\mathcal R(T)\ge1$ and $1/2+a<1$. Hence,
using $\mathcal R(T)\le\cc_{\Ad\pi}(1+T)^{(n^2-1)[F:\Q]}$,
the conductor comparison \eqref{cond}, and the bound for $\cc_\pi$
from \eqref{Rrange}, we find
\[
 \cc_\pi\mathcal R(T)^{1/2+a}
 \ll_\eta T^{(n^2-1)[F:\Q](1+(2n-1)/\eta)}.
\]
The Gaussian tail of $\Xi$ at each horizontal edge thus bounds the
two horizontal integrals by an effective fixed power of $T$ times
$e^{-c'T^2}$. For $T$ above an effective minimum their sum in modulus
is at most $T/(8\pi)$. The integral on the right edge consequently
has modulus at least $T/(8\pi)$.

We expand $L(s,\pi,\Ad)$ on the right edge by \eqref{right}. The
term with index $r$ is the factor $c(r)r^{-1-a}/(2\pi)$ times
\[
 \int_{T/2}^{3T}g_{1+a}(t)\Xi(1+a+it)\exp(i\Phi_r(t))\,dt,
 \qquad \Phi_r(t)\coloneqq\phi_{1+a}(t)-t\log r.
\]
If $r\notin[c_1\mathcal R(T),c_2\mathcal R(T)]$, the choice of
$c_1,c_2$ gives $|\Phi_r'|\ge1$ throughout the interval. The $k$th
derivative of $1/\Phi_r'$ is $O_k(T^{-k})$. Indeed, differentiating
$\Phi_r'(1/\Phi_r')=1$ expresses this derivative in terms of lower
derivatives of the reciprocal and derivatives of $\Phi_r'$ of
positive order, which are bounded by \eqref{gphase}.
One integration by parts replaces an amplitude $\beta_1$ by
$-(\beta_1/(i\Phi_r'))'$, leaving the corresponding endpoint terms.
After $J_1$ steps, the amplitude is
$O_{J_1}(\mathcal R(T)^{1/2+a}T^{-J_1})$ by the derivative bounds for
$\Xi$ and \eqref{gamplitude}. The endpoint terms are exponentially
small times $O_{J_1}(\mathcal R(T)^{1/2+a})$, because every derivative
of $\Xi$ has the Gaussian bound at the endpoints. Integrating over
an interval of length $O(T)$ and summing the resulting bounds by
\eqref{right} with $\delta=1$ gives
\[
 O_{J_1}\bigl(\cc_\pi\mathcal R(T)^{1/2+a}
                    (T^{1-J_1}+e^{-c'T^2})\bigr).
\]

One integer $J_1>2+(n^2-1)[F:\Q](1+(2n-1)/\eta)$ meets both
requirements on the order of integration by parts. For any integer
$m\ge1$, the inequality
$e^{-c'T^2}\le m!(c')^{-m}T^{-2m}$ follows from the exponential
series. Choosing $m$ large enough to dominate the polynomial factors
in the three error estimates makes the cutoffs effective. Thus, for
all $T$ above a single effective minimum depending only on
$\eta,n,[F:\Q]$, the dual-line error is at most $T/(4\pi)$, the
horizontal error is at most $T/(8\pi)$, and the contribution on the
right line from outside $[c_1\mathcal R(T),c_2\mathcal R(T)]$ is at
most $T/(16\pi)$.

The curvature bound controls the integrals for the remaining $r$.
By \eqref{curvature}, the set where $|\Phi_r'|\le T^{-1/2}$ is an
interval of length at most $120\sqrt T$. On each of its at most two
complementary intervals, an integration by parts with amplitude one
bounds the integral of $\exp(i\Phi_r)$ by $O(\sqrt T)$. Indeed,
the boundary terms are at most $2\sqrt T$ in modulus, and
$\int|\Phi_r''|/|\Phi_r'|^2$ is the total variation of $1/\Phi_r'$,
which is at most $2\sqrt T$ by monotonicity. The same bound holds on
every subinterval of $[T/2,3T]$, by intersecting it with the central
interval and the two complementary intervals. Partial integration
against $g_{1+a}\Xi$ now bounds the weighted integral by
$O(\mathcal R(T)^{1/2+a}\sqrt T)$, since the supremum of the weight
plus the integral of the modulus of its derivative is
$O(\mathcal R(T)^{1/2+a})$.

On the remaining range, $r^{-1-a}\ll\mathcal R(T)^{-1-a}$. After
restoring this factor and subtracting the contribution from outside
the range, the lower bound for the right-edge integral gives
\[
 T\ll \sqrt{T/\mathcal R(T)}
          \sum_{c_1\mathcal R(T)\le r\le c_2\mathcal R(T)} |c(r)|.
\]
The sum is therefore $\gg\sqrt{T\mathcal R(T)}$. Since
$\mathcal R(T)\ge X/K_\star$ and
$T\gg(X/\cc_{\Ad\pi})^{1/((n^2-1)[F:\Q])}$, while the summation
interval lies in $[c_\star X,X/2]$, this gives \eqref{lower}.

To meet all lower cutoffs, choose an effective $U_0>2J$ at least
$20$ and at least the minima for the curvature bound and the three
error bounds. With
$C_{\eta,n,[F:\Q]}\ge K_\star(1+U_0)^{(n^2-1)[F:\Q]}$, the
hypothesis on $X$ and $\cc_\pi\ge1$ give
\[
 \cc_{\Ad\pi}(1+U_0)^{(n^2-1)[F:\Q]}
 \le\mathcal R(U)\le\cc_{\Ad\pi}(1+U)^{(n^2-1)[F:\Q]}.
\]
It follows that $T\ge U\ge U_0$. This choice does not change $c_\star$.
\end{proof}

\section{From absolute coefficients to small prime traces}\label{correction}

We bound the sum in \eqref{lower} from above by correcting the local
Euler factors to majorize their absolute coefficients. At an
unramified prime $\fp$, put
$b_\fp\coloneqq\max(1-|\lambda_\pi(\fp)|^2,0)$, so $b_\fp>0$
exactly when $|\lambda_\pi(\fp)|<1$. We bound the unramified linear
terms in the logarithm of the correction using the sum
\[
 \mathcal B(X)\coloneqq
    \sum_{\substack{\Nm\fp\le X\\ \fp\ \text{unramified}}}
           \frac{b_\fp}{(\Nm\fp)^{1/2}},
\]
over unramified prime ideals of all residue degrees.

For formal power series $H_1,H_2$ in one variable write
$H_1\succeq H_2$ if every coefficient of $H_1$ is real and at least
the absolute value of the corresponding coefficient of $H_2$.
If $H_1\succeq H_2$ and $H_3\succeq H_4$, the triangle inequality
for the Cauchy product gives $H_1H_3\succeq H_2H_4$. In particular,
if $H_1\succeq H_2$ and both have zero constant term, then
$\exp(H_1)\succeq\exp(H_2)$ by applying the product rule to each power
and summing with weights $1/j!$. The zero constant terms ensure
that only finitely many powers contribute to any coefficient, so
these rules do not require convergence.

\subsection{The local corrections}
We choose each correction by majorizing the absolute values of the
logarithmic coefficients before exponentiating. Let $\fp$ correspond
to $v$ and set $z=q_v^{-s}$. We seek a series $\mathcal E_v(z)$ with
nonnegative coefficients and constant term one such that
$L(s,\pi_v,\Ad)\mathcal E_v(z)\succeq L(s,\pi_v,\Ad)$ whenever
$q_v\le X$, with both sides viewed as formal power series in $z$.

At a ramified prime take $\mathcal E_v(z)=(1-z)^{-2}$. Multiplication
by this factor adds $2/k$ to the $k$th logarithmic coefficient.
By \eqref{logpos}, the original coefficient $h_{v,k}$ is real and
at least $-1/k$. For any such $h$ we have $h+2/k\ge|h|$, so the
exponentiation rule yields the desired majorization.

At an unramified prime with $q_v\le X$ take
\[
 \mathcal E_v(z)\coloneqq
   \exp\Bigl(2b_\fp z+2\sum_{k\ge2}z^k/k\Bigr).
\]
Here the first logarithmic coefficient is
$h_{v,1}=|\lambda_\pi(\fp)|^2-1$. Adding $2b_\fp$ changes it to
$|h_{v,1}|$. For $k\ge2$ the same inequality as at a ramified
prime gives $h_{v,k}+2/k\ge |h_{v,k}|$, and exponentiation again
gives the majorization. At unramified primes with $q_v>X$ we take
$\mathcal E_v=1$, since their nonconstant terms do not enter the
sums up to $X$.

\subsection{The global correction}
The product of the local corrections is a Dirichlet series with
nonnegative coefficients. Write
\[
 \mathcal E(s)\coloneqq \prod_{v\nmid\infty}\mathcal E_v(q_v^{-s})
               =\sum_{j\ge1}e(j)j^{-s}.
\]
Only finitely many factors are nontrivial. Each converges for
$|z|<1$ and has nonnegative coefficients, so $e(j)\ge0$.
For $0<\delta<\frac1{12}$ we claim that
\begin{equation}\label{Eest}
 \log \mathcal E(\tfrac12+\delta)\le
 2\mathcal B(X)+\delta\log \cc_\pi+O_\delta(1).
\end{equation}
At an unramified prime with $q_v\le X$, the linear term of
$\log\mathcal E_v$ at $z=q_v^{-1/2-\delta}$ is at most
$2b_\fp q_v^{-1/2}$. The higher terms contribute a bounded amount
in total, since
\[
 \sum_{k\ge2}\frac{z^k}{k}\le\frac{z^2}{1-z},\qquad
 \sum_{\fp}(\Nm\fp)^{-1-2\delta}
 \le [F:\Q]\sum_{m\ge2}m^{-1-2\delta}<\infty.
\]
Here $(1-z)^{-1}$ is uniformly bounded as $z\le2^{-1/2}$, and
there are at most $[F:\Q]$ prime ideals of any given norm, since
that norm determines the rational prime below them.

At a ramified prime the logarithm of the correction satisfies
\[
 -2\log(1-q_v^{-1/2-\delta})
 \le\frac{2q_v^{-1/2}}{1-2^{-1/2}}.
\]
For
\[
 Q_\delta\coloneqq\max\left\{2,
        \left(\frac{2}{\delta(1-2^{-1/2})\log2}\right)^2\right\}
\]
and $q_v\ge Q_\delta$, the right-hand side is at most
$\delta\log2\le\delta\log q_v$. Every such ramified prime divides
$\mathfrak q_\pi$, so the sum of these contributions is at most
$\delta\log\Nm\mathfrak q_\pi\le\delta\log\cc_\pi$. There are at
most $[F:\Q]\lceil Q_\delta\rceil$ prime ideals of smaller norm,
because each lies over a rational prime below $Q_\delta$, and each
rational prime has at most $[F:\Q]$ prime ideals above it. The
contribution from these smaller norms is effectively
$O_{\delta,[F:\Q]}(1)$. This proves \eqref{Eest}.

For every positive integer $r\le X$, the coefficient
$(c*e)(r)=\sum_{jm=r}e(j)c(m)$ of $L(s,\pi,\Ad)\mathcal E(s)$
satisfies
\begin{equation}\label{dom}
 (c*e)(r)\ge |c(r)|.
\end{equation}
For each ideal $\fa$ of norm $r$, every prime dividing $\fa$ has
$q_v\le r\le X$. Thus the product of the corrected local
coefficients at $\fa$ dominates the product of the absolute values
of the original local coefficients. Sum over all ideals of norm
$r$ and use the triangle inequality to obtain \eqref{dom}. In
particular, the corrected Dirichlet coefficients are nonnegative
up to $X$.

\subsection{A smooth upper bound}
We use Mellin inversion to estimate a smoothed sum of the corrected
coefficients. Take $0\le f\le1$ smooth, supported in $(0,1)$ and
equal to one on $[c_\star,\frac12]$. One such function is the
convolution of the indicator of $[c_\star/2,\frac34]$ with a
translated and dilated copy of the weight $w$ of
Section~\ref{frequency}, supported in $(-c_\star/4,c_\star/4)$ and
normalized to have integral one. For this choice the support is
contained in $[c_\star/4,\frac34+c_\star/4]\subset(0,1)$, and for
each $x\in[c_\star,\frac12]$ the indicator is one at every translate
of $x$ used in the convolution. Define
\[
 \widehat f(s)\coloneqq\int_0^\infty f(x)x^s\,\frac{dx}{x}.
\]
For $Y>0$, Mellin inversion \cite[\S2.5]{DLMF} and the absolute
convergence in \eqref{right} give
\[
 \sum_{m\ge1}c(m) f(m/Y)
     =\frac1{2\pi i}\int_{(1+\delta)}
       L(s,\pi,\Ad)\widehat f(s)Y^s\,ds .
\]
The transform $\widehat f$ is entire because $f$ has compact
support in $(0,1)$. Integrating by parts $j$ times against $x^{it}$
with $x\,d/dx$ yields $\widehat f(\sigma+it)\ll_j(1+|t|)^{-j}$
uniformly for $\frac12\le\sigma\le2$, using a direct bound when
$|t|\le1$.

We move the line to $\frac12+\delta$. There is no pole because
$L(s,\pi,\Ad)$ is entire. By \eqref{convex} with $a=\eta=\delta$,
the horizontal integrals tend to zero for
$j>2(n^2-1)[F:\Q]+4$. On the new line the conductor exponent
$(1+\delta-\sigma)/2$ is $\frac14$. Applying \eqref{convex} there
and integrating against the rapidly decreasing transform, we get
\begin{equation}\label{smooth}
 \left|\sum_{m\ge1}c(m) f(m/Y)\right|
 \ll_\delta Y^{1/2+\delta}\cc_\pi^\delta \cc_{\Ad\pi}^{1/4}.
\end{equation}
On the range of \eqref{lower}, $f(r/X)=1$. On the rest of the
support, \eqref{dom} and $f\ge0$ ensure that the summands with
corrected coefficients are nonnegative. Expanding the convolution
and applying \eqref{smooth} with $Y=X/j$, we conclude that
\begin{align}
 \sum_{c_\star X\le r\le X/2}|c(r)|
 &\le \sum_{r\le X}(c*e)(r)f(r/X)
    =\sum_{j\le X}e(j)\sum_{m\ge1}c(m)f(jm/X)\notag\\
 &\le C_\delta X^{1/2+\delta}\cc_\pi^\delta\cc_{\Ad\pi}^{1/4}
                     \sum_{j\le X}\frac{e(j)}{j^{1/2+\delta}}\notag\\
 &\le C_\delta X^{1/2+\delta}\cc_\pi^\delta\cc_{\Ad\pi}^{1/4}
                     \mathcal E(\tfrac12+\delta),
 \label{absoluteupper}
\end{align}
where the last inequality uses $e(j)\ge0$ to extend the sum to the
full Dirichlet series.

\section{Proof of Theorem~\ref{infinite}}\label{primefinish}

We prove an effective lower bound for a weighted sum over unramified prime
ideals of absolute residue degree one. Comparing \eqref{lower} with
\eqref{absoluteupper} first gives a lower bound without the degree
restriction. The prime ideals of higher degree contribute only a lower-order
term. We then deduce Theorem~\ref{infinite} by using the degree-one sum to
count prime ideals with $|\lambda_\pi(\fp)|<1$ and to bound their least norm.

\subsection{A weighted lower bound}

We write $\sum^*$ for a sum over unramified prime ideals $\fp$ with
$\deg\fp=1$.

\begin{proposition}\label{prop:weighted}
For $X\ge2$ and $\epsilon>0$,
\begin{equation}\label{weighted}
 \sideset{}{^*}\sum_{\Nm\fp\le X}\frac{b_\fp}{\Nm\fp^{1/2}}
 \ge \frac{\log X}{4(n^2-1)[F:\Q]}
    -\frac{(n^2-1)[F:\Q]+2}{8(n^2-1)[F:\Q]}\log\cc_{\Ad\pi}
    -\epsilon\log(\cc_\pi X)-O_{n,[F:\Q],\epsilon}(1),
\end{equation}
where the implied constant is effectively computable.
\end{proposition}

\begin{proof}
Fix $\eta>0$ and $0<\delta<1/12$. For
$X\ge C_{\eta,n,[F:\Q]}\cc_{\Ad\pi}\cc_\pi^\eta$, we divide the lower
bound in \eqref{lower} by the factors other than
$\mathcal E(\tfrac12+\delta)$ in \eqref{absoluteupper}. Taking logarithms
gives
\[
 \log \mathcal E(\tfrac12+\delta)
 \ge \frac{\log X}{2(n^2-1)[F:\Q]}
       -\frac{(n^2-1)[F:\Q]+2}{4(n^2-1)[F:\Q]}\log\cc_{\Ad\pi}
       -\delta\log(\cc_\pi X)-O_{\eta,\delta}(1).
\]
By \eqref{Eest} the left side is at most
$2\mathcal B(X)+\delta\log\cc_\pi+O_\delta(1)$. We move the last two terms
to the right and use $\log\cc_\pi\le\log(\cc_\pi X)$ to obtain
\begin{equation}\label{comparison}
 2\mathcal B(X)
 \ge \frac{\log X}{2(n^2-1)[F:\Q]}
       -\frac{(n^2-1)[F:\Q]+2}{4(n^2-1)[F:\Q]}\log\cc_{\Ad\pi}
       -2\delta\log(\cc_\pi X)-O_{\eta,\delta}(1).
\end{equation}

For $2\le X<C_{\eta,n,[F:\Q]}\cc_{\Ad\pi}\cc_\pi^\eta$, we have
\[
 \log X<\log\cc_{\Ad\pi}+\eta\log\cc_\pi+\log C_{\eta,n,[F:\Q]}.
\]
The coefficient of $-\log\cc_{\Ad\pi}$ in \eqref{comparison} is larger
than the coefficient of $\log X$ by $1/4$. Since $\cc_{\Ad\pi}\ge1$ and the
coefficient of $\log X$ is at most one, the first two terms on the right
of \eqref{comparison} sum to at most $\eta\log\cc_\pi+O_\eta(1)$ in this
range. Nonnegativity of $\mathcal B(X)$ therefore gives \eqref{comparison}
with an additional term $-\eta\log\cc_\pi$ on the right and an enlarged
constant. This weaker inequality also holds in the original range, since
$\cc_\pi\ge1$. We divide by two and choose
$0<\delta,\eta\le\min(1/24,\epsilon/10)$. The resulting inequality is
\eqref{weighted} with $\mathcal B(X)$ on the left and an error of at most
$(\epsilon/2)\log(\cc_\pi X)+O_\epsilon(1)$.

The difference between $\mathcal B(X)$ and the starred sum comes from prime
ideals of absolute residue degree at least two. For such a prime ideal
$\fp$ over a rational prime $p$, we have $p^2\le\Nm\fp\le X$. Its term is
at most $1/p$, since $0\le b_\fp\le1$. At most $[F:\Q]$ prime ideals lie
over each $p$, so the total removed is at most $[F:\Q]\sum_{p\le X}p^{-1}$.
Since $p^{1/\log X}\le\mathrm e$ for $p\le X$, we have
\[
 \sum_{p\le X}\frac1p
 \le\mathrm e\sum_p p^{-1-1/\log X}
 \le\mathrm e\log\zeta(1+1/\log X)
 \le\mathrm e\log(1+\log X).
\]
The second inequality follows from the Euler product, and the third follows
by bounding $\zeta(1+1/\log X)-1$ by the integral of $t^{-1-1/\log X}$ over
$[1,\infty)$. Maximizing
$[F:\Q]\mathrm e\log(1+Y)-\epsilon Y/2$ over $Y\ge\log2$ bounds the
removed terms by $(\epsilon/2)\log X+O_{n,[F:\Q],\epsilon}(1)$, with an
effective constant. This proves \eqref{weighted}.
\end{proof}

\subsection{The count and the least norm}

Proposition~\ref{prop:weighted} gives a positive multiple of $\log X$ once
$X$ is sufficiently large relative to the conductor. To turn that estimate
into a count, we bound each prime ideal's weight by the inverse square root
of its norm. The sum of these upper bounds is largest when the norms are as
small as possible.

\begin{proof}[Proof of Theorem~\ref{infinite}]
Write
\[
 \alpha_0=\frac{1}{4(n^2-1)[F:\Q]},\qquad
 \beta_0=\frac{(n^2-1)[F:\Q]+2}{8(n^2-1)[F:\Q]}.
\]
The exponent in \eqref{generalprime} is
\[
 A_\epsilon\coloneqq (2n-2)\beta_0/\alpha_0+\epsilon
   =(n-1)\big((n^2-1)[F:\Q]+2\big)+\epsilon\ge1.
\]
In the range \eqref{generalprime}, the condition $C\ge1$ gives
$\log\cc_\pi\le (\log X)/A_\epsilon$. Also, \eqref{cond} gives
$\beta_0\log\cc_{\Ad\pi}\le(2n-2)\beta_0\log\cc_\pi+O(1)$. Applying
\eqref{weighted} with error parameter $0<\epsilon'\le1$, we obtain
\begin{align*}
 \sideset{}{^*}\sum_{\Nm\fp\le X}\frac{b_\fp}{\Nm\fp^{1/2}}
 &\ge (\alpha_0-\epsilon')\log X
      -\big((2n-2)\beta_0+\epsilon'\big)\log\cc_\pi-O_{\epsilon'}(1)\\
 &\ge \Big(\frac{\alpha_0\epsilon}{A_\epsilon}-2\epsilon'\Big)\log X
       -O_{\epsilon'}(1).
\end{align*}
For the second inequality we used
$(2n-2)\beta_0=\alpha_0(A_\epsilon-\epsilon)$ and $A_\epsilon\ge1$.
With $\epsilon'=\alpha_0\epsilon/(4A_\epsilon)$, the right side is
$(\alpha_0\epsilon/(2A_\epsilon))\log X-O_\epsilon(1)$. It is therefore at
least $(\alpha_0\epsilon/(4A_\epsilon))\log X$ once $C$ is sufficiently
large in terms of $n$, $[F:\Q]$, and $\epsilon$. We also require
$C\ge\mathrm e^{\mathrm e}$ and choose its final value after proving the
count.

Let $\mathcal N$ count the unramified prime ideals $\fp$ with $\deg\fp=1$,
$\Nm\fp\le X$, and $|\lambda_\pi(\fp)|<1$. Only these ideals contribute to
the starred sum, since $b_\fp=0$ when $|\lambda_\pi(\fp)|\ge1$. Each
contributes at most $\Nm\fp^{-1/2}$, where $\Nm\fp$ is a rational prime.
Put $M=\lceil\mathcal N/[F:\Q]\rceil$, so that $M\le\mathcal N$. If
$p_{(k)}$ denotes the $k$th rational prime, then the $j$th smallest norm
among the counted ideals is at least $p_{(\lceil j/[F:\Q]\rceil)}$ because
each rational prime occurs at most $[F:\Q]$ times. The starred sum is
therefore at most $[F:\Q]\sum_{k\le M}p_{(k)}^{-1/2}$.

Chebyshev's bound $\#\{p\le x\}\ll x/\log x$ at $x=p_{(k)}$, together
with $p_{(k)}\ge k+1$, gives $p_{(k)}\gg k\log(k+1)$. Thus, for $M\ge1$,
\[
 \sum_{k\le M}p_{(k)}^{-1/2}
 \ll\sum_{k\le M}\frac1{\sqrt{k\log(k+1)}}
 \ll\sqrt{\frac{M}{\log(M+1)}}.
\]
For the last bound, the terms with $k\le\sqrt M$ total $O(M^{1/4})$ by
comparison with the integral of $t^{-1/2}$. For $k>\sqrt M$ we have
$\log(k+1)\ge\tfrac12\log(M+1)$, so the same integral comparison gives
$O(\sqrt{M/\log(M+1)})$ for the remaining terms. The first bound is also
$O(\sqrt{M/\log(M+1)})$.

The weighted lower bound gives $M\ge1$. Comparing it with the upper bound
just proved and squaring yields
\[
 M\ge\gamma_0(\log X)^2\log(M+1)
   \ge\gamma_0\log2\,(\log X)^2
\]
for an effective $\gamma_0>0$ depending only on $n$, $[F:\Q]$, and
$\epsilon$. For $Y\ge\mathrm e$ we have
$\log(1+\gamma_0\log2\,Y^2)\gg\log Y$, with an effective constant depending
only on $\gamma_0$. Taking $Y=\log X$ gives a lower bound for $\log(M+1)$.
Substituting it into the first inequality gives
$\mathcal N\ge M\gg(\log X)^2\log\log X$, with effective constants depending
only on $n$, $[F:\Q]$, and $\epsilon$. We enlarge $C$ so that $C^{-1}$ is
a valid constant in both lower bounds. This only restricts the range of
$X$ in \eqref{generalprime}. At its endpoint $X=C\cc_\pi^{A_\epsilon}$,
the weighted sum is strictly positive, so a counted prime ideal exists
with norm at most that endpoint.

All constants used in the proof are effective. The bound for the adjoint
$L$-function on $\Re(s)=1+a$ is \eqref{right}, proved directly in
\S\ref{conductors} without a bound for a residue. The later estimates use
explicit smooth weights, Stirling's formula in fixed sectors, and sums of
convergent positive series. In applying the Phragm\'en--Lindel\"of
principle, we use finite order of $L(s,\pi,\Ad)$ to justify the maximum
principle, and the constants come from the two boundary estimates.
We use entireness of $L(s,\pi,\Ad)$ only qualitatively, whether supplied by
Corollary~\ref{finitead} or, for $n\le4$, by \cite[Corollary~3]{Yang4}.
In Lemma~\ref{lowerlem}, the threshold for $T$ follows by comparing powers
of $T$ and Gaussian tails with the main term. For small $X$, the argument
following \eqref{comparison} uses only the effective threshold in the
coefficient bound and the nonnegativity of $\mathcal B(X)$.
\end{proof}

\section*{Open problem}

The sharper bound $m_v\le1/2-1/n^2$ at every place over an arbitrary number
field is not established by the general-field argument. The two signed
estimates have
exponents $1-u$ and $u(D-2)/2$. The first is at most $1-2/D$ only if
$u\ge2/D$, while the second is at most $1-2/D$ only if $u\le2/D$.
At the common value $u=2/D$, the available absolute estimate for the
off-diagonal contribution has exponent $A-\lambda(u-\varrho)$. Since
$A=1-\varrho$, this exponent exceeds $1-2/D$ by
$(1-\lambda)(u-\varrho)>0$. The gap concerns the upper bounds used in the
proof. It gives neither a lower bound for the off-diagonal contribution
nor an obstruction to the sharper estimate for $m_v$.

\end{document}